\documentclass[11pt,twoside,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[width=6.12in,height=8.50in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{microtype,booktabs,enumitem,needspace}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{
  pdftitle={Yafaev's Problem 9 in long-range many-body scattering: The sharp threshold and successive tunnelling},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Modified wave operators and the sharp universal decay exponent},
  pdfkeywords={many-body scattering, asymptotic completeness, long-range potentials, tunnelling},
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb{R}}
\newcommand{\ac}{\mathrm{ac}}
\DeclareMathOperator{\Ran}{Ran}
\newcommand{\topic}[1]{\par\addvspace{.7\baselineskip}\Needspace{3\baselineskip}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\makeatletter
\newcommand{\ps@paper}{%
  \let\@oddfoot\@empty\let\@evenfoot\@empty
  \def\@oddhead{\normalfont\small\hbox to 2em{}\hfil
    \textsc{Yafaev's Problem 9 and successive tunnelling}\hfil\hbox to 2em{\hfil\thepage}}%
  \def\@evenhead{\normalfont\small\hbox to 2em{\thepage\hfil}\hfil
    \textsc{Qian Peng and Peiwei Wu}\hfil\hbox to 2em{}}}
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.3ex \@plus -1ex \@minus -.2ex}{1.6ex \@plus .2ex}{\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.7ex \@plus -.8ex \@minus -.2ex}{1.1ex \@plus .2ex}{\normalfont\normalsize\bfseries}}
\makeatother
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=.4em,parsep=0pt}
\title{\vspace{-2.3em}\LARGE\bfseries
 Yafaev's Problem 9 in long-range\\[.13em]
 many-body scattering\\[.36em]
 \large\normalfont\itshape The sharp threshold and successive tunnelling}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle
\vspace{-.9em}
\begin{abstract}
For every finite \(N\ge3\) and arbitrary positive masses in three dimensions, the infimum of the
decay exponents that guarantee existence and asymptotic completeness of the ordinary modified
wave operators is \(\sqrt3-1\). Derezi\'nski proved completeness above this exponent. For each
smaller positive exponent we construct radial potentials of that exact order on every pair. All
ordinary modified wave operators exist. For either sign their ranges are orthogonal to reducing
absolutely continuous subspaces with nonzero spectral projection on every nonempty open interval
of positive energies. In a single system up to \(\lfloor N/2\rfloor\) disjoint pairs can separate
sublinearly, the two particles in each pair having the same limiting velocity. For three particles
in arbitrary dimension two nonzero interactions suffice, and their decay orders may differ. In
both constructions the force exerted by distant particles brings standing waves in successive
wells of a fixed potential into resonance. At the critical exponent we prove conditional norm
convergence for a driven pair and characterize a localized sector of the autonomous dynamics in
terms of individual pair evolutions. Universal completeness at the critical exponent remains open.
\end{abstract}

\medskip
\noindent{\small\textit{Sole corresponding author.} Qian Peng,
\texttt{qianpeng@student.unimelb.edu.au}.\par}
\smallskip
\noindent{\small\textit{Mathematics Subject Classification (2020).}
Primary 81U10, secondary 35P25, 81Q10.\par}
\smallskip
\noindent{\small\textit{Keywords.} Many-body scattering, modified wave operators,
asymptotic completeness, long-range forces, tunnelling.\par}

\clearpage
\pdfbookmark[1]{Contents}{contents}
\tableofcontents

\section{Introduction}\label{sec:intro}

Derezi\'nski's exponent for asymptotic completeness is sharp in three dimensions for arbitrary positive
masses. At every smaller positive exponent we construct absolutely continuous states satisfying
\[
  \begin{aligned}
   \Pr_t\{|q_i-q_j|\le L\}&\longrightarrow0 &&(L>0),\\
   \Pr_t\{|q_i-q_j|\le\varepsilon t\}&\longrightarrow1
       &&(\varepsilon>0).
  \end{aligned}
\]
Here \(\Pr_t\) denotes the position distribution of the normalized
evolving state. Tightness of internal coordinates rules out the
first limit for two particles in a bound cluster. The second puts
unit mass at zero relative velocity, whereas two distinct ordinary
clusters have different velocities almost surely. Both limits hold for
the same state of an autonomous Hamiltonian with pair interactions.

\subsection{Yafaev's Problem~9}

Yafaev constructed new scattering channels for three particles on
the line with one interaction absent \cite{Y94,Y96}. In his example
\cite[Theorem~8, pp.~93--94]{Y98} the third particle recedes linearly,
while the relative coordinate of the other two has a one-sided
self-similar profile on the scale \(t^{(1+\mu)/3}\), \(0<\mu<1/2\).
The exponent is strictly less than \(1/2\). This channel carries
absolutely continuous spectrum on the whole positive half-line.

For three particles Enss \cite[Theorem~4.10]{Enss} proved existence
of the modified wave operators for \(\mu>1/2\) and asymptotic
completeness for \(\mu>\sqrt3-1\). Derezi\'nski \cite{Derezinski}
proved completeness in the latter range for arbitrary \(N\). In
Problem~9 of his ICM lecture \cite[p.~94]{Y98}, Yafaev asks whether
the ordinary channels are complete for \(1/2\le\mu<\sqrt3-1\)
and, in three dimensions, throughout the range below \(\sqrt3-1\).

Both questions have a negative answer. In our examples the distance between
the two particles is of order \(t^{1/\tau}\), where \(1/2<1/\tau<1\). Thus
the pair separates on a scale larger than the square root of time, although
its relative displacement divided by time tends to zero in probability.

A wave passes to the next well when the linear term in the interaction
with a distant particle brings two standing waves into resonance. The wells
belong to a single fixed potential. The position of the distant particle
determines the strength of the force in the full Schr\"odinger equation.

For three particles in any dimension two nonzero even interactions
suffice. In three dimensions we may prescribe the masses and require
a nonzero radial interaction on every pair. A single Hamiltonian
can then support mutually orthogonal subspaces distinguished by the
pairs that separate sublinearly. With four particles, for instance,
the slow pairs may be \(13,24\) in one subspace and \(14,23\)
in another. In both constructions all ordinary modified wave
operators exist for the phases specified below, and their ranges
remain incomplete even when every internal bound state is included.

\subsection{The critical decay exponent}

The critical exponent arises in the comparison argument of Derezi\'nski
and G\'erard \cite[p.~272]{DG}. On the scale \(t^{2/(2+\alpha)}\)
of a slow pair with internal decay order \(\alpha\), the
linear term due to a force of order \(t^{-1-\nu}\) has size
\[
     t^{-1-\nu+2/(2+\alpha)} .
\]
This power is integrable precisely for \(\nu>2/(2+\alpha)\).
For equal decay orders the boundary is the positive root \(m\)
of \(m(1+m/2)=1\), namely \(m=\sqrt3-1\). Below the boundary
the relative phase can grow even on a scale strictly smaller
than the traversal scale. At equality the power is \(t^{-1}\),
and the symbol bound alone no longer implies the weighted
integrability required in \cite[Theorem~6.15.1]{DG}. Our
results at equality therefore involve additional hypotheses.

\subsection{Completeness under additional hypotheses}

Immediately after Problem~9, Yafaev points to Wang and G\'erard
\cite[p.~94]{Y98}. Their results distinguish several ways in which
the force estimate can improve. The one closest to our construction
is G\'erard's cancellation at the centre of mass
\cite[Definition~3.1 and Theorem~3.2, p.~XIX-6]{GSEDP}.
For the exact law \(V_{ij}=m_i m_j V\), with symbol bounds through
order two, he obtains existence and completeness for
\(\mu>(\sqrt{17}-3)/2\).

To see this boundary, write \(z_i\) for displacement from the mass
centre of block \(A\), so \(\sum_{i\in A}m_i z_i=0\).
For a common even law we can orient all edges between \(A,B\) the
same way. At centre separation \(x\) the linear term is
\[
 \nabla V(x)\cdot\sum_{i\in A,\,j\in B}m_i m_j(z_i-z_j)=0 .
\]
For this comparison put \(\delta=2/(2+\mu)\). When \(|x|\asymp t\)
and the displacements are \(O(t^\delta)\), the Hessian along each
joining segment is \(O(t^{-2-\mu})\). The Taylor remainder is
\(O(t^{-2-\mu+2\delta})\). This power is integrable precisely when
\[
 2\delta<1+\mu
 \quad\Longleftrightarrow\quad \mu^2+3\mu-2>0
 \quad\Longleftrightarrow\quad \mu>(\sqrt{17}-3)/2 .
\]

If only the leading law is common, a separate edge term of order
\(\nu\) can contribute \(O(t^{-1-\nu+\delta})\) at first order.
In Theorem~\ref{thm:slow} we choose \(\mu<\nu<\delta\).
At the smaller transfer scale \(t^{1/\tau}\) the inequalities
\(1/\tau>\nu\) and \(2/\tau<1+\mu\) allow a growing accumulated
linear effect and an integrable quadratic error at the same time.
Section~\ref{sec:tilts} computes the surviving force and checks
the sign hypotheses of Wang, G\'erard and Skibsted on the actual
potentials. At equality \(\delta=m\), Corollary~\ref{cor:even}
uses the opposite inequality \(m+\epsilon>\delta\) for the remainders
and identifies only the sector specified by~\eqref{crit:tests}.

Skibsted's stationary theory treats the Derezi\'nski--Enss class.
Some channel regularity results in \cite[Section~2]{SkStationary}
assume additional bound-state decay. His independent stationary proof of
three-body completeness in \cite{SkGreen} assumes \(\mu>m\).
The general \(N\)-body stationary completeness theorem in
\cite{SkShort} concerns short-range interactions.

\subsection{Earlier versions and organization of the proof}

The three-particle construction and the conditional result for a driven pair
appeared in Wu and Peng \cite{Tube}, December 27, 2026
(\href{https://doi.org/10.5281/zenodo.25681392}{doi:10.5281/zenodo.25681392}).
The all-pairs construction for arbitrary masses, the sharp infimum and the
comparison in the critical pair sector appeared in Wu and Peng
\cite{Radial}, December 28, 2026
(\href{https://doi.org/10.5281/zenodo.25715877}{doi:10.5281/zenodo.25715877}).
Here a single leading radial profile works for all well depths.
We match both boundary traces in the presence of a transverse
quadratic term and estimate the two outgoing matrix elements
before treating the radial and transverse evolutions separately.

Derezi\'nski's theorem gives the upper bound. For the lower bound,
Sections~\ref{sec:parameters}--\ref{sec:crossing} treat wave transfer
along one coordinate. Sections~\ref{sec:transverse}--\ref{sec:spectral}
construct the two Hamiltonians and identify the additional
spectral subspaces. The ordinary channels are treated in
Sections~\ref{sec:moments} and~\ref{sec:ordinary}. The arguments at
the critical exponent in Sections~\ref{sec:critical}--\ref{sec:true}
are independent of the subcritical spectral construction.

\section{Ordinary channels and main results}\label{sec:statement}
\subsection{Configuration space and comparison dynamics}

We consider \(N\ge3\) distinguishable particles in \(\mathbb{R}^d\) with prescribed
masses \(m_i>0\). After removal of the centre of mass and with \(\hbar=1\),
\[
  H=-\sum_i \frac{\Delta_{q_i}}{2m_i}
         +\sum_{i<j} V_{ij}(q_i-q_j)
\]
is the internal Hamiltonian, with kinetic energy in relative coordinates. We
denote by \(\mathcal{S}_\mu\) the class of smooth real potentials satisfying
\begin{equation}\label{eq:symbol}
  |\partial^\eta V(x)|\le C_\eta\langle x\rangle^{-\mu-|\eta|}
   \qquad\text{for every multi-index }\eta.
\end{equation}
Here \(\langle x\rangle=(1+|x|^2)^{1/2}\). An interaction has
\emph{exact order} \(\mu\) if it satisfies~\eqref{eq:symbol} and belongs
to no \(\mathcal{S}_{\mu'}\) with \(\mu'>\mu\).
Bounded perturbation theory gives the free \(H^2\) domain for the full
Hamiltonian and all cluster Hamiltonians. Our convention for ordered differences
is \(V_{ji}(x)=V_{ij}(-x)\). All potentials in the counterexamples are even.

To each partition \(\pi\) into at least two clusters we associate the \emph{ordinary channel space}
\[
  \left(\bigotimes_{C\in\pi}\mathcal{H}_{\mathrm{pp}}(H_C)\right)
          \otimes L^2(\mathbb{R}^{d(|\pi|-1)},dp).
\]
Here \(H_C\) denotes the internal Hamiltonian of the cluster and \(\mathcal{H}_{\mathrm{pp}}\)
the closed span of all its eigenvectors, including those at thresholds. A singleton
contributes \(\mathbb{C}\) at energy zero. A choice of orthonormal bases in the eigenspaces
resolves all multiplicities. The partition into singletons describes complete breakup.

We normalize the external mass coordinates \(x\) so that the external
kinetic energy is \(-\Delta_x\). The physical dimension is \(d\) and the
dimension of the external space is \(d_x=d(|\pi|-1)\). The inverse Fourier
transform of a momentum profile \(f\) has phase \(x\cdot p\) and normalization
\((2\pi)^{-d_x/2}\). For a tensor \(\phi\) of normalized cluster eigenvectors
with total internal energy \(E\), the comparison dynamics is given by
\[
  C_\pi(t)(\phi\otimes f)
   =e^{-itE}\phi\,\mathcal{F}_x^{-1}\big(e^{-iS_K(t,p)}f(p)\big).
\]
The real phase includes the free term \(t|p|^2\). We use the recursion
in~\eqref{eq:modifier} with any integer \(K>1/\mu\) for \(t\ge1\), and
the phase \(-S_K(-t,-p)\) for \(t\le-1\). The potential in the recursion
is the intercluster interaction evaluated at the cluster centres.
In Section~\ref{sec:ordinary} we prove that \(\nabla_p S_K/t\to2p\)
locally off the collision planes and discuss equivalent choices
of phase, including the Dollard phase for \(\mu>1/2\). For each
sign the wave operators and the closed span of their ranges are
\[
 W_\pi^\pm=\operatorname*{s-lim}_{t\to\pm\infty} e^{itH}C_\pi(t),
 \qquad
 \mathcal{R}_\pm=\overline{\operatorname{span}}
       \{ \Ran W_\pi^\pm:|\pi|\ge2\}.
\]
Completeness means \(\mathcal{R}_\pm=\mathcal{H}_{\ac}(H)\) separately
for each sign. Inner products are linear in the second argument.

\subsection{The sharp exponent in three dimensions}

In dimension \(d=3\), with \(N\) and the masses fixed, \(P_N(\mu)\) denotes existence and
completeness for every system satisfying~\eqref{eq:symbol} at these masses. The sharp exponent is
\[
  \mu_N=\inf\{\mu>0:P_N(\mu)\}.
\]
Whether completeness holds at the infimum is a separate question.

\begin{theorem}[Sharp exponent]\label{thm:sharp}
In dimension three, for every \(N\ge3\) and every choice of positive masses,
\begin{equation}\label{eq:sharp}
  \mu_N=\sqrt{3}-1.
\end{equation}
More explicitly, the universal assertion holds for \(\mu>\sqrt{3}-1\) and fails for every
\(0<\mu<\sqrt{3}-1\). The value is the same if the class is restricted to central potentials
with all pair interactions nonzero. The assertion \(P_N(\sqrt{3}-1)\) remains open.
\end{theorem}

The upper bound follows from Derezi\'nski's asymptotic
completeness theorem~\cite{Derezinski}. We use the case
of smooth pair potentials of symbol order \(-\rho\),
with \(\sqrt{3}-1<\rho<1\) and vanishing short-range
parts. For finite systems the theorem gives existence and
completeness of the modified wave operators on the full
ordinary channel spaces. Only the counterexamples require
the condition on cluster eigenvalues in~\eqref{eq:generic}.

To verify the hypotheses we equip \(X=\{q:\sum m_iq_i=0\}\) with the mass norm
\(\|q\|_X^2=2\sum m_i|q_i|^2\), so that the kinetic energy is \(-\Delta_X\).
For \(L_{ij}q=q_i-q_j\), the adjoint maps \(w\) to the vector with components
\(w/(2m_i),-w/(2m_j)\) at \(i,j\) and zero elsewhere. This vector belongs to \(X\), and
\[
  L_{ij}L_{ij}^*=\beta_{ij}1,\qquad \beta_{ij}=(m_i+m_j)/(2m_i m_j).
\]
Thus \(L_{ij}\) restricted to \((\ker L_{ij})^\perp\) is an isometry
times \(\sqrt{\beta_{ij}}\). In the corresponding orthonormal
coordinates the potential is \(V_{ij}(\sqrt{\beta_{ij}}\,\cdot)\).
This rescaling changes only the constants in the symbol estimates.

For the compactness hypothesis \cite[(6.1.1), p.~276]{DG} we write \(X^{ij}=(\ker L_{ij})^\perp\)
and \(v_{ij}(u)=V_{ij}(L_{ij}u)\) for \(u\in X^{ij}\). On \(L^2(X^{ij})\) the operator
\[
  v_{ij}(1-\Delta_{X^{ij}})^{-1}
\]
is compact. Truncation of the multiplier to a ball gives a
compact operator by the local Rellich embedding of \(H^2\)
into \(L^2\). The norm of the discarded part is bounded by
\(\sup_{|u|>R}|v_{ij}(u)|\to0\) as the radius \(R\) increases.
Compactness is required on each collision coordinate space
before tensoring with the identity in the remaining variables.

Intersections of the kernels are the coincidence spaces of partitions. The
connected components of the graph of equalities give the blocks. Orthogonal
projection replaces the positions in each block by its centre of mass, so the
restricted intercluster interaction is \(J\) of Section~\ref{sec:ordinary}.

For \(\mu>\sqrt{3}-1\) we may choose \(\sqrt{3}-1<\rho<\min(\mu,1)\). The bounds
in~\eqref{eq:symbol} then imply the hypotheses of \cite[Theorem~6.15.1, pp.~349--350]{DG}.
With vanishing short-range part, the integral at infinity is bounded by a constant times
\[
   \int_1^\infty R^m R^{-1-\rho}\,dR <\infty .
\]
At bounded radii the integral is finite by smoothness and boundedness of the
first derivatives. The convention for the kinetic energy in that theorem is
\(-\Delta/2\). Dilation of the mass coordinate by \(1/\sqrt2\) brings our
free phase into this convention. In our coordinates the ray is \(2tp\) and
the straight-ray phase agrees with \(S_1\) up to a fixed momentum multiplier.

The initial projection in \cite[(6.15.2)]{DG} includes the full pure point
space of each internal Hamiltonian. For a tensor sum this space is the tensor
product of the pure point spaces. Indeed, on a simple tensor the spectral
measure is a convolution and its atoms occur only at sums of atoms. In the
resulting orthogonal decomposition the one-cluster term is the pure point
space of \(H\). Every other summand carries a free external energy and is
absolutely continuous. Complex conjugation gives the opposite time direction.

\subsection{Simultaneous escape of disjoint pairs}

A \emph{matching} is a collection of disjoint unordered pairs of
particle labels. We fix a matching \(D\) covering all but at most
one label. The interactions on the edges of \(D\) supply the forces
driving the slow pairs. The matching \(M\) of slow pairs may share
vertices with \(D\), subject only to \(M\cap D=\varnothing\).

\begin{theorem}[Simultaneous slow pairs]\label{thm:slow}
In dimension three fix \(N\ge3\), positive masses, a matching \(D\) as above and \(0<\mu<\sqrt{3}-1\).
There is a single system with the following properties.
\begin{enumerate}
\item Every \(V_{ij}\) is radial and has exact decay order \(\mu\). Each satisfies
\eqref{eq:symbol} at \(\mu\) and violates it at every larger exponent.
There is one radial \(V_*\) and a \(\nu>\mu\) such that
\(V_{ij}-m_i m_j V_*\in\mathcal{S}_\nu\) for every pair. Each two-particle subsystem has
infinitely many negative eigenvalues. All ordinary modified wave operators exist
isometrically, with mutually orthogonal ranges for distinct partitions.
\item For every nonempty matching \(M\) with \(M\cap D=\varnothing\), there is an extra
reducing absolutely continuous subspace orthogonal to every ordinary outgoing channel. These
subspaces for different \(M\) are mutually orthogonal. On a dense set of packets each
distance in \(M\) is comparable to \(t^{1/\tau}\) with probability tending to one, where
\(\mu<1/\tau<1\). All remaining distances are comparable to \(t\) with probability tending to one. The entire subspace has
all distances diverging in probability, with coincidence of limiting velocities exactly
within the pairs of \(M\).
\item The spectral projection of each extra subspace onto any nonempty open interval
in \((0,\infty)\) is nonzero, even after restriction to simultaneous rotation invariants. The analogous incoming statements hold.
\end{enumerate}
\end{theorem}

For even \(N\ge4\) we obtain \(N/2\) simultaneous slow pairs, and for odd \(N\) we obtain
\((N-1)/2\). Indeed, if the edges of \(D\) are numbered \(12,34,\ldots\), the shifted
matching \(23,45,\ldots\), completed by \(N1\) in the even case, has the required size.

For instance, when \(N=4\) and \(D=\{12,34\}\), the same Hamiltonian
admits both \(\{13,24\}\) and \(\{14,23\}\) as matchings of slow pairs.
Asymptotic velocities alone would place each slow pair in a single
cluster, although its separation tends to infinity in probability.

The lower bound now follows from Theorem~\ref{thm:slow}.
At every positive exponent strictly below \(\sqrt{3}-1\)
the universal assertion fails even for radial potentials
with all pairs interacting. Together with the upper bound
this proves~\eqref{eq:sharp} for both classes. The proof of
Theorem~\ref{thm:slow} rests on the same transfer between
adjacent wells as the following three-particle result.

\subsection{Two interactions in any dimension}

For three particles of masses \(1,1,2/3\)
in \(\R^d\) we use the Jacobi coordinates
\[
 Y=q_1-q_2=(y,z)\in\R\times\R^{d-1},\qquad X=q_3-(q_1+q_2)/2 .
\]
Both reduced masses are \(1/2\), so the kinetic energy on
\(L^2(\R^d_X\times\R^d_Y)\) is \(-\Delta_X-\Delta_Y\).
Here \(z\) is absent for \(d=1\). We use \(x=X\) for the external
motion of \(12\) against \(3\), and \(x=(X,Y)\) for breakup.

\begin{theorem}[Three particles in arbitrary dimension]\label{thm:main}
Let \(d\ge1\) and \(0<\mu<\sqrt3-1\). There are even pair potentials in \(\mathcal{S}_\mu\), just two
of them nonzero, whose slowest decay order is exactly \(\mu\). For a choice of long-range comparison
phases all the \(W_\pi^\pm\) exist as isometries with mutually orthogonal ranges for each sign. For
each sign there is a reducing subspace
\[
 \mathcal{K}_\pm\subset \mathcal{H}_{\ac}(H)\cap\mathcal{R}_\pm^\perp,\qquad
 \mathbf{1}_J(H)\mathcal{K}_\pm\ne\{0\}
\]
for every nonempty open interval \(J\subset(0,\infty)\).
There is a unit vector \(u\in\mathcal{K}_+\) for which \(e^{-itH}u\) assigns probability tending to
one as \(t\to+\infty\) to
\begin{equation}\label{eq:tube-localization}
 ct^{1/\tau}\le y\le Ct^{1/\tau},\qquad |z|\le c_0 y,\qquad X/t\in I,
\end{equation}
where \(\max\{\mu,1/2\}<1/\tau<1\), \(c,C,c_0>0\), and \(I\) is a small closed ball about the first
unit vector. Complex conjugation gives the incoming statement.
\end{theorem}

For fixed \(d,\mu\) a single Hamiltonian suffices for all positive energy intervals. The
incoming and outgoing subspaces may differ. Orthogonality to ordinary channels uses only
tightness and the limiting velocity laws, including those for the position-space comparisons
of \cite[eq.~(9)]{Y98}. We prove existence for the phases constructed here. Whether an
enlarged family of channels exhausts the spectrum \cite[Problem~10]{Y98} remains open.

The decay orders \(\alpha\) of pair \(12\) and \(\nu\) of pair \(23\) may be chosen separately as follows.
\begin{proposition}[Two decay orders]\label{prop:orders}
Suppose
\[
 0<\alpha<2,\qquad \tfrac12<\nu<1/(1+\alpha/2).
\]
In every dimension \(d\ge1\), the conclusions of Theorem~\ref{thm:main} hold with \(\mu=\min(\alpha,\nu)\), with exact orders
\(\alpha,\nu\) for the two interactions and
\[
 \nu<1/\tau=\frac{1+3\nu}{4+\alpha/2}<\frac{1}{1+\alpha/2}.
\]
\end{proposition}
The choice \(\alpha=\nu=\mu\) gives the theorem above \(1/2\). For \(0<\mu\le1/2\)
we use \(\alpha=\mu\), \(\nu=2/3\), for which \(\nu(1+\alpha/2)\le5/6\).

The hypotheses in Proposition~\ref{prop:orders} imply
\(\min(\alpha,\nu)<m\), since \(\nu(1+\alpha/2)<1\).
For example, \(\alpha=1\) and \(\nu=3/5\) give \(1/\tau=28/45\).
Here the exterior potential decays more slowly than the internal one. In the radial construction
the force used for transfer always comes from a faster term.

At equality our conclusions are conditional. Proposition~\ref{prop:critical}
gives convergence in norm for a driven pair under a lower bound near
each barrier top and the condition that the energy tends to zero in
norm. Theorem~\ref{thm:comparison} represents a sector of the autonomous
dynamics by a direct integral of driven evolutions. The defining
conditions are separated exterior velocities, sublinear pair sizes and
concentration of each pair energy at zero. Corollary~\ref{cor:even}
identifies this sector with the ordinary zero-mode channels when a
common even leading term cancels the forces. The general comparison does
not require the individual drives to satisfy the barrier hypothesis.

\section{Length and time scales for tunnelling}\label{sec:parameters}

The longitudinal coordinate \(r>0\) is either the positive axial
coordinate \(y\) in a tube or the distance between two particles.
In a well of length comparable to \(R\) and depth \(R^{-\alpha}\),
the momentum at zero energy is of order \(R^{-\alpha/2}\).
The traversal time is therefore of order \(R^\sigma\), where
\(\sigma=1+\alpha/2\). A force of order \(T^{-1-\nu}\) produces an
energy difference of order \(R T^{-1-\nu}\) across the well. For
\(T=R^\tau\) we write this last order as \(R^{-a}\) and require
\[
  R^{\sigma-a}\longrightarrow0,\qquad
  R^{\tau-a}\longrightarrow\infty .
\]
The first condition makes the single-well correction small.
The second allows time for transfer to the next well.

\subsection{A common choice of exponents}

For \(0<\alpha<2\) and \(1/2<\nu<1/\sigma\) we choose the exponents as follows.
\begin{equation}\label{eq:common}
\begin{aligned}
  \frac{\sigma+3}{1+3\nu}\le\tau&<\frac1\nu,&
  a&=\tau(1+\nu)-1,& h&=1-\nu\tau,\\
  \kappa&=h/12,& \gamma&=a+\kappa-\sigma,&
  \varepsilon_0&=a-\sigma-2h .
\end{aligned}
\end{equation}
The interval is nonempty since \(\nu\sigma<1\), and
\[
  \varepsilon_0=\tau(1+3\nu)-(\sigma+3)\ge0,\quad
  \tau-a=h,\quad \gamma=25\kappa+\varepsilon_0 .
\]
Thus \(1<\sigma<a<\tau<2\) and \(\sigma+\gamma=a+\kappa\). The exponent \(\gamma\)
determines the transmission coefficient of each barrier. The well radii are dyadic,
\(R_j=2^j\), starting at a sufficiently large index. At stage \(n\) we write \(R=R_n\).

Our notation \(A\lesssim_* B\) means \(A\le C(1+\log R)^C B\), with
the same convention for \(O_*\). The reverse bound \(\gtrsim_*\)
allows the reciprocal logarithmic loss, and \(\asymp_*\) denotes both
bounds. Constants are uniform within any fixed distance of \(n\) and
may depend on that distance, the parameters and the dimension. Every
negative power remains summable over the stages with these losses.

In the transverse problem we take the left endpoint
of the interval in~\eqref{eq:common}, so that
\(\varepsilon_0=0\). The scales then satisfy
\begin{equation}\label{eq:tube-scales}
 \begin{gathered}
 h=\frac{1-\nu\sigma}{1+3\nu},\qquad
 \tau=\sigma+36\kappa,\qquad a=\sigma+24\kappa,\\
 \gamma=25\kappa,\qquad \ell=\sigma+32\kappa,\qquad
 1<\sigma<a<\ell<\tau<2 .
 \end{gathered}
\end{equation}
These choices give \(\nu<1/\tau<1/\sigma\) and the exponent in
Proposition~\ref{prop:orders}. The transverse oscillator has width
\(R^{\ell/2}=o(R)\). In units of time \(R^\tau\) the diagonal, the
nearest-neighbour matrix element and the oscillator have respective
orders \(R^{12\kappa}, R^{11\kappa}, R^{4\kappa}\), up to logarithms.

In the radial problem \(\alpha=\mu\). Cancellation of the first
variation of the common potential leaves a force of faster decay
order \(\nu\). The second variation and the derivatives of the
exterior phase impose two further lower bounds on \(\tau\).

For \(0<\mu<\sqrt{3}-1\) we choose
\begin{equation}\label{eq:windows}
  \begin{gathered}
    \sigma=1+\mu/2,\qquad
    \max(\mu,1/2)<\nu<\min\bigl(1/\sigma,(1+\mu)/2\bigr),\\
    \max\left(\frac{\sigma+3}{1+3\nu},\frac{2}{1+\mu},\frac1{\mu+\nu}\right)
    <\tau<1/\nu .
  \end{gathered}
\end{equation}
The first interval is nonempty since \(\mu(1+\mu/2)<1\), \(\mu<1\)
and \(\sigma<2\). The three lower bounds in the second interval
are strictly below \(1/\nu\) by \(\nu\sigma<1\), \(2\nu<1+\mu\) and
\(\mu>0\), respectively. With the notation of~\eqref{eq:common} we
have \(a-\sigma-2h=\gamma-25\kappa=\tau(1+3\nu)-(\sigma+3)>0\), whence
\begin{equation}\label{eq:margins}
  \begin{gathered}
    1<\sigma<a<\tau<2,\quad \tau-a=h>0,\\
    a-\sigma>2h,\quad \gamma>25\kappa,\quad \sigma+\gamma=a+\kappa,\\
    2-\tau(1+\mu)<0,\quad h-\tau\mu<0,\\
    \tau-2+2h=\tau(1-2\nu)<0,\quad 2h-\tau<0.
  \end{gathered}
\end{equation}

In particular \(1/\tau>\nu>\mu\). The transverse choice of
\(\tau\) need not be admissible here. For instance, when
\(\mu=1/5\) and \(\nu=11/20\), the lower bound \(2/(1+\mu)=5/3\)
exceeds \((\sigma+3)/(1+3\nu)=82/53\). The choice \(\tau=7/4\)
gives \(h=3/80\), \(a=137/80\) and \(2-\tau(1+\mu)=-1/10\).

\subsection{Transfer in a fixed longitudinal potential}

The following radial transfer estimate holds throughout the
range~\eqref{eq:common}. The transverse problem uses the same
construction of the potential and the same finite matrix estimates.

\begin{lemma}[Radial transfer]\label{lem:transfer}
There is a smooth real radial \(V_*\in\mathcal{S}_\alpha\), equal to \(-R^{-\alpha}\) on a fixed
scaled subinterval of each sufficiently large dyadic well \(R<r<2R\). For each fixed depth
\(c>0\) there is a smooth radial potential \(P_c\) such that
\begin{equation}\label{eq:depth}
  (P_c-cV_*)^{(l)}(r)=O_*(r^{-\sigma-l})\qquad(l\ge0).
\end{equation}
At stage \(n\) write \(R=2^n\). Use radial measure \(dr\), kinetic energy \(-\partial_r^2\),
time \(u\), and tilt \((ub)^{-1-\nu}r\). For any band centre \(b_0>0\), let
\[
  2^{-1/4}\le b/b_0\le 2^{1/4},\quad
   T_n=R^\tau/b_0,\quad u=T_ns,\quad s_\pm=2^{\pm\tau/2}.
\]
On \(s_-\le s\le s_+\), for all sufficiently late stages, there are complex \(W_n(s,b)\) smooth into
\(H^2(0,\infty)\), supported in \(c_1R\le r\le C_1R\), and real \(\Lambda_n(s,b)\), with
\begin{equation}\label{eq:transfer}
  \begin{gathered}
    \|[i\partial_s+\Lambda_n-
    T_n(-\partial_r^2+P_c+(ub)^{-1-\nu}r)]W_n\|\lesssim_* R^{-\kappa},\\
    \|W_n\|=1+O_*(R^{-20\kappa}),\qquad
    \|\partial^l W_n\|\lesssim_*R^{l\kappa}\quad(l=1,2),\\
    |\Lambda_n|+|\partial\Lambda_n|\lesssim_* R^h,\qquad
    |\partial^2\Lambda_n|\lesssim_* R^{h+\kappa},\\
    \|W_{n+1}(s_-,b)-W_n(s_+,b)\|\lesssim_* R^{-\kappa}.
  \end{gathered}
\end{equation}
Here \(\partial^l\) denotes any \(l\) parameter derivatives in \(s,b\). Norms of \(W_n\),
its derivatives and the equation residual in~\eqref{eq:transfer} are in \(L^2(dr)\). The
bounds for \(\Lambda_n\) are scalar. The unbounded linear tilt acts only on compactly
supported test sections here. Neither \(P_c\) nor \(V_*\) depends on the band. Constants and
the first valid index may depend on \(c,b_0\).
\end{lemma}

Since \(T_ns_+=T_{n+1}s_-\), the last line of~\eqref{eq:transfer}
compares the two sections at the same physical time. For a
given stage the band centre fixes this time, so differentiation
in \(b\) introduces no boundary terms from completed stages.

The proof occupies Sections~\ref{sec:radial}--\ref{sec:crossing}.
Lemma~\ref{lem:barrier} gives small transmission
and bounds the inverse at the traversal scale
up to logarithms. We tune the standing waves in
Section~\ref{sec:well} and match their Cauchy data in
Lemma~\ref{lem:lift}. Finally we estimate the evolution
after restoring both links to the exterior wells.

\section{Transmission and the construction of the wells}\label{sec:radial}

\subsection{A common profile and the barrier problem}\label{sec:barrier}

We use the dyadic radii \(R_j=2^j\) for large indices and fix \(\rho=1/10\).
The symbols \(m_j,d_j\) will denote a radial mean and a transfer
coefficient, unrelated to the particle labels in Section~\ref{sec:tilts}.
On the barrier \(B_j=[(1-\rho)R_j,(1+\rho)R_j]\) the common profile is
\[
  V_*(r)=-R_j^{-2\sigma}(r-R_j)^2 .
\]
We continue the polynomial a fixed fraction of the radius past each endpoint. In the
well between \(B_j\) and \(B_{j+1}\) we interpolate by smooth convex combinations, using
disjoint cutoffs fixed in \(x=r/R_j\) near the two ends. The two polynomials thus join
a central plateau of height \(-R_j^{-\alpha}\) and fixed scaled length. We extend the
potential smoothly to a constant near zero. Since \(2-2\sigma=-\alpha\), the same scaled
profile works in every well, satisfies~\eqref{eq:symbol} and is independent of \(c\).

For fixed \(c>0\) the preliminary potential on each barrier is
\begin{equation}\label{eq:barrierheight}
  V_0(r)=\sqrt c\,R_j^{-\sigma}\lambda_j-cR_j^{-2\sigma}(r-R_j)^2,\qquad
                       1\le\lambda_j\le C\log R_j .
\end{equation}
We choose the height together with a frame for the Cauchy data at the
two ends. For \(L_0=-\partial_r^2+V_0\) our normalized data for \(u\) are
\[
  Q(u)=(P^{1/2}u,P^{-1/2}\partial_{\mathrm{out}}u),\qquad
   P=\sqrt c\,\rho R_j^{1-\sigma},
\]
where the derivative on both sides of a junction points out of the barrier.
In the same positively oriented orthonormal frame \(e_j,s_j\) at both ends we
write \(Q=Ae_j+Bs_j\), with subscripts \(-,+\) for the left and right endpoints.

\begin{lemma}[Barrier transmission]\label{lem:barrier}
One can choose \(\lambda_j,e_j,s_j\) such that all solutions
of \(L_0u=0\) are uniquely parametrized by arbitrary \(A_-,A_+\) and obey exactly
\begin{equation}\label{eq:barrierframe}
  B_-=\theta_j A_+,\qquad B_+=\theta_j A_-,
                     \qquad \theta_j=-R_j^{-\gamma}.
\end{equation}
Denote the solutions for inputs \((1,0),(0,1)\) by \(u_-,u_+\). They satisfy
\begin{equation}\label{eq:overlap}
  \begin{aligned}
   \|u_\pm\|&\lesssim_*R_j^{\sigma/2},\qquad
   \int_{B_j}|u_-u_+|\,dr\lesssim_* R_j^{\sigma-\gamma},\\
   \|u_\pm\|^2_{\text{half opposite the input}}&\lesssim_*R_j^{\sigma-\gamma}.
   \end{aligned}
\end{equation}
For \(L_0 z=g,\ A_-=A_+=0\) there is a unique solution and
\begin{equation}\label{eq:green}
  \|z\|\lesssim_*R_j^\sigma\|g\|,\qquad
         |B_-|+|B_+|\lesssim_*R_j^{\sigma/2}\|g\|.
\end{equation}

\end{lemma}

The inverse in~\eqref{eq:green} is of the order of the traversal
time up to logarithms. A loss of \(|\theta_j|^{-1}\) would cancel
the gain from small transmission when we match adjacent wells.

\begin{proof}
With \(b_c=c^{1/4}R_j^{-\sigma/2}\), \(\xi=b_c(r-R_j)\) and \(D=b_c\rho R_j\),
the equation becomes \(-u''+(\lambda-\xi^2)u=0\) in \(\xi\) on \([-D,D]\).
The right endpoint data are \(b_c^{1/2}(\sqrt D\,u,u'/\sqrt D)\). We
temporarily suppress the scalar factor. For the even and odd solutions
\(E,O\) with respective data \((1,0),(0,1)\) at zero, the Wronskian
identity gives determinant one for the two right endpoint columns. With
\(\xi_0=\sqrt\lambda,\ \xi_1=\sqrt{2\lambda+2}\) we have \(D>\xi_1\) for all large \(R_j\).

On \(\xi_1\le\xi\le D\) the Liouville transformation \(k=\sqrt{\xi^2-\lambda},\ dq=k\,d\xi,\ Z=\sqrt k\,u\) gives
\begin{equation}\label{eq:liouville}
  Z_{qq}+Z=\left(\frac{k''}{2k^3}-\frac{3(k')^2}{4k^4}\right)Z .
\end{equation}
Indeed, differentiating \(u=k^{-1/2}Z\) gives \(k^{1/2}Z_q-k'Z/(2k^{3/2})\), and the
terms in \(Z_q\) cancel on a second differentiation. The coefficient of \(Z\) on the
right of~\eqref{eq:liouville} is \(O(\xi^{-4})\) since \(k\asymp\xi\), \(k'=O(1)\) and
\(k''=O(1/\xi)\). Its \(L^1(dq)\) norm is uniformly bounded. Variation of constants
in the rotating frame therefore bounds both the transfer matrix and its inverse in
the variables \((Z,Z_q)\), uniformly equivalent here to \((\sqrt\xi\,u,u'/\sqrt\xi)\).

Between \(\sqrt{\lambda+1}\) and \(\xi_1\) the derivative of \(u'^2+k^2u^2\) is \((k^2)'u^2\),
so the energy increases by at most the ratio of the endpoint values of \(k^2\). The remaining
interval down to \(\xi_0\) has length at most one and bounded equation coefficient. From \(\xi_0\)
to the scaled endpoint data without the scalar factor, the transfer matrix and its inverse
thus grow at most polynomially in \(1+\lambda\). For unit endpoint data in these variables,
\begin{equation}\label{eq:allowed}
  |u(\xi)|\le C(1+\lambda)^C(1+\xi)^{-1/2}
                         \qquad (\xi_0\le\xi\le D).
\end{equation}

On \([0,\xi_0]\) both fundamental solutions are nonnegative, increasing and convex.
Comparison on \([0,\xi_0/2]\) with \(u''=(3\lambda/4)u\) bounds both data norms
at \(\xi_0\) from below by \(c_0(1+\lambda)^{-C}e^{c_0\lambda}\). The determinant
is one and the angle acute, so the two unit directions are exponentially close.
Since the condition number grows at most polynomially, the unit directions remain
exponentially close at the right endpoint. In particular the angle there tends to
zero. At \(\lambda=1\) both norms are bounded above and the sine of the oriented
angle is bounded below. The angle \(\eta\) varies continuously in \((0,\pi)\). Hence
\(\tan(\eta/2)=R_j^{-\gamma}\) at some point of \([1,C\log R_j]\) for \(C\) large enough.
We take the internal bisector for \(e_j\) and its positive quarter turn for \(s_j\).

We normalize \(E,O\) to \(E_0,O_0\) by requiring the actual right data to have \(A=1\). The right \(B\)
components are then \(\theta_j,-\theta_j\). At the left endpoint the even column is unchanged and the odd
column changes sign. Hence \(u_-=(E_0-O_0)/2\) and \(u_+=(E_0+O_0)/2\), which proves~\eqref{eq:barrierframe}.

After removal of the factor \(b_c^{-1/2}\) from both normalized solutions, their difference on \([\xi_0,D]\)
satisfies~\eqref{eq:allowed} with the additional factor \(2|\theta_j|\). On \([0,\xi_0]\) monotonicity
bounds both solutions by powers of the logarithm. For fixed \(0<x\le \xi_0\) we denote their values
in decreasing order by \(f(x)\) and \(g(x)\), retaining these names for the corresponding solutions.
Integration of \((g/f)'=\operatorname{Wr}(f,g)/f^2\) from \(x\) to \(\xi_0\) and monotonicity of \(f\) give
\[
  |f(x)^2-g(x)^2|
   \le 2 f(\xi_0)|f(\xi_0)-g(\xi_0)|+2\xi_0|\operatorname{Wr}(f,g)|
   \lesssim_*|\theta_j| .
\]
Here the integral term is estimated by \(f(x)^2\int_x^{\xi_0}f(s)^{-2}\,ds\le\xi_0-x\),
and the Wronskian has modulus \(2|\theta_j|\) in these units. The estimate
extends to zero. Nonnegativity gives \((f-g)^2\le |f^2-g^2|\), while the product
of the half-sum and half-difference is a quarter of the difference of squares.
Integration and reflection, followed by restoration of the squared amplitude
and the length scale, each contributing \(b_c^{-1}\), give~\eqref{eq:overlap}.

For the inhomogeneous estimate~\eqref{eq:green} we decompose the problem into its even
and odd parts on the half-interval. In the same units as above, \(f=E_0\) or \(O_0\)
with the common factor removed. Together with the homogeneous solution \(z_0\) with right
data \(s_j\), it forms a fundamental system of Wronskian one. For \(0\le x\le y\le D\)
the Green kernel is, up to sign, \(f(x)z_0(y)\), extended by symmetry. For \(y\le
\xi_0\) reduction of order bounds its modulus by \(|f(\xi_0)z_0(\xi_0)|+\xi_0\), since \(f(x)f(y)\int_y^{\xi_0} f^{-2}\le
\xi_0\). For \(y\ge \xi_0\) we use~\eqref{eq:allowed} and monotonicity on the inner
interval. Thus the kernel is \(O_*(((1+x)(1+y))^{-1/2})\) and its Hilbert--Schmidt
norm is bounded by a power of the logarithm. Restoring the factor \(b_c^{-2}\) gives
the operator norm bound. Green's identity against \(u_-,u_+\) and~\eqref{eq:overlap}
give both boundary estimates. Uniqueness follows from the nonvanishing Wronskians.
\end{proof}

\subsection{Tuning all wells by a lower-order perturbation}\label{sec:well}

In the well \(\mathcal{W}_j\) between \(B_j,B_{j+1}\) we extend~\eqref{eq:barrierheight}
with the end cutoffs of \(cV_*\). The change is \(O_*(R_j^{-\sigma})\) in scaled
smooth norms. On the plateau we subtract \(\eta R_j^{-\alpha}\chi(r/R_j)\),
where the fixed smooth nonnegative bump is nonzero and supported strictly
in the interior, leaving room for a second bump. The tuning interval is
\[
  \mathcal{N}=R_j^{1-\alpha/2},\qquad 0\le\eta\le C_0/\mathcal{N} .
\]
We need \(C_0\) independent of \(j\) to retain~\eqref{eq:depth}. On
the well, \(k_\eta(x)^2=-R_j^\alpha V_0(R_jx)\) has uniform positive
lower and upper bounds and uniformly bounded scaled derivatives for
large \(R_j\). Indeed, in scaled coordinates the well edges stay a fixed
distance from the barrier tops, and \(\sigma>\alpha\). We obtain the
bounds for \(0\le\eta\le1\) before fixing \(C_0\) and taking \(R_j\)
large. The frequency \(\mathcal{N}\) is independent of the particle count.

We choose the perturbation so that the real homogeneous solution \(f_j\) with left data
\(e_j\) has right data \(d_j e_{j+1}\), where \(0<c_1\le|d_j|\le C\). In the variables
\(dq=k_\eta\,dx\) and \(Z=\sqrt{k_\eta}\,f_j\) the equation is \(Z_{qq}+{\mathcal{N}}^2 Z=G Z\)
with \(G\) uniformly bounded as in~\eqref{eq:liouville}. By variation of constants
the transfer on \((Z,Z_q/\mathcal{N})\) is a rotation through an angle of magnitude
\(\mathcal{N}\int k_\eta\,dx\) up to \(O({\mathcal{N}}^{-1})\) in operator norm, also on
subintervals. The changes from \(Q\) to these coordinates at the edges are independent
of \(\eta\) and include the change of derivative orientation. After removal of the
factor \(R_j^{\alpha/4}\), both maps and their inverses are uniformly bounded. Since
\[
  \partial_\eta \int k_\eta\,dx=\int \frac{\chi(x)}{2k_\eta(x)}\,dx\ge c_2>0 ,
\]
we can choose \(C_0\) so large that the angle varies by more than \(4\pi\). After removal
of the common scales, the determinant of the propagated data against the target direction
is a sinusoid of amplitude bounded away from zero plus \(O({\mathcal{N}}^{-1})\). At
successive extrema the determinant has opposite signs, hence vanishes for an intermediate
parameter. The inverse bound gives the lower estimate for \(|d_j|\). The perturbation
affects only this well and is \(O(R_j^{-\alpha}/\mathcal{N})=O(R_j^{-\sigma})\) at every
fixed scaled derivative order. The leading profile is therefore common to all \(c\).

The transfer estimates and averaging of
the squared sine or cosine on the well give
\begin{equation}\label{eq:wellnorm}
  |f_j|\lesssim R_j^{\alpha/4},\quad |f'_j|\lesssim R_j^{-\alpha/4},
                    \qquad \int_{\mathcal{W}_j}|f_j|^2\,dr\asymp R_j^\sigma .
\end{equation}
In the \(q\) variable the frequency is \(\mathcal{N}\), the density is bounded above and below,
and the scaled error is \(O({\mathcal{N}}^{-1})\). The integral lower bound holds on each fixed
scaled interior interval. The upper bounds hold for arbitrary unit data at either edge. For
\(L_0 z=g\) with initial edge norm \(D_0\), variation of constants in a basis of Wronskian one gives
\begin{equation}\label{eq:forcing}
  |Q_{\mathrm{other}}(z)|+R_j^{-\sigma/2}\|z\|\lesssim
                                      D_0+R_j^{\sigma/2}\|g\|.
\end{equation}
The integrals up to any intermediate point pair the forcing
with homogeneous solutions of norm \(O(R_j^{\sigma/2})\).

For \(c=1\) in the tube the larger interval
\(0\le\eta\le1\) would suffice. The phase then
varies by at least \(c_2\mathcal N\), so the same
argument with consecutive extrema applies. The shorter
interval keeps the leading profile fixed even when
different edges require different values of \(c\).

\subsection{Normalized well functions and their energies}
We extend \(f_j\) across the adjacent barriers by the solutions
with near inputs \(1,d_j\), respectively, and zero remote inputs.
The extension by zero beyond these barriers is \(F_j^0\). We write
\(N_j=\|F_j^0\|,\ \phi_j=F_j^0/N_j,\ \Phi z=\sum z_j\phi_j\) for
finite sequences. The \(A\) traces agree but the \(B\) traces may
jump, so for now we use the functions only as elements of \(L^2\).
By~\eqref{eq:overlap} and~\eqref{eq:wellnorm}, with \(R_j=2^j\),
\begin{equation}\label{eq:gram}
  N_j\asymp_* R_j^{\sigma/2},\qquad
         \int|\phi_j\phi_{j+1}|\,dr\lesssim_*R_j^{-\gamma}.
\end{equation}
Nonadjacent supports have disjoint interiors. The squared mass of \(\phi_j\) outside
\([R_j,R_{j+1}]\) is \(O_*(R_j^{-\gamma})\), while the mass in a fixed scaled interior interval
is bounded below by an inverse power of the logarithm. Since \(r\asymp R_j\) on the support, the
mean \(m_j=\int r|\phi_j|^2\,dr\) lies inside the interval at distance at least \(c_1R_j/(1+\log
R_j)^C\) from either end. Hence
\[
  m_j\asymp R_j,\qquad \Delta_j=m_{j+1}-m_j>0,\qquad \Delta_j\asymp_* R_j .
\]

We now prescribe the forces at which adjacent diagonal
energies coincide. The intersections of the lines
\(F\mapsto E_j+Fm_j\), together with the condition
\(E_j\to0\), determine their intercepts. With the
barriers and the homogeneous solutions fixed, we set
\[
  \begin{gathered}
    F_j^*=R_j^{-a-1},\quad E_j=\sum_{i\ge j}F_i^*\Delta_i=O(R_j^{-a}),\\
    w(r)=\sum_j\frac{E_j\zeta(r/R_j)}
                     {\int\zeta(x/R_j)|\phi_j(x)|^2\,dx} ,
  \end{gathered}
\]
where \(\zeta\) is smooth, nonnegative, supported inside the plateau
and positive on a subinterval. Each denominator is bounded below by
an inverse power of the logarithm. Disjointness in the well interiors
gives \(\int w|\phi_j|^2\,dr=E_j\). Thus \(w^{(l)}=O_*(R_j^{-a-l})\) and
\begin{equation}\label{eq:diagonal}
  (E_{j+1}+Fm_{j+1})-(E_j+Fm_j)=(F-F_j^*)\Delta_j .
\end{equation}
Our potential is \(P_c=V_0+w\) with a fixed smooth core. The
cutoffs make all junctions smooth, and~\eqref{eq:barrierheight},
the short tuning interval and \(a>\sigma\) give~\eqref{eq:depth}.

\section{From boundary data to a tridiagonal operator}\label{sec:domain}

The normalized columns are close to orthogonal in
\(L^2\), but jumps of their traces would produce boundary
distributions under \(L_0\). Compatibility of the
inhomogeneous equations on either side of each junction
determines the nearest-neighbour matrix elements.

\subsection{The matrix and the domain estimate}

In the scalar problem \(p=0\) and \(Z=0\). In the transverse
problem we use~\eqref{eq:tube-scales} with \(p(r)=r^{-2\ell}\)
on the cells under consideration and a real parameter
\(Z\), eventually \(|z|^2\). In both cases we write
\[
  p_j=\int p(r)|\phi_j(r)|^2\,dr,\qquad D_F=w+Fr+pZ .
\]
In the transverse case \(p_j\asymp R_j^{-2\ell}\) by the
support and normalization of \(\phi_j\). We define the
symmetric tridiagonal matrix \(\mathsf{M}=\mathsf{M}(F,Z)\) by
\begin{equation}\label{eq:links}
 \begin{aligned}
    \mathsf{M}_{jj}&=E_j+Fm_j+p_j Z,\\
    J_j=\mathsf{M}_{j,j+1}&=\frac{\theta_{j+1}d_j}{N_jN_{j+1}},
      \qquad |J_j|\asymp_* R_j^{-a-\kappa}.
 \end{aligned}
\end{equation}
The estimate on \(J_j\) follows from \(\sigma+\gamma=a+\kappa\).
Before compression we work on finite sequences
supported sufficiently far above the first well.

\begin{lemma}[Matching the Cauchy data]\label{lem:lift}
Fix an index block of bounded width about \(n\). Put \(R=2^n\),
\(F=R^{-a-1}f\), and in the transverse case \(Z=R^\ell q\).
There is a column map \(\mathsf{P}=\mathsf{P}(F,Z)\), affine in its
arguments, with compactly supported \(H^2(0,\infty)\) columns. For a
coefficient vector \(z\) supported on the block,
\begin{equation}\label{eq:columns}
  \begin{aligned}
   \|(\mathsf{P}-\Phi)z\| &\lesssim_*R^{\sigma-a}\|z\|,\\
   \|[(L_0+D_F)\mathsf{P}-\mathsf{P}\mathsf{M}]z\|
                                  &\lesssim_* R^{\sigma-2a}\|z\|.
   \end{aligned}
\end{equation}
The bounds hold coefficientwise in \(f,q\). In particular the right
sides are bounded by \(O_*(R^{-2h})\|z\|\) and
\(O_*(R^{-a-2h})\|z\|\), respectively, with \(2h=24\kappa\).
The full matrix is used, including the two outgoing links. Each column
involves a bounded number of neighbouring cells.
\end{lemma}

Here \(z\) denotes a sequence. In the transverse problem its
entries will be functions of the transverse coordinate. We use
the physical parameters \(F,Z\) and retain the zero entries
on intervening and neighbouring cells. Thus the columns depend
neither on \(n\) nor on the compression boundary. In particular
\(\mathsf{P}\mathsf{M} z\) uses the same columns on any enlarged block.

\begin{proof}
We first assume \(\|z\|=1\) and \(f,q\) bounded. On the
supports in question \(D_F\) is \(O_*(R^{-a})\), since
the transverse term, when present, is \(O(R^{-\ell})\)
with \(\ell>a\). For \(g=\Phi\mathsf{M}z-D_F\Phi z\)
we then have \(\|g\|\lesssim_*R^{-a}\) and
\begin{equation}\label{eq:pairing}
  \int\phi_j g\,dr=J_{j-1}z_{j-1}+J_jz_{j+1}+O_*(R^{-a-\gamma})
\end{equation}
on every relevant row, including those just outside
the support of the input. Indeed, by~\eqref{eq:gram}
the pairing of \(\Phi\mathsf{M} z\) with \(\phi_j\) is
\((\mathsf{M} z)_j\) up to \(O_*(R^{-a-\gamma})\). The
diagonal contribution from \(D_F\Phi z\) is exactly
\((E_j+Fm_j+p_j Z)z_j\). The other pairings are controlled
by the multiplier norm and the absolute overlap.

We solve \(L_0v=g\) on each barrier with \(A=0\) at both ends and
denote the resulting traces by \(B^p\). In each well we solve \(L_0v=g\)
with left data \(A=0,\ B=B^p+\theta A_{\mathrm{opp}}^0\), where
\(A_{\mathrm{opp}}^0\) is the input of \(\Phi z\) at the far end of
the adjoining barrier. By~\eqref{eq:green} and~\eqref{eq:forcing}
the solutions have norm \(O_*(R^{\sigma-a})\) and endpoint data
\(O_*(R^{\sigma/2-a})\), since \(\gamma>a-\sigma\). In fact,
\[
 |\theta A_{\mathrm{opp}}^0|\lesssim_* R^{-\gamma-\sigma/2}
     =R^{\sigma/2-a-\kappa}.
\]
Thus the prescribed term satisfies the same bound as the forced data.

To determine the signs of the off-diagonal entries, we apply Green's
identity on well \(j\) and both adjacent barriers. This gives
\begin{equation}\label{eq:trace}
  \int\phi_j g\,dr=\sum_{\text{two near edges}}
                A^j(B_v^{\mathrm{well}}-B^p),\qquad
          (A^j_{\mathrm{left}},A^j_{\mathrm{right}})=(1,d_j)/N_j.
\end{equation}
With our derivative convention, the boundary form \([-\phi_jv'+\phi'_j v]_{\mathrm{left}}^{\mathrm{right}}\)
is the sum of the data determinants on a well and the negative of that sum
on a barrier. Each frame has determinant one. On the well \(B^j=0\), and on
the barriers \(A_v=0\). The remote endpoints thus contribute nothing. The
prescribed differences \(\theta A_{\mathrm{opp}}^0\) in~\eqref{eq:trace} give
\[
 \frac{\theta_jd_{j-1}}{N_jN_{j-1}}z_{j-1}
 +\frac{d_j\theta_{j+1}}{N_jN_{j+1}}z_{j+1},
\]
precisely the two off-diagonal terms of~\eqref{eq:pairing}. The
initial condition in the well already gives the first term at
the left edge. Subtracting this contribution from both sides
of~\eqref{eq:trace} and dividing by \(d_j/N_j\), we find a
discrepancy of \(O_*(R^{\sigma/2-a-\gamma})\) at the right edge.

We first match the \(A\) traces of the well corrections by adding
homogeneous solutions on the barriers. By~\eqref{eq:overlap} their
norm is \(O_*(R^{\sigma-a})\), and the changes in the \(B\) traces
are \(O_*(R^{\sigma/2-a-\gamma})\) by~\eqref{eq:barrierframe}. At each
remaining mismatch we add on the well side a homogeneous solution with data
\((0,\delta B)\) of the sign required for agreement. We multiply it by a scaled
cutoff equal to one near the edge and zero before the midpoint. Its norm is
\(O(R^{\sigma/2}|\delta B|)\), and~\eqref{eq:wellnorm} bounds the cutoff commutator by
\[
  C(R^{-1/2-\alpha/4}+R^{-3/2+\alpha/4})|\delta B|
                \lesssim R^{-\sigma/2}|\delta B|=O_*(R^{-a-\gamma}).
\]
The corrections are linear and local. They extend to adjacent pieces on which the
input vanished, with zero data beyond those pieces. We denote by \(\mathsf{P}z\)
the sum of \(\Phi z\) and these corrections. Since the last cutoff is constant
near the edge, only the \(B\) trace changes there. Agreement of \(A,B\) means
agreement of the values and physical first derivatives, including at the zero
extensions, because the derivative direction is common to both sides. Thus
the distributional second derivative is the piecewise \(L^2\) derivative,
even if \(\Phi z\) jumps. Hence \(L_0\mathsf{P}z=g+O_{L^2,*}(R^{-a-\gamma})\).
For the second estimate in~\eqref{eq:columns} we write
\[
 \begin{aligned}
 (L_0+D_F)\mathsf{P} z-\mathsf{P}\mathsf{M} z
   ={}& (L_0\mathsf{P} z-g)+D_F(\mathsf{P}-\Phi)z\\
      &-(\mathsf{P}-\Phi)\mathsf{M} z .
 \end{aligned}
\]
The last two terms are \(O_*(R^{\sigma-2a})\). Indeed, the corrections are
\(O_*(R^{\sigma-a})\) even on the enlarged block, where both \(D_F\) on the relevant
supports and the matrix have norm \(O_*(R^{-a})\). Since \(\gamma>a-\sigma\ge2h\),
this proves~\eqref{eq:columns}. The two expressions are respectively affine and
at most quadratic in \(f,q\), so interpolation on a fixed rectangle gives the
coefficient bounds. The coefficient columns of \(\mathsf{P}\) also belong to \(H^2\).
\end{proof}

\subsection{A common choice of signs}
Consecutive stages must use the same signed function on the well they
share. We therefore make a single choice of signs on the half-line
of indices for which all the links in~\eqref{eq:links} are negative.

Starting with the sign \(1\), we define
\(\epsilon_{j+1}=-\operatorname{sgn}(J_j)\epsilon_j\).
With \(E_\epsilon=\operatorname{diag}(\epsilon_j)\),
the two column maps and the matrix become
\(\Phi E_\epsilon,\mathsf{P} E_\epsilon,E_\epsilon\mathsf{M} E_\epsilon\).
We retain the original notation. The sign on the
common well is independent of the truncation.

After scaling the second line of~\eqref{eq:columns}
by \(R^\tau\), the cutoff error and the errors
from replacing \(\Phi\) have respective exponents
\[
 \tau-a-\gamma=-13\kappa-\varepsilon_0,\qquad
 \tau+\sigma-2a=-12\kappa-\varepsilon_0 .
\]
Both powers are summable over the stages even for
the limiting choice \(\varepsilon_0=0\) in the tube.

\section{The avoided crossing and the two outgoing links}\label{sec:crossing}

We follow one crossing of the diagonal energies on a time
interval independent of the velocity parameter. The only spectral
gap we need is that of a finite matrix. No spectral isolation
is required for the differential operator on the half-line.

The transfer between wells is visible in the restriction
of \(\mathsf{M}(F,0)\) to \(n,n+1\). After subtraction
of the mean diagonal energy and division by \(|J_n|\), we
obtain from~\eqref{eq:diagonal} the matrix and eigenvalues
\[
  B(\xi)=\begin{pmatrix}\xi&-1\\-1&-\xi\end{pmatrix},\qquad
  \xi=\frac{(F_n^*-F)\Delta_n}{2|J_n|},\qquad
  e_\pm(\xi)=\pm\sqrt{1+\xi^2}.
\]
Since \(B(\xi)^2=(1+\xi^2)I\), the lower spectral projection is
\((I-B(\xi)/\sqrt{1+\xi^2})/2\). Its first diagonal entry
\[
   \frac12\left(1-\frac{\xi}{\sqrt{1+\xi^2}}\right)
\]
is the squared amplitude in well \(n\). As \(F\) decreases
through \(F_n^*\), this weight falls from nearly one to
nearly zero (Figure~\ref{fig:crossing}). For the full
equation we also need a lower bound on the gap in a larger
block and decay of the eigenvector towards both ends.

\begin{figure}[htbp]
\centering
\small
\setlength{\unitlength}{1pt}
\begin{picture}(380,166)
  \thinlines
  \put(38,90){\vector(1,0){305}}
  \put(351,90){\makebox(0,0)[l]{\(\xi\)}}
  \linethickness{.55pt}
  \qbezier(63.5,26.75)(66,28)(68.5,29.25)
  \qbezier(71.5,30.75)(74,32)(76.5,33.25)
  \qbezier(79.5,34.75)(82,36)(84.5,37.25)
  \qbezier(87.5,38.75)(90,40)(92.5,41.25)
  \qbezier(95.5,42.75)(98,44)(100.5,45.25)
  \qbezier(103.5,46.75)(106,48)(108.5,49.25)
  \qbezier(111.5,50.75)(114,52)(116.5,53.25)
  \qbezier(119.5,54.75)(122,56)(124.5,57.25)
  \qbezier(127.5,58.75)(130,60)(132.5,61.25)
  \qbezier(135.5,62.75)(138,64)(140.5,65.25)
  \qbezier(143.5,66.75)(146,68)(148.5,69.25)
  \qbezier(151.5,70.75)(154,72)(156.5,73.25)
  \qbezier(159.5,74.75)(162,76)(164.5,77.25)
  \qbezier(167.5,78.75)(170,80)(172.5,81.25)
  \qbezier(175.5,82.75)(178,84)(180.5,85.25)
  \qbezier(183.5,86.75)(186,88)(188.5,89.25)
  \qbezier(191.5,90.75)(194,92)(196.5,93.25)
  \qbezier(199.5,94.75)(202,96)(204.5,97.25)
  \qbezier(207.5,98.75)(210,100)(212.5,101.25)
  \qbezier(215.5,102.75)(218,104)(220.5,105.25)
  \qbezier(223.5,106.75)(226,108)(228.5,109.25)
  \qbezier(231.5,110.75)(234,112)(236.5,113.25)
  \qbezier(239.5,114.75)(242,116)(244.5,117.25)
  \qbezier(247.5,118.75)(250,120)(252.5,121.25)
  \qbezier(255.5,122.75)(258,124)(260.5,125.25)
  \qbezier(263.5,126.75)(266,128)(268.5,129.25)
  \qbezier(271.5,130.75)(274,132)(276.5,133.25)
  \qbezier(279.5,134.75)(282,136)(284.5,137.25)
  \qbezier(287.5,138.75)(290,140)(292.5,141.25)
  \qbezier(295.5,142.75)(298,144)(300.5,145.25)
  \qbezier(303.5,146.75)(306,148)(308.5,149.25)
  \qbezier(311.5,150.75)(314,152)(316.5,153.25)
  \qbezier(63.5,153.25)(66,152)(68.5,150.75)
  \qbezier(71.5,149.25)(74,148)(76.5,146.75)
  \qbezier(79.5,145.25)(82,144)(84.5,142.75)
  \qbezier(87.5,141.25)(90,140)(92.5,138.75)
  \qbezier(95.5,137.25)(98,136)(100.5,134.75)
  \qbezier(103.5,133.25)(106,132)(108.5,130.75)
  \qbezier(111.5,129.25)(114,128)(116.5,126.75)
  \qbezier(119.5,125.25)(122,124)(124.5,122.75)
  \qbezier(127.5,121.25)(130,120)(132.5,118.75)
  \qbezier(135.5,117.25)(138,116)(140.5,114.75)
  \qbezier(143.5,113.25)(146,112)(148.5,110.75)
  \qbezier(151.5,109.25)(154,108)(156.5,106.75)
  \qbezier(159.5,105.25)(162,104)(164.5,102.75)
  \qbezier(167.5,101.25)(170,100)(172.5,98.75)
  \qbezier(175.5,97.25)(178,96)(180.5,94.75)
  \qbezier(183.5,93.25)(186,92)(188.5,90.75)
  \qbezier(191.5,89.25)(194,88)(196.5,86.75)
  \qbezier(199.5,85.25)(202,84)(204.5,82.75)
  \qbezier(207.5,81.25)(210,80)(212.5,78.75)
  \qbezier(215.5,77.25)(218,76)(220.5,74.75)
  \qbezier(223.5,73.25)(226,72)(228.5,70.75)
  \qbezier(231.5,69.25)(234,68)(236.5,66.75)
  \qbezier(239.5,65.25)(242,64)(244.5,62.75)
  \qbezier(247.5,61.25)(250,60)(252.5,58.75)
  \qbezier(255.5,57.25)(258,56)(260.5,54.75)
  \qbezier(263.5,53.25)(266,52)(268.5,50.75)
  \qbezier(271.5,49.25)(274,48)(276.5,46.75)
  \qbezier(279.5,45.25)(282,44)(284.5,42.75)
  \qbezier(287.5,41.25)(290,40)(292.5,38.75)
  \qbezier(295.5,37.25)(298,36)(300.5,34.75)
  \qbezier(303.5,33.25)(306,32)(308.5,30.75)
  \qbezier(311.5,29.25)(314,28)(316.5,26.75)
  \thinlines
  \put(190,90){\vector(0,1){16}}
  \put(190,90){\vector(0,-1){16}}
  \put(62,90){\line(0,-1){3}}
  \put(126,90){\line(0,-1){3}}
  \put(254,90){\line(0,-1){3}}
  \put(318,90){\line(0,-1){3}}
  \put(62,79){\makebox(0,0){\(-4\)}}
  \put(126,79){\makebox(0,0){\(-2\)}}
  \put(254,79){\makebox(0,0){\(2\)}}
  \put(318,79){\makebox(0,0){\(4\)}}
  \put(326,156){\makebox(0,0)[l]{\(e_+\)}}
  \put(326,24){\makebox(0,0)[l]{\(e_-\)}}
  \put(62,9){\makebox(0,0){well \(n\)}}
  \put(318,9){\makebox(0,0){well \(n+1\)}}
  \linethickness{.85pt}
  \qbezier(62,155.97)(70,152.09)(78,148.24)
  \qbezier(78,148.24)(86,144.39)(94,140.60)
  \qbezier(94,140.60)(102,136.80)(110,133.08)
  \qbezier(110,133.08)(118,129.36)(126,125.78)
  \qbezier(126,125.78)(134,122.19)(142,118.84)
  \qbezier(142,118.84)(150,115.49)(158,112.63)
  \qbezier(158,112.63)(166,109.74)(174,107.89)
  \qbezier(174,107.89)(182,106.04)(190,106.00)
  \qbezier(190,106.00)(198,106.04)(206,107.89)
  \qbezier(206,107.89)(214,109.74)(222,112.63)
  \qbezier(222,112.63)(230,115.49)(238,118.84)
  \qbezier(238,118.84)(246,122.19)(254,125.78)
  \qbezier(254,125.78)(262,129.36)(270,133.08)
  \qbezier(270,133.08)(278,136.80)(286,140.60)
  \qbezier(286,140.60)(294,144.39)(302,148.24)
  \qbezier(302,148.24)(310,152.09)(318,155.97)
  \qbezier(62,24.03)(70,27.91)(78,31.76)
  \qbezier(78,31.76)(86,35.61)(94,39.40)
  \qbezier(94,39.40)(102,43.20)(110,46.92)
  \qbezier(110,46.92)(118,50.64)(126,54.22)
  \qbezier(126,54.22)(134,57.81)(142,61.16)
  \qbezier(142,61.16)(150,64.51)(158,67.37)
  \qbezier(158,67.37)(166,70.26)(174,72.11)
  \qbezier(174,72.11)(182,73.96)(190,74.00)
  \qbezier(190,74.00)(198,73.96)(206,72.11)
  \qbezier(206,72.11)(214,70.26)(222,67.37)
  \qbezier(222,67.37)(230,64.51)(238,61.16)
  \qbezier(238,61.16)(246,57.81)(254,54.22)
  \qbezier(254,54.22)(262,50.64)(270,46.92)
  \qbezier(270,46.92)(278,43.20)(286,39.40)
  \qbezier(286,39.40)(294,35.61)(302,31.76)
  \qbezier(302,31.76)(310,27.91)(318,24.03)
\end{picture}
\caption{The central two wells in units of \(\lvert J_n\rvert\).
The dashed lines are the diagonal energies after centring. The solid
curves are the two eigenvalues. Time increases to the right. The
lower branch changes wells at a minimum gap of \(2\), corresponding
to \(2\lvert J_n\rvert\) before rescaling.}
\label{fig:crossing}
\end{figure}

\subsection{The spectral gap of the compressed matrix}

In the time variables \(T=R^\tau/b_0,\ u=Ts\) we have
\[
  F=(ub)^{-1-\nu}=R^{-a-1}f,\quad f=(sb/b_0)^{-1-\nu},\qquad
   L=TR^{-a}=R^h/b_0 .
\]
At \(b=b_0\) the extreme values of \(f\) are \(2^{\pm(a+1)/2}\). On the whole band \(2^{-a-1}<f<2^{a+1}\)
since \(\tau/2+1/4<\tau\). At \(s_-\) we have \(f>1\), and at \(s_+\) we have \(f<1\), all with fixed margins.

We compress \(R^a\mathsf{M}(F,0)\) to the indices \(n-K_0,\ldots,n+1+K_0\) with \(K_0=12\). For
the resulting matrix \(\mathsf{B}\) we denote the lowest eigenvalue by \(\lambda\) and the positive
real unit eigenvector by \(u_0\). The reduced inverse of \(\mathsf{B}-\lambda\) is denoted by
\(S\), with value zero on \(u_0\). For derivatives in \(s,b\) of order \(0\le l\le4\) we have
\begin{equation}\label{eq:gap}
  \begin{aligned}
   \|\partial^l \mathsf{B}\|&\lesssim_*1,\qquad \operatorname{gap}(\lambda)\gtrsim_*R^{-\kappa},\\
   \|\partial^l u_0\|&\lesssim_*R^{l\kappa},\qquad
   \|\partial^l S\|\lesssim_*R^{(l+1)\kappa},\\
   |\partial^l\lambda|&\lesssim_*R^{(l-1)\kappa}\quad(l\ge1).
   \end{aligned}
\end{equation}
We write \(\mathcal J_n=\{n-K_0,\ldots,n+1+K_0\}\) for the retained indices and \(\Pi=u_0u_0^t\)
for the lowest spectral projection. To prove~\eqref{eq:gap} we first note that the links have
size \(\asymp_*R^{-\kappa}\). Perron's theorem applied to a large scalar minus \(\mathsf{B}\)
gives simplicity and positivity. By~\eqref{eq:diagonal} the diagonal entries decrease up
to \(n\) and increase after \(n+1\). Each of these steps is bounded below in modulus by an
inverse power of the logarithm. At the stage endpoints this also holds for the central step.

With \(m_0\) the smallest diagonal entry, the row sums give the lower bound \(m_0+g_0\),
\(g_0\gtrsim_*1\), on the block remaining after deletion of the two central indices. The
eigenvalues \(\lambda_-\le\lambda_+\) of the central block satisfy \(\lambda\le\lambda_-\le m_0\)
and \(\lambda_+-\lambda_-\ge2R^a|J_n|\). In the quadratic form we absorb the cross
term at a cost of \(g_0/2\) on the outside and \(O_*(R^{-2\kappa})\) on the centre.
Indeed, if \(V_c\) couples the centre to the outside, the min--max principle gives
\[
 \begin{aligned}
 \lambda_2(\mathsf{B})-\lambda
 &\ge\min\{\lambda_+-\lambda_--2\|V_c\|^2/g_0,\,
                    m_0+g_0/2-\lambda_-\}\\
 &\gtrsim_*R^{-\kappa}.
 \end{aligned}
\]
Differentiation of the resolvent on a locally fixed circle about the lowest eigenvalue
with radius half the gap gives \(O_*(R^{l\kappa})\) for the derivatives of the
spectral projection. Projecting the base-point eigenvector and normalizing gives the
corresponding eigenvector bounds. The eigenvalue estimates follow by differentiating
\(\partial\lambda=u_0^t(\partial \mathsf{B})u_0\). The constant Laurent coefficient
of \((\mathsf{B}-\lambda-z)^{-1}\) on the circle gives the bounds on \(S\).

Equivalently, these bounds follow by induction from \((\mathsf{B}-\lambda)S=1-\Pi\)
and \(\Pi S=0\). After differentiation the first identity determines the
component in \(1-\Pi\) at the cost of one further factor \(S\), while the
second determines the component in \(\Pi\) from lower derivatives of \(S\).

At either endpoint the smallest diagonal entry is separated from
the others by an inverse power of the logarithm. On the complement
of its coordinate the eigenvector equation thus has an inverse
bounded by a power of the logarithm and a forcing term of size
\(O_*(R^{-\kappa})\). The same estimate follows by comparing the
two rank-one projections via the resolvent identity. Positivity
in our fixed basis now gives \(u_0=e_n+O_*(R^{-\kappa})\) on
the left and \(u_0=e_{n+1}+O_*(R^{-\kappa})\) on the right.

\subsection{Decay towards the ends of the block}
We denote the distance to the two central sites by \(d_i^*=\operatorname{dist}(i,\{n,n+1\})\). The
inverse of the outside principal block of \(\mathsf{B}-\lambda\) has entries \(O_*(R^{-\kappa|i-j|})\).
Indeed, the inverse diagonal is bounded by a power of the logarithm, and the Neumann series starts
with at least \(|i-j|\) links and has a geometric tail of ratio \(O_*(R^{-\kappa})\). The formula
for the derivative of the inverse and the diagonal derivative bound give the same estimates
for the first derivatives. Solving both outside systems in terms of the central entries gives
\begin{equation}\label{eq:tails}
  |(u_0)_i|\lesssim_*R^{-\kappa d_i^*},\qquad
   |(\partial u_0)_i|\lesssim_* R^\kappa R^{-\kappa d_i^*}.
\end{equation}
More generally, in \((\mathsf{B}-\lambda)x=y\), if the central entries of \(x\) are \(O_*(A_0)\) and
the outside entries of \(y\) are \(O_*(A_0R^{-\kappa d_i^*})\), the same inverse gives
\(|x_i|\lesssim_* A_0R^{-\kappa d_i^*}\), using \(|i-j|+d_j^*\ge d_i^*\).

Only the triangle inequality for finite sums is needed, so the
argument extends to entries in a fixed normed space. We use this
form for the oscillator correction in Section~\ref{sec:transverse}.

\subsection{Adiabatic transport and the radial estimate}

The derivative of a real unit eigenvector is orthogonal
to the eigenvector. Differentiation and the reduced
inverse each cost \(O_*(R^\kappa)\), and the factor
\(L^{-1}\) compensates for both losses. We therefore set
\[
  \chi_1=iL^{-1}S\partial_s u_0,\qquad
   A_\parallel=u_0+\chi_1,\qquad \Lambda_n=L\lambda .
\]
Since \(u_0^t\partial_s u_0=0\),
\[
  \begin{gathered}
    (i\partial_s-L(\mathsf{B}-\lambda))A_\parallel
         =i\partial_s\chi_1,\\
    \|\partial^l\chi_1\|\lesssim_*R^{(l-10)\kappa}\quad(0\le l\le2).
  \end{gathered}
\]
The residual is \(O_*(R^{-9\kappa})\). The estimate off
the central sites with \(y=iL^{-1}\partial_s u_0\) gives
\(|(\chi_1)_i|\lesssim_*R^{-10\kappa}R^{-\kappa d_i^*}\).
After extension of the coefficients by zero, the contribution
of the two omitted links to the scaled equation is therefore
\begin{equation}\label{eq:leakage}
  O_*(R^{h-\kappa-K_0\kappa})=O_*(R^{-\kappa}).
\end{equation}

We pass to the radial equation by taking \(W_n=\mathsf{P}(F,0)A_\parallel\). On the
compressed block \(L\mathsf{B}=T\mathsf{M}\). Applying the column map to the residual,
including~\eqref{eq:leakage}, introduces two further errors. Differentiating the column map gives
\(O_*(R^{-2h})\), and the error in the differential equation is \(O_*(TR^{-a-2h})=O_*(R^{-h})\).
Indeed, \(\partial\mathsf{P}=\partial(\mathsf{P}-\Phi)\) and \(f\) has bounded
derivatives throughout the band. This proves the first line of~\eqref{eq:transfer}.

For the norm estimate, \eqref{eq:gram} gives \(\|\Phi^*\Phi-1\|\lesssim_*R^{-\gamma}\)
on the block. By~\eqref{eq:columns} and \(u_0\perp\chi_1\),
\[
  \|W_n\|^2=1+\|\chi_1\|^2+O_*(R^{-\gamma}+R^{-2h})
            =1+O_*(R^{-20\kappa}).
\]
Parameter derivatives act on the coefficients of \(\mathsf P\) or on
\(A_\parallel\). By the column estimates and~\eqref{eq:gap}, each derivative
of order \(l\le2\) is \(O_*(R^{l\kappa})\). For \(\Lambda_n=L\lambda\) the
bounds of orders zero, one and two are \(O_*(R^h),O_*(R^h),O_*(R^{h+\kappa})\),
respectively. Each section is a finite linear combination of fixed compactly
supported \(H^2\) columns with smooth coefficients. At \(T_n s_+=T_{n+1}s_-\)
the two sections are within \(O_*(R^{-\kappa})\) in \(L^2\) of the
same signed \(\phi_{n+1}\). This comparison requires no differentiation
across the junction. It proves the last estimate in~\eqref{eq:transfer}
and completes the proof of Lemma~\ref{lem:transfer}.\hfill\(\square\)

The factor \(R^{11\kappa}\) in the scaled hopping
explains the width of the block. Reaching either end
from the central pair requires twelve links. With only
eleven links on either side the same argument would
give \(O_*(1)\) for the error, and retaining just
the central wells would give a still larger bound.

\section{A pair confined to a tube}\label{sec:transverse}

\subsection{The three-particle Hamiltonian}
We use the scales in~\eqref{eq:tube-scales}. In the coordinates
of Theorem~\ref{thm:main} the three-particle Hamiltonian is
\begin{equation}\label{eq:tube-hamiltonian}
 H=-\Delta_X-\Delta_Y+V(Y)+U(X+Y/2)
\end{equation}
with \(V=V_{12}\), \(U=V_{23}\) since \(X+Y/2=q_3-q_2\), and \(V_{13}=0\). We choose a
smooth even potential \(U\) equal to \(-2 X_1^{-\nu}/\nu\) in a cone about the positive
first axis for large \(|X|\) and extend it by reflection to the opposite cone. Smooth
angular and radial cutoffs give \(U\in\mathcal{S}_\nu\). We take \(I\) strictly inside the
cone with a positive angular margin. For \(|Y|=o(t)\) the segment from \(tv\) to \(tv+Y/2\)
then lies where \(U\) depends only on its first coordinate. Hence for \(X=tv,\ v\in I\),
\begin{equation}\label{eq:tube-expansion}
 U(X+Y/2)=U(tv)+F(t,v)y+O(t^{-2-\nu}y^2),\qquad F(t,v)=(tv_1)^{-1-\nu}.
\end{equation}
The pair potential on a tube \(y\gg1,\ |z|\le c_0y\) is
\begin{equation}\label{eq:tube-potential}
 V(Y)=V_0(y)+w(y)+p(y)|z|^2,\qquad p(y)=y^{-2\ell}.
\end{equation}
We multiply~\eqref{eq:tube-potential} by a smooth angular cutoff supported
in \(|z|\le2c_0y\) and equal to one on the tube, reflect through the origin
and continue smoothly and evenly near zero. On the support of the cutoff,
\[
 |\partial_y^i\partial_z^\gamma(y^{-2\ell}|z|^2)|
 \le C_{i,\gamma}y^{2-2\ell-i-|\gamma|}.
\]
Each derivative of the cutoff contributes an inverse power of the
radius. Since \(2\ell>2+\alpha\), the transverse term belongs to
\(\mathcal{S}_\alpha\). For the longitudinal part we take \(r=y\)
and \(c=1\) in Sections~\ref{sec:radial}--\ref{sec:domain}, so that
\(V_0+w=P_1\) on the tube. The same symbol bounds hold after angular
localization since \(|Y|\asymp y\) there. A constant extension
of \(P_1\) in the transverse directions would have no decay as
\(|z|\to\infty\) at fixed \(y\). The cutoff permits decay in these
directions while retaining the quadratic confinement on the tube.
Both potentials are bounded, so the Hamiltonian has domain \(H^2\).

More precisely, \(I\) is a sufficiently small closed
ball about the first unit vector, contained in
the cone and satisfying \(2^{-1/4}<v_1<2^{1/4}\).
In Lemma~\ref{lem:transfer} we take \(u=t\),
\(b=v_1\) and \(b_0=1\). Thus \(T_n=R^\tau\) and
\[
  I_n^t=[s_-T_n,s_+T_n],\qquad
  s=t/T_n,\qquad v=X/t,\qquad f=(sv_1)^{-1-\nu}.
\]
The matrix \(\mathsf{B}\) of Section~\ref{sec:crossing}
corresponds to \(Z=0\). The remaining diagonal term involves
\[
 C=\operatorname{diag}_{j\in\mathcal J_n}(R^{2\ell}p_j),
 \qquad c_1\,1\le C\le c_2\,1
\]
for positive constants \(c_1,c_2\). From now on in this section
\(\partial\) denotes any derivative in \(s,v\).

\subsection{Transport of the transverse ground state}

As the wave passes from one well to the next, the transverse frequency varies.
We use the oscillator to correct the derivative of the Gaussian within the lowest
matrix eigenspace and the reduced matrix inverse to correct the perpendicular error.

We introduce \(z=R^{\ell/2}\zeta\) by the unitary dilation \((\mathcal D_R
g)(z)=R^{-(d-1)\ell/4}g(R^{-\ell/2}z)\). In the variable \(s\) the generator
of the compressed evolution, including the transverse kinetic energy, is
\begin{equation}\label{eq:osc-matrix}
 L \mathsf{B}+D\mathcal C,\qquad
 L=R^{12\kappa},\quad D=R^{4\kappa},\qquad
 \mathcal C=-\Delta_\zeta+C|\zeta|^2.
\end{equation}
Indeed, \(T_n R^{-a}=L,\ T_nR^{-\ell}=D\). With \(d_\perp=d-1\) we set
\[
 c_* =u_0^t C u_0,\quad \omega=\sqrt{c_*},\quad e=d_\perp\omega,\quad
 G=(\omega/\pi)^{d_\perp/4}\exp(-\omega|\zeta|^2/2).
\]
The scalar oscillator \(\mathcal C_*=-\Delta_\zeta+c_*|\zeta|^2\) satisfies
\begin{equation}\label{eq:osc-ground}
 (\mathcal C_*-e)G=0,\qquad
 (\mathcal C_*-e)G_s=4\omega G_s.
\end{equation}
Both identities follow by putting \(r'=|\zeta|^2\) and conjugating
the scalar operator by the Gaussian. On a polynomial \(P\) we obtain
\[
 G^{-1}(\mathcal C_*-e)(G P(r'))
    =-4r'P''(r')+(4\omega r'-2d_\perp)P'(r').
\]
The identities correspond to \(1\) and
\(G_s/G=\omega_s(d_\perp/(4\omega)-r'/2)\), respectively. In dimension
one \(G=1,\ e=0,\ G_s=0\) and there is no transverse variable.

In~\eqref{eq:osc-matrix} the component orthogonal to \(u_0\) of
\(\mathcal C(u_0G)\) is \((C-c_*1)u_0|\zeta|^2G\). For the projected derivative
of \(G\) we invert the shifted oscillator by dividing by \(4\omega\).
On the orthogonal complement of the matrix ground state we use \(S\).
After removal of the scalar dynamical phase the corrected amplitude is
\begin{equation}\label{eq:osc-corrector}
 \begin{split}
 G_1&=\frac{i}{4D\omega}G_s,\qquad H_g=G+G_1,\\
 \chi&=L^{-1}S\left[i(u_0)_s H_g-D(C-c_*1)u_0|\zeta|^2 H_g\right],\\
 A&=u_0 H_g+\chi .
 \end{split}
\end{equation}
The argument of \(S\) is orthogonal to \(u_0\) by reality and normalization.
The estimates hold in any fixed Schwartz seminorm in \(\zeta\), since the
amplitudes are polynomials of bounded degree times Gaussians with frequencies
in a compact subset of \((0,\infty)\). By~\eqref{eq:gap}, for \(0\le r\le2\),
\begin{equation}\label{eq:osc-bounds}
  \begin{aligned}
    \|\partial^r G\|&\lesssim_*R^{r\kappa},&
    \|\partial^r G_1\|&\lesssim_* R^{(r-3)\kappa},\\
    \|\partial^r\chi\|&\lesssim_* R^{(r-7)\kappa},&
    \|\partial^r A\|&\lesssim_* R^{r\kappa}.
  \end{aligned}
\end{equation}
For instance, \(S\) costs \(R^\kappa\) and the bracket in~\eqref{eq:osc-corrector}
costs \(R^{4\kappa}\). For the residual \(\mathcal E\) we obtain by substitution
\begin{equation}\label{eq:osc-residual}
 \begin{split}
 \mathcal E&=(i\partial_s-L(\mathsf{B}-\lambda)-D(\mathcal C-e))A\\
   &=i u_0(G_1)_s+i\chi_s-D(\mathcal C-e)\chi,\\
 \|\mathcal E\|&\lesssim_* R^{-2\kappa}.
 \end{split}
\end{equation}
The three terms are \(O_*(R^{-2\kappa})\), \(O_*(R^{-6\kappa})\) and
\(O_*(R^{-3\kappa})\), respectively. Here~\eqref{eq:osc-ground} cancels \(iG_s\), and
\(L(\mathsf{B}-\lambda)\chi\) cancels the remaining perpendicular term. For the two
links omitted by compression, \eqref{eq:tails} and its inhomogeneous version applied
to~\eqref{eq:osc-corrector} give \(\|\chi_j\|\lesssim_* R^{-7\kappa}R^{-\kappa d_j^*}\).
After extension of \(A\) by zero, restoring both links therefore contributes
\begin{equation}\label{eq:osc-leak}
 O_*(L R^{-\kappa}R^{-K_0\kappa})=O_*(R^{-\kappa}).
\end{equation}
Thus the loss through the outer links is summable over the stages.

\subsection{The packet in physical coordinates and its endpoint values}

In physical coordinates the packet at fixed \(s,v\) is
\[
 W_n(s,v;y,z)=\mathsf{P}(F,|z|^2)\mathcal D_R A(s,v;\cdot).
\]
With \(\Lambda_n=L\lambda+D e\) and
\(H_F^{\mathrm{tube}}=L_0+w+Fy+p|z|^2-\Delta_z\)
on the support in \(y\), we claim that
\begin{equation}\label{eq:tube-lift}
 \big\|[\,i\partial_s+\Lambda_n-T_n H_F^{\mathrm{tube}}\,] W_n\big\|_{L^2_Y}
 \lesssim_* R^{-\kappa}.
\end{equation}
We apply the column map to~\eqref{eq:osc-residual}--\eqref{eq:osc-leak}. For \(\mathsf{P}\)
in~\eqref{eq:columns}, \(q\) becomes \(|\zeta|^2\), and~\eqref{eq:osc-bounds}
controls every polynomial factor. The equation error in~\eqref{eq:columns} contributes
\(O_*(T_nR^{-a-24\kappa})=O_*(R^{-12\kappa})\), and \(\mathsf{P}_s\) is \(O_*(R^{-24\kappa})\)
since \(\Phi\) is fixed. The commutator with \(-T_n\Delta_z\) is \(O_*(D R^{-24\kappa})\)
by the coefficient estimates in~\eqref{eq:columns} and the dilation. Indeed, the two
terms in scaled variables involve \(\Delta_\zeta \mathsf{P}\) and \(2\nabla_\zeta
\mathsf{P}\cdot\nabla_\zeta\), so only \(\mathsf{P}-\Phi\) contributes. This proves~\eqref{eq:tube-lift}. We also obtain
\begin{equation}\label{eq:tube-norm}
 \|W_n\|_2=1+O_*(R^{-3\kappa}),\qquad
 \|\partial^r W_n\|_{L^2_Y}\lesssim_* R^{r\kappa}\quad (r=1,2).
\end{equation}
The norm estimate follows from~\eqref{eq:gram}, \eqref{eq:columns} and~\eqref{eq:osc-corrector}.
The support lies in \(cR\le y\le CR\). Outside \(|z|\le c_0 y\) the mass and every fixed
polynomially weighted norm decay faster than any inverse power of \(R\) by the Gaussian factor
\(\exp(-cR^{2-\ell})\) and \(\ell<2\). The constants \(c,C\) may depend on the fixed block size.

At the right endpoint of stage \(n\) the packet differs in norm by \(O_*(R^{-\kappa})\) from
\begin{equation}\label{eq:tube-junction}
 \phi_{n+1}(y)\left(\frac{\sqrt{p_{n+1}}}{\pi}\right)^{d_\perp/4}
                  \exp(-\sqrt{p_{n+1}}\,|z|^2/2),
\end{equation}
in the fixed sign convention. Indeed, \(u_0\) differs from the coordinate vector by
\(O_*(R^{-\kappa})\), and \(c_*\) differs from \(R^{2\ell}p_{n+1}\) by the same order.
The normalized Gaussian depends smoothly in \(L^2\) on the frequency in the fixed compact
interval. Undoing the dilation gives~\eqref{eq:tube-junction} for that coordinate. At
the left endpoint of stage \(n+1\) the scaled frequency has changed, but the physical
Gaussian in~\eqref{eq:tube-junction} is the same. The estimates are uniform in \(v\).

Thus consecutive sections differ at their common endpoint by
\(O_*(R^{-\kappa})\) in \(L^2\). For \(d=1\) the perpendicular
correction in~\eqref{eq:osc-corrector} reduces to the scalar correction
of Section~\ref{sec:crossing}. In higher dimensions the oscillator
term accounts for the weaker norm estimate~\eqref{eq:tube-norm}.

\section{Scattering states of the three-particle Hamiltonian}\label{sec:three}
\subsection{Superposition in the external velocity}

We superpose the packets over external velocities to obtain a
square-integrable state. The external kinetic energy then differentiates the phase
accumulated over all earlier crossings as well as the current amplitude.

We take \(g\in C_c^\infty(\operatorname{int} I)\) with \(\int|g|^2=1\).
Starting at the left endpoint \(t_0\) of a sufficiently late
stage, we integrate at fixed \(v\) to obtain the continuous phase
\begin{equation}\label{eq:tube-history}
 \Theta_{\mathrm{tot}}(t,v)=\int_{t_0}^t U(rv)\,dr+
 \int_{t_0}^t T_{n(r)}^{-1}
        \Lambda_{n(r)}(r/T_{n(r)},v)\,dr,
\end{equation}
where \(n(r)\) is the stage containing \(r\). With \(v=X/t\) our comparison state is
\begin{equation}\label{eq:tube-packet}
 \Psi(t,X,Y)=t^{-d/2}e^{i|X|^2/(4t)}
          g(v)e^{-i\Theta_{\mathrm{tot}}(t,v)}W_n(t/T_n,v;Y).
\end{equation}
We take right limits at the junctions. By~\eqref{eq:tube-norm}--\eqref{eq:tube-junction}
we have \(\|\Psi(t)\|\to1\) and the jump norms are summable. On each open
stage the packet belongs to \(H^2\) and is differentiable in \(L^2\) by
Lemma~\ref{lem:lift}, smoothness of the finite-dimensional amplitudes and the
Gaussian estimates. For fixed \(t\) the support meets only finitely many junctions.

\subsection{Cook's estimate for the full Hamiltonian}

The comparison state satisfies
\begin{equation}\label{eq:tube-cook}
 \sum_n\int_{I_n^t}\|(i\partial_t-H)\Psi(t)\|_2\,dt<\infty.
\end{equation}
The unitary map \(a(v)\mapsto t^{-d/2}\exp(i|X|^2/(4t))a(X/t)\) conjugates \(i\partial_t+\Delta_X\)
to \(i\partial_t|_v+t^{-2}\Delta_v\). Differentiating the phase in~\eqref{eq:tube-history}
cancels \(U(tv)\) and supplies \(\Lambda_n/T_n\) in~\eqref{eq:tube-lift}. The contribution
of~\eqref{eq:tube-lift} integrated over one stage is thus \(O_*(R^{-\kappa})\). Replacing
the tube potential by \(V\) gives a rapidly decreasing error by the Gaussian estimate
following~\eqref{eq:tube-norm}. The expansion~\eqref{eq:tube-expansion} holds on the
tube at all sufficiently late stages since \(R/T_n\to0\). Its integrated remainder is
\[
 O(T_n^{-1-\nu}R^2)=O(R^{1-a}).
\]
Outside the tube the Gaussian decay and boundedness of \(U\) again control the error.

For the external Laplacian we need velocity derivatives of the full phase.
By~\eqref{eq:gap}, \eqref{eq:osc-ground} and geometric summation over the stages,
\begin{equation}\label{eq:tube-derivatives}
  \begin{aligned}
    \|\partial_v\Theta_{\mathrm{tot}}\|_\infty
          &\lesssim_*t^{1-\nu}+R^{12\kappa},\\
    \|\partial_v^2\Theta_{\mathrm{tot}}\|_\infty
          &\lesssim_*t^{1-\nu}+R^{13\kappa}.
  \end{aligned}
\end{equation}
The second derivative of \(D e\) is \(O_*(R^{6\kappa})\).
Together with~\eqref{eq:tube-norm} these estimates give
\[
 \int_{I_n^t}t^{-2}
 \|\Delta_v(g e^{-i\Theta_{\mathrm{tot}}}W_n)\|_{L^2_{v,Y}}\,dt
 \lesssim_* T_n^{1-2\nu}+R^{24\kappa-\tau}.
\]
Both powers are strictly negative in \(R\), by \(\nu>1/2\) and \(24\kappa-\tau=-\sigma-12\kappa\).
This proves \eqref{eq:tube-cook}.

On each open stage the norm of the derivative of \(e^{itH}\Psi(t)\) equals the integrand
in~\eqref{eq:tube-cook}. Including the jumps, the total variation on the tail tends to zero. Hence
\begin{equation}\label{eq:tube-limit}
 u=\lim_{t\to\infty}e^{itH}\Psi(t),\qquad
 \|u\|=1,\qquad \|e^{-itH}u-\Psi(t)\|\to0.
\end{equation}
In particular \eqref{eq:tube-localization} holds.

\subsection{Time translations and the spectral measure}

We compute the spectral measure by time translation. For fixed real \(r\) we have in \(L^2_{X,Y}\)
\begin{equation}\label{eq:tube-shift}
 \Psi(t+r)-e^{-ir|X/t|^2/4}\Psi(t)\longrightarrow0.
\end{equation}
The free quadratic phases differ by \(-r|X/t|^2/4+O_r(t^{-1})\) on the support. The velocity
argument changes by \(O_r(t^{-1})\), so by~\eqref{eq:tube-derivatives} the resulting phase
change is \(O_{r,*}(t^{-\nu}+R^{12\kappa-\tau})\). The change at fixed velocity has the
same bound by~\eqref{eq:tube-history}. The change in \(W_n\) is \(O_{r,*}(R^\kappa/T_n)\)
by~\eqref{eq:tube-norm}, plus \(O_*(R^{-\kappa})\) if the time interval crosses a junction. The
dilation factor and the smooth cutoff give vanishing errors as well. This proves~\eqref{eq:tube-shift}.
With our convention for the inner product, \eqref{eq:tube-limit}--\eqref{eq:tube-shift} yield
\[
 \langle u,e^{-irH}u\rangle=\int_I e^{-ir|v|^2/4}|g(v)|^2\,dv.
\]
The right side is the Fourier transform of the pushforward of \(|g|^2dv\) by
\(|v|^2/4\). This measure is absolutely continuous since \(v_1\) stays positive.
Uniqueness of Fourier transforms of finite measures gives \(u\in\mathcal{H}_{\ac}(H)\).

In fact the construction embeds \(L^2(I)\) isometrically as a reducing subspace.
Equations~\eqref{eq:tube-packet} and~\eqref{eq:tube-limit} define a linear map \(\Omega g\)
on smooth compactly supported profiles, since the potentials, signs and phases are
independent of \(g\). This map is isometric by~\eqref{eq:tube-norm} and extends by density.
Applying~\eqref{eq:tube-shift} and then~\eqref{eq:tube-limit} at \(t+r\) and \(t\), we obtain
\[
 e^{-irH}\Omega g=\Omega\left(e^{-ir|v|^2/4}g\right) \qquad(r\in\mathbb R).
\]
Thus the range is reducing. Section~\ref{sec:spectral} proves its orthogonality to all
ordinary outgoing channels. For a ball \(v_0I\) about \(v_0 e_1\), with \(v_0>0\) fixed, the
Hamiltonian~\eqref{eq:tube-hamiltonian} is unchanged. The time unit \(T_n\) becomes \(T_n/v_0\),
so \(f=(s v_1/v_0)^{-1-\nu}\) and \(L,D\) both acquire a factor \(1/v_0\). The constants and the
first stage may depend on \(v_0\). We need no uniformity as \(v_0\) tends to zero or infinity.

With \(\Omega_{v_0}\) the resulting isometry, we set
\[
 \mathcal{K}_+=\overline{\operatorname{span}}\{
 \Ran\Omega_{v_0}: v_0\in\mathbb Q,\ v_0>0\}.
\]
This closed span is invariant under the full unitary group, lies in \(\mathcal{H}_{\ac}(H)\) and is orthogonal to all
ordinary outgoing channels. For any open positive interval \(J\) there is a rational \(v_0\) with \(v_0^2/4\in J\).
A nonzero smooth profile supported near \(v_0 e_1\) with \(|v|^2/4\in J\) maps into \(\mathbf{1}_J(H)\mathcal{K}_+\).
Overlapping balls need not give orthogonal ranges. Complex conjugation gives \(\mathcal{K}_-\).

\subsection{Exact decay orders and the two-body point spectra}

Along the axis on the central well intervals the potential is negative of
order \(R_j^{-\alpha}\), since \(w\) is of lower order. Thus the internal
potential fails to satisfy~\eqref{eq:symbol} at any exponent greater than
\(\alpha\). The axial formula for \(U\) gives its exact order \(\nu\).

The internal Hamiltonian has infinitely many negative eigenvalues. To see this we place
disjoint balls of radius \(\epsilon R_j\) on the axis inside the central wells and the
cone. A fixed normalized test function translated and dilated unitarily to each ball has
kinetic energy \(O(R_j^{-2})\). The transverse potential is \(O(R_j^{2-2\ell})\) there,
so both terms are \(o(R_j^{-\alpha})\). The trial functions therefore span negative form
subspaces of arbitrarily large dimension. By local compactness and truncation the bounded
decaying potential is relatively compact with respect to the free Laplacian, so the
essential spectrum starts at zero. This argument persists under the following perturbation.

To each nonzero interaction we may independently add a multiple in \((0,1)\) of \(B(q)=\exp(-|q|^2)\).
For each pair at most countably many couplings can yield a zero eigenstate. Indeed, for
normalized zero eigenvectors \(f_i,f_j\) at distinct couplings, subtraction of the eigenvalue
equations in the mixed pairing gives \(\langle f_i,B f_j\rangle=0\). The nonzero vectors
\(B^{1/2} f_i\) are thus mutually orthogonal in a separable Hilbert space. We choose
each coupling outside its exceptional set. The free pair already has no zero eigenstate.

Both additions satisfy~\eqref{eq:symbol}. Their products with~\eqref{eq:tube-packet}
have integrable norms since \(y\ge cR,\ X_1+y/2\ge c t\) on the support.
Thus~\eqref{eq:tube-cook}--\eqref{eq:tube-shift} and the construction of
\(\mathcal{K}_\pm\) hold for the perturbed Hamiltonian without retuning the wells. For
each partition, the ordinary comparison phase includes the Gaussian terms on intercluster edges.

\section{Pair potentials and simultaneous linear forces}\label{sec:tilts}

We now return to \(d=3\), the masses of Theorem~\ref{thm:slow}
and the strict window~\eqref{eq:windows}. There is a new difficulty when every pair interacts. In fact, a generic linear term of order \(t^{-1-\mu}R\)
would dominate the intended driving term of order \(t^{-1-\nu}R\).
We apply G\'erard's centre-of-mass cancellation
\cite[p.~XIX-6]{GSEDP} to the common term alone. The choice of the
other edge coefficients will determine the forces that remain.

\subsection{The interactions on the complete graph}

For a pair with labels \(i<j\) we write \(A\) for the edge and set
\[
  M_A=m_i+m_j,\qquad \beta_A=\frac{M_A}{2m_i m_j},\qquad
   Y_A=q_i-q_j=r_A\omega_A .
\]
The relative kinetic energy is \(-\beta_A\Delta_{Y_A}\). For \(L>\max_i
m_i/\min_i m_i\) we assign the edges \(e\in D\) distinct positive integers \(k_e\)
and weights \(d_e=L^{k_e}\), with \(d_e=0\) elsewhere. We take \(U\) smooth, real
and radial with \(U(r)=-r^{-\nu}/\nu\) for \(r\ge2\). On each edge \(e=ij\) we set
\begin{equation}\label{eq:potentials}
  V_{ij}(r)=\beta_e P_{m_i m_j/\beta_e}(r)+d_e U(r)+\lambda_e e^{-r^2},
                        \qquad 0<\lambda_e<1 .
\end{equation}
We fix the wells and tails before varying the parameters in Section~\ref{sec:avoid}.
Thus only the Gaussian depends on \(\lambda_e\) in~\eqref{eq:potentials}. For each
choice the construction uses the corresponding full \(J\) in the exterior phase.
By~\eqref{eq:depth} the first term is \(m_i m_j V_*(r)\) up to \(O_*(r^{-\sigma})\)
with differentiated bounds. The chain rule gives the Cartesian symbol estimates
away from zero, and the cores are smooth. Since \(\nu<1<\sigma\), the potentials
in~\eqref{eq:potentials} have the asserted common leading term. On each plateau the potential
equals \(-m_i m_j R^{-\mu}+o(R^{-\mu})\) uniformly, proving exact order on every edge.

We dilate a smooth normalized radial trial function to disjoint large plateau annuli.
Each dilate has kinetic energy \(O(R^{-2})\) and potential expectation at most
\(-c_e R^{-\mu}\). These functions span negative form subspaces of arbitrarily large
dimension. Each two-body spectral projection below \(-\epsilon<0\) has finite rank.
Otherwise an orthonormal sequence in its range would be bounded in \(H^1\) and converge
locally to zero in \(L^2\) by compactness. Decay of the potential would then force its
expectations to tend to zero, a contradiction. This proves the two-body spectral assertion.

For comparison with the three-body theorems, take a possible slow
edge \(e=ij\) outside \(D\). Its potential has two different signs
arbitrarily far out. On the plateaux it is negative of order \(\mu\).
At each large dyadic radius \(R=R_j\) the well corrections vanish
and \(d_e=0\). With \(c=m_i m_j/\beta_e\), we have
\[
 V_e(R)=\beta_e\sqrt c\,R^{-\sigma}\lambda_j+\lambda_e e^{-R^2}>0,
 \qquad R V_e'(R)=-2R^2\lambda_e e^{-R^2}.
\]
Thus \(2V_e(R)+R V_e'(R)>0\) for all sufficiently large \(j\).
Fixed mass dilations preserve these sign tests.

In the common range \(1/2<\mu\le m\), X.~P.~Wang \cite{Wang}
allows a nonnegative leading part with a faster signed remainder.
In the formulation of Skibsted \cite[(8.1) and Theorem~8.3]{SkII}
the additional lower bound on the pair under consideration is
\[
 V^a(x)\ge -|x|^{-\mu^-}\quad (|x|\ \text{large}),\qquad
 \mu^->2(1-\mu)/\mu .
\]
Since \(2(1-\mu)/\mu\ge m\), our negative plateaux for
\(1/2<\mu<m\) violate even a constant multiple of this bound.

For \(1/2<\mu\le1\), G\'erard
\cite[Theorem~3.3, pp.~XIX-6--7]{GSEDP} treats three-body
potentials with a radial part, a remainder of order
\(\mu_s>1+\mu/2\) and the strict virial inequality
\(2V+x\cdot\nabla V\le -C\langle x\rangle^{-\mu}\).
See also the detailed treatment in \cite{Gerard}.
The barrier tops violate this inequality. E.~Skibsted
\cite[Theorem~1.1 and (1.3)]{SkI} proves completeness throughout
\(1/2<\mu\le m\) under spherical symmetry and uniform attraction
\(V^a(x)\le-c_0|x|^{-\mu}\) for all sufficiently large \(|x|\),
with \(c_0>0\). The same tops rule out uniform attraction, however
wide the attractive plateaux. Exact symbol order controls the rate
of decay but imposes no uniform negative upper bound.
For \(0<\mu\le1/2\), \cite[Theorems~1.1 and~1.3]{SkII}
treats one-dimensional attractive pairs with additional curvature
and remainder conditions, and positive tails with a power lower
bound in arbitrary dimension. The alternating signs exclude both
conditions on this pair.

\subsection{Cluster coordinates for a matching}
For any nonempty matching \(M\) sharing no edge with \(D\), the pairs and remaining
singletons form a partition \(\mathcal{A}\) with \(k=|\mathcal{A}|\ge2\). For \(i\in A\)
we write \(q_i=Q_A+z_i\), where \(Q_A\) is the centre of mass. For a pair \(A=ij\) we have
\[
  z_i=\ell_{iA}Y_A,\quad z_j=\ell_{jA}Y_A,\qquad
   \ell_{iA}=m_j/M_A,\quad \ell_{jA}=-m_i/M_A .
\]
A singleton has \(z_i=0\). In all cases \(\sum_{i\in A}m_i z_i=0\).

We use Euclidean coordinates \(x\) on \(\sum_A M_A Q_A=0\) with \(|x|^2=2\sum_A M_A|Q_A|^2\).
The linear maps \(Q_A=Q_A(x)\) may be chosen with scalar coefficients on the
three physical components. The centre constraint in each block cancels the cross
terms, and \(2\sum_{l\in A}m_l|z_l|^2=2m_i m_j |Y_A|^2/M_A\) for a pair. Thus
\[
  \|q\|_X^2=|x|^2+\sum_{A\in M}\beta_A^{-1}|Y_A|^2 .
\]
Inverting the metric in the physical pair coordinates gives
\begin{equation}\label{eq:coordinates}
  \begin{aligned}
    H&=-\Delta_x+\sum_{A\in M}(-\beta_A\Delta_{Y_A}+V_A(r_A))+I(x,Y),\\
    I(x,Y)&=\sum_{A<B}\sum_{i\in A,\,j\in B}
             V_{ij}\big(Q_A(x)-Q_B(x)+z_i-z_j\big).
  \end{aligned}
\end{equation}
The constant Jacobian is absorbed in the unitary change of coordinates. Pair indices are unordered and
\(M_A=m_i\) for \(A=\{i\}\). We write \(d_x=3(k-1),\ v=x/t,\ v_{AB}=Q_A(v)-Q_B(v)\) and \(J(x)=I(x,0)\).
Each relative centre map is onto. We exclude the finitely many collision planes \(v_{AB}=0\).

\subsection{The force on each pair}
The first variation of the intercluster potential in~\eqref{eq:coordinates}
determines the force on each slow pair. For \(A\in M\) we set
\begin{equation}\label{eq:forces}
  \begin{aligned}
    G_A(v)&=\sum_{B\ne A}
      \left(\sum_{i\in A,j\in B}\ell_{iA}d_{ij}\right)
          \frac{v_{AB}}{|v_{AB}|^{2+\nu}},\\
    D_A(v,\omega_A)&=G_A(v)\cdot\omega_A .
  \end{aligned}
\end{equation}
The signs are those of the potential gradient. A driving edge contributes
\(t^{-1-\nu}d_{ij}|v_{AB}|^{-2-\nu}v_{AB}\cdot(z_i-z_j)\) to first order. For
the term in \(B\) we use \(v_{BA}=-v_{AB}\). Uniformly on compact collision-free
velocity sets, for \(r_A\le C R,\ R=t^{1/\tau}\) and all sufficiently large times,
\begin{equation}\label{eq:expansion}
  I(tv,Y)=J(tv)+t^{-1-\nu}\sum_{A\in M} D_A r_A
           +O_*(t^{-1-\sigma}R+t^{-2-\mu}R^2).
\end{equation}
Indeed the coefficient from \(m_i m_j V_*\) at each pair of centres vanishes because
\(\sum_{i\in A,j\in B}m_i m_j(z_i-z_j)=0\). The errors in~\eqref{eq:depth} and the Gaussian
give the first error in~\eqref{eq:expansion}. The exact power tail gives~\eqref{eq:forces}
by differentiation. Every joining segment stays a distance \(\gtrsim t\) from zero because
\(R=o(t)\). The Hessian estimate in~\eqref{eq:symbol} gives the second error, including all
mixed pair terms, by \(|z_i-z_j|^2\le2(|z_i|^2+|z_j|^2)\). Its time integral on a
fixed-ratio interval costs \(O(R^{2-\tau(1+\mu)})\), while the first costs
\(O_*(R^{1-\tau\sigma})\). Both exponents are negative.

The \(d_{ij}U\) terms break exact mass proportionality. On the
transfer scale their linear contribution has size \(t^{-1-\nu+1/\tau}\)
when the tilt is nonzero and \(r_A\asymp t^{1/\tau}\).
Its integral over a fixed-ratio time interval scales as
\(t^{1/\tau-\nu}=R^h\), with \(h>0\). This is the term retained
in the pair equations. The quadratic error on the same interval
costs \(O(t^{-1-\mu+2/\tau})\), which tends to zero.

Each \(G_A\) is nonzero almost everywhere. At least one endpoint of \(A\) has a partner
in \(D\), necessarily outside \(A\). The corresponding coefficient in~\eqref{eq:forces}
has one nonzero summand or two of opposite signs. In the latter case cancellation is
impossible since the ratio of distinct powers of \(L\) lies outside the range of mass ratios.

For fixed \(A\) the centre constraint makes \((v_{AB})_{B\ne A}\) independent linear coordinates
on the external space. We vary one coordinate with nonzero coefficient, holding all others
fixed. Injectivity of \(w\mapsto w/|w|^{2+\nu}\) off zero leaves at most one exceptional value.
Fubini's theorem and finiteness of \(M\) give simultaneous nonvanishing almost everywhere.

For four equal masses with \(D=\{12,34\}, M=\{13,24\}\),
the coefficient of each relative velocity
is \((d_{12}-d_{34})/2\). The terms linear
in \(Y_{13},Y_{24}\) from the two driving
edges combine, for \(w=v_{13,24}\), to give
\[
 t^{-1-\nu}\frac{d_{12}-d_{34}}2
     \frac{w\cdot(Y_{13}-Y_{24})}{|w|^{2+\nu}} .
\]
The two directions can be chosen independently to give
positive coefficients of both radii. For \(M=\{14,23\}\),
particles \(1,2\) again have the positive half-displacements
and \(4,3\) the negative ones. The calculation is
the same with the new relative centre velocity. Equal
driving weights would cancel both forces in this example.

\subsection{Positive tilts and the time scale of each pair}
For arbitrary masses and the weights above, the set
\begin{equation}\label{eq:tilts}
  \mathcal{D}_M=\{(v,\omega)\in\mathbb{R}^{d_x}\times(S^2)^{|M|}:
             v_{AB}\ne0\ (A\ne B),\ D_A(v,\omega_A)>0\ (A\in M)\}
\end{equation}
is open, with a product of open hemispheres above almost every
\(v\). For each active pair we apply Lemma~\ref{lem:transfer} with
\begin{equation}\label{eq:clocks}
  u_A=\beta_A t,\quad b_A=(\beta_A^\nu D_A)^{-1/(1+\nu)},\quad
          \beta_A(u_A b_A)^{-1-\nu}=t^{-1-\nu}D_A .
\end{equation}
Indeed, after removal of the radial Jacobian and omission of the Gaussian, the part of
the pair operator independent of angular derivatives, with \(c_A=m_i m_j/\beta_A\), is
\[
  \begin{aligned}
   &-\beta_A\partial_{r_A}^2+\beta_A P_{c_A}(r_A)
       +t^{-1-\nu}D_A r_A\\
   &\qquad=\beta_A\big[-\partial_{r_A}^2+P_{c_A}(r_A)
                       +(u_A b_A)^{-1-\nu}r_A\big].
  \end{aligned}
\]
The identity \(\beta_A^{-\nu}b_A^{-1-\nu}=D_A\) leaves both the
interaction and the radius in their original units. Under a positive
dilation \(v\mapsto\lambda v\) each \(b_A\) scales by \(\lambda\). We
partition~\eqref{eq:tilts} into simultaneous bands \(2^{-1/4}<b_A/b_{0,A}<2^{1/4}\),
\(b_{0,A}=2^{j_A/2}\), \(j_A\in\mathbb{Z}\), for all \(A\). By polar
integration in \(v\) the omitted boundaries have measure zero. We
retain the product measure \(dv\,\prod_A d\omega_A\) throughout.

\section{A common comparison for the escaping pairs}\label{sec:autonomous}

The common term of order \(\mu\) cancels from the first variation
in each internal displacement, leaving a tilt of order \(\nu>1/2\).
The exterior phase still depends on the common term. For the tube it
sufficed to integrate \(U(tv)\) in~\eqref{eq:tube-history}. For \(J(tv)\)
we may have to iterate when \(\mu\) is small, before superposing
the velocities and angular directions throughout a band.

\subsection{The exterior phase in velocity coordinates}\label{sec:phase}

On compact velocity sets off the collision planes, in every fixed \(C^j\) norm,
\(J(tv)=O(t^{-\mu})\). A single integration leaves a term of order \(t^{-2\mu}\)
from the exterior kinetic energy. To obtain an integrable remainder for every
\(\mu>0\) we choose an integer \(K>1/\mu\) and set \(\delta=1/(K+1/2)\), so that
\(\delta<\mu\) and \(K\delta<1<(K+1)\delta\). Starting from \(\Theta_0=0\), we define
\begin{equation}\label{eq:phase}
  \begin{aligned}
    \Theta_{l+1}(t,v)&=\int_1^t
       \left[J(uv)+u^{-2}|\nabla_v\Theta_l(u,v)|^2\right]\,du
           \quad(0\le l<K),\\
    \Theta&=\Theta_K .
  \end{aligned}
\end{equation}
For each fixed number of velocity derivatives, \(\Theta_l\) is \(O(t^{1-\mu})\)
in the corresponding norm by induction, since \(0<\mu<1\). We also have
\begin{equation}\label{eq:defect}
  \begin{aligned}
  \Theta_l-\Theta_{l-1}&=O(t^{1-l\delta})\quad(1\le l\le K),\\
   \Theta_t-J(tv)-t^{-2}|\nabla_v\Theta|^2&=O(t^{-(K+1)\delta}).
  \end{aligned}
\end{equation}
Indeed, the difference of squares factors into the scalar product of the sum and difference
of the gradients. With the factor \(t^{-2}\) it is \(O(t^{-\mu-l\delta})\) in every fixed
\(C^j\) norm. Integrating the weaker bound \(O(t^{-(l+1)\delta})\) through \(l+1=K\) proves
the first estimate in~\eqref{eq:defect}. The last difference is the phase defect up to sign.

\subsection{A history for each pair}

We first construct the comparison on one product band, for \(g\in C_c^\infty\)
supported there. Its support avoids the collision planes and the sets \(D_A=0\).
For each pair, Lemma~\ref{lem:transfer} with \(c=m_i m_j/\beta_A\) gives at time
\(t\) a stage with \(u_A/T_{n,A}=s_A\in[s_-,s_+]\). The endpoints in physical time
may differ from pair to pair but are independent of \(v,\omega\). We choose a common
\(t_0\ge1\) so large that thereafter the lemma applies to every pair and \(\|W_n\|\le2\)
on each closed scalar band. Taking the value on the right at a junction, we write
\begin{equation}\label{eq:history}
  \begin{aligned}
    W_A(t)&=W_{n,A}(s_A,b_A),\\
    \varphi_A(t)&=\int_{t_0}^t
        \frac{\beta_A}{T_{n(w),A}}\,
        \Lambda_{n(w),A}\left(\frac{\beta_A w}{T_{n(w),A}},b_A\right)dw ,
  \end{aligned}
\end{equation}
where \(n(w)\) denotes the stage for \(A\). The velocity and angles are held
fixed in the integral. In the tensor product of the radial spaces we set
\[
  B_g(t,v,\omega,r)=g(v,\omega)\prod_{A\in M}e^{-i\varphi_A(t)}W_A(t;r_A),
   \qquad A_g=e^{-i\Theta(t,v)}B_g ,
\]
and pass to physical coordinates by
\begin{equation}\label{eq:packet}
  \Psi_g(t,x,Y)=t^{-d_x/2} e^{i|x|^2/(4t)}
            \left(\prod_{A\in M}r_A^{-1}\right) A_g(t,x/t,\omega,r).
\end{equation}
The transformation \(\mathcal{U}_t\colon A_g\mapsto\Psi_g\) in~\eqref{eq:packet} is unitary
by \(dx=t^{d_x}\,dv\) and \(dY_A=r_A^2dr_A\,d\omega_A\). In particular
\begin{equation}\label{eq:norm}
  \|\Psi_g(t)\|^2=\int |g|^2\prod_A\|W_A(t)\|_{dr_A}^2\,dv\,d\omega
         \ \longrightarrow\ \|g\|^2 .
\end{equation}

\subsection{Derivatives and domains}
In estimating the exterior and angular kinetic energies we need the derivatives in
\(v,\omega\) of the force in~\eqref{eq:forces}. For \(R=t^{1/\tau}\) the current
dyadic radii are all comparable with \(R\), with constants depending on the
band and the masses. Each completed stage in~\eqref{eq:history} contributes the
integral of \(\Lambda\) against \(ds\). Even on the current stage the upper limit
is independent of velocity and angle. Thus the bounds in~\eqref{eq:transfer} sum
geometrically, giving \(O_*(R^h)\) and \(O_*(R^{h+\kappa})\) for the first and
second parameter derivatives of each history. Since the required derivatives of
\(b_A\) are bounded on the support, the product rule and \(h=12\kappa\) give
\begin{equation}\label{eq:derivatives}
  \|\nabla B_g\|\lesssim_* R^h,\quad \|\nabla^2 B_g\|\lesssim_* R^{2h},\quad
   \|\nabla_v A_g\|\lesssim_* t^{1-\mu}+R^h.
\end{equation}
The first two estimates hold for all exterior and angular derivatives of the indicated orders,
including mixed derivatives, in \(L^2(dv\,d\omega\,dr)\). We use the sphere metric or a
finite family of charts. The exterior phase has no angular dependence. At fixed parameters the
radial norm is a product of norms. Only the differentiated factors contribute powers of the
radius. Thus the exponents in~\eqref{eq:derivatives} are independent of the number of pairs.

Between successive junctions the packet~\eqref{eq:packet} is strongly differentiable in time
and belongs to \(H^2\). Indeed the radial sections are smooth with values in \(H^2(dr)\) and
have compact support away from zero. The packet~\eqref{eq:packet} is smooth in the remaining
variables and has compact spatial support at each fixed time. We have the radial identity
\[
  r(-\Delta_Y)(f/r)=-\partial_r^2 f-r^{-2}\Delta_\omega f ,
\]
also in distributions, since the radial traces agree. Each coordinate Laplacian is in
\(L^2\), whence the mixed derivatives are square integrable by Fourier transformation.
The Gaussian \(\lambda_A e^{-r_A^2}\) omitted from the scalar equation is
\(O(e^{-cR^2})\) on the support. There is no \(d_A U\) term within an active pair.

\subsection{Equation error}
The change to velocity coordinates gives
\[
  (i\partial_t+\Delta_x)\mathcal{U}_t F
     =\mathcal{U}_t(i\partial_t+t^{-2}\Delta_v)F
\]
where the time derivative on the right is taken at fixed \(v\). After conjugation by
\(e^{-i\Theta}\) and subtraction of \(J(tv)\) we obtain \(i\partial_t B_g\) plus
\begin{equation}\label{eq:exterior}
  \begin{aligned}
   &(\Theta_t-J(tv)-t^{-2}|\nabla_v\Theta|^2)B_g\\
   &\quad+t^{-2}\left(\Delta_v B_g
         -2i\nabla_v\Theta\cdot\nabla_v B_g-i(\Delta_v\Theta)B_g\right).
   \end{aligned}
\end{equation}
In the radial equation differentiation of the phase in~\eqref{eq:history}
gives \(+\beta_A\Lambda_{n,A}/T_{n,A}\). By~\eqref{eq:clocks} the error
for this pair is the first line of~\eqref{eq:transfer} multiplied by
\(\beta_A/T_{n,A}\) and the remaining bounded factors. The radial operators
act in distinct variables, so the errors add. All derivatives in the common
velocity variable have already been accounted for in~\eqref{eq:exterior}.

On \([T,2T]\) we write \(R=T^{1/\tau}\). Each pair meets only a bounded number of
stages since successive transition times have ratio \(2^\tau\). The table bounds
the time integral of the \(L^2\) norm of each error up to powers of logarithms.

\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ll@{}}
\toprule
Source of error & Integrated bound on \([T,2T]\) \\
\midrule
Radial evolution and Gaussian tails & \(R^{-\kappa}+T e^{-cR^2}\) \\
Intercluster remainder in~\eqref{eq:expansion} & \(R^{1-\tau\sigma}+R^{2-\tau(1+\mu)}\) \\
Phase defect in~\eqref{eq:defect} & \(T^{1-(K+1)\delta}\) \\
External derivatives in~\eqref{eq:exterior} & \(R^{2h-\tau}+R^{h-\tau\mu}+T^{-\mu}\) \\
Angular Laplacians & \(R^{\tau-2+2h}\) \\
\bottomrule
\end{tabular}
\end{center}

By~\eqref{eq:windows}--\eqref{eq:margins} and the choice of \(K\), all
powers are negative. The histories are continuous at the junctions.
The sum of the \(L^2\) norms of the jumps on this interval is
\(O_*(R^{-\kappa})\) by telescoping the products in~\eqref{eq:transfer},
independently of the spacing of the junctions and even when several coincide.
On summing over dyadic intervals, both the sum of the jump norms and
\(\int\|(i\partial_t-H)\Psi_g(t)\|\,dt\) over the open intervals converge. Hence
\begin{equation}\label{eq:limit}
  \begin{gathered}
   \Omega_M g=\lim_{t\to\infty}e^{itH}\Psi_g(t),\\
   \|e^{-itH}\Omega_M g-\Psi_g(t)\|\longrightarrow0 .
  \end{gathered}
\end{equation}
The limit defines an isometry on band data by~\eqref{eq:norm}.

\section{Spectral measures and separation of channels}\label{sec:spectral}

\subsection{Translation in time on the radial comparison space}

The action of time translation on the comparison space determines the spectral measure
of the escaping states. For fixed real \(q\) and \(\mathcal{E}(v)=|v|^2/4\) we have
\begin{equation}\label{eq:shift}
  \|\Psi_g(t+q)-\Psi_{e^{-iq\mathcal{E}}g}(t)\|\longrightarrow0 .
\end{equation}
In the frame at time \(t\) the change of time introduces the factor
\((t/(t+q))^{d_x/2}\exp[-iq\mathcal{E}(v)t/(t+q)]\) and replaces the velocity by \(tv/(t+q)\).
The error in replacing the latter by \(v\) is \(O_{q,*}(t^{-\mu}+R^h/t)\) by~\eqref{eq:derivatives},
on integrating along dilations in a slightly larger compact neighbourhood. The radii and angles
are unchanged. At fixed parameters we have by~\eqref{eq:phase} that \(\Theta_t=O(t^{-\mu})\) and
by~\eqref{eq:transfer} that \(\partial_t\varphi_A=O_*(R^{h-\tau})\) and \(\|\partial_t W_A\|\lesssim_*
R^{\kappa-\tau}\). At late times a bounded time interval contains at most one junction
for each pair. Together with the jump estimate these bounds imply~\eqref{eq:shift}.
Applying \(e^{itH}\) and passing to the limit by~\eqref{eq:limit}, we obtain
\begin{equation}\label{eq:intertwine}
  e^{-iqH}\Omega_M=\Omega_M e^{-iq\mathcal{E}}.
\end{equation}

\subsection{Spectral measure and invariance under rotations}
For fixed \(M\) the packets from distinct bands have disjoint supports
in \((x/t,\omega)\) at each time. Their limits are therefore orthogonal,
and the Hilbert direct sum of the band isometries defines
\[
  \Omega_M:L^2(\mathcal{D}_M,dv\,d\omega)\longrightarrow\mathcal{H} .
\]
For arbitrary data we sum the band packets, extending each by zero before its own
\(t_0\). Disjointness of the supports and the bound \(2^{|M|}\) on the fibre norms
give a uniform bound on the resulting comparison. By density,~\eqref{eq:limit}
and~\eqref{eq:intertwine} hold on the whole space. The range reduces \(H\)
since~\eqref{eq:intertwine} holds for both signs of \(q\). The spectral
measure of the image of a profile is the pushforward of \(|g|^2\,dv\,d\omega\)
by \(|v|^2/4\), hence is absolutely continuous by polar integration.

The comparison maps intertwine simultaneous rotations of the physical three-vectors,
since the bands, the phase~\eqref{eq:phase} and the radial factors are invariant. The part
of~\eqref{eq:tilts} over any open interval of positive energies is open and nonempty.
In its intersection with a suitable band we choose a nonzero, nonnegative smooth function
of compact support. Its rotational average remains smooth and nonzero, with support
in the same band and energy interval. The corresponding state is rotation invariant.

\subsection{The distance laws}
The marginal density of~\eqref{eq:packet} with respect to \(dv\,d\omega\)
converges to \(|g|^2\) in \(L^1\) by~\eqref{eq:transfer}, \eqref{eq:norm}
and bounded convergence. The same limit holds for the exact evolution
since \(\||f|^2-|z|^2\|_1\le(\|f\|+\|z\|)\|f-z\|\). On the dense class of
finite sums of compactly supported band profiles, the radial supports imply
\(r_A\asymp t^{1/\tau}\) for every \(A\in M\), and the uniform separation of
the centre velocities makes all intercluster distances comparable with \(t\).
These bounds hold with probability tending to one for the exact evolution.
Norm approximation is uniform in time. Thus for general data each pair separation
tends to infinity in probability, \(Y_A/t\to0\) in probability for \(A\in M\),
and the limiting law of every other scaled separation has no atom at zero.

\subsection{Two tests for separation}

Kitada's scattering spaces \cite[Section~1 and Definition~10.1]{Kitada}
distinguish linear separation between blocks with sublinear internal
size (\(S_a^1\)) from tightness of the internal coordinates
(\(S_a^0\)). Under a first-moment assumption on subsystem eigenvectors
his decomposition uses \(S_a^1\). For the partition \(a\) associated
with a compact band packet we need only the spatial tests. The packet
satisfies the first, while the escape of even one slow pair from every
fixed ball excludes the second. In the range \(\mu>1/2\)
the additional hypotheses of \cite[Theorems~1.3--1.4]{Kitada}
include nonnegative interactions and finite-dimensional subsystem
point spaces. Our negative wells and infinitely many two-body levels
violate both hypotheses.

The same distinction applies to the three-particle state. For~\eqref{eq:tube-packet}
the tube bound gives \(|Y|\asymp t^{1/\tau}\) with probability tending to
one. Since \(v_1\) stays away from zero, both \(|X+Y/2|\) and \(|X-Y/2|\)
are comparable with \(t\). This holds on each ball \(v_0 I\) for fixed
\(v_0>0\), so we may test orthogonality on each range separately.

For both constructions we test separation from breakup at a small fraction
of \(t\) and separation from a bound cluster at a fixed radius. Indeed, for
two evolving unit vectors \(u(t),w(t)\) the absolute value of their inner
product is constant and, for any spatial projection \(P_t\), bounded by
\[
  \|(1-P_t)u(t)\|+\|P_t w(t)\|.
\]
If \(M\ne M'\), a pair in the symmetric difference is slow for \(u\)
and separates linearly for \(w\), after interchanging the states if
necessary. For \(P_t=\mathbf{1}_{\{|q_i-q_j|\le\epsilon t\}}\) and fixed
\(\epsilon>0\) the first term tends to zero. The limsup of the square
of the second term is bounded by the mass of the closed velocity ball of
radius \(\epsilon\), which tends to zero with \(\epsilon\). For complete
breakup the velocity law assigns zero mass to every collision plane. Thus
any slow pair separates the extra space from the breakup channel.

In every other ordinary channel the state \(u\) has a pair in a bound cluster.
We now use \(P_t=\mathbf{1}_{\{|q_i-q_j|\le L\}}\) with \(L\) \emph{fixed}.
For the escaping state \(w\) the second term tends to zero for each \(L\).
Tightness of the bound pair makes the limsup of the first tend to zero as
\(L\to\infty\), first for finite eigenstate sums and then by norm approximation.
Section~\ref{sec:ordinary} proves these localization properties of the
ordinary channels. Orthogonality extends to the closed span.

Only the velocity law for breakup and tightness within bound clusters enter
this argument. For a breakup comparison given by a Fourier multiplier with
smooth real phase, it suffices that \(\nabla_p S(t,p)/t\to2p\) locally
uniformly off the collision planes. Indeed, the characteristic function
calculation in Section~\ref{sec:ordinary} then gives the required velocity law.
The position-space asymptotes of \cite[eq.~(9)]{Y98} have the same law by
a change of variables. For a bound pair, tightness follows by truncating
the tails of finitely many fixed eigenfunctions, using unitarity of the
external evolution and passing to the limit by approximation. Every such
norm asymptote is therefore orthogonal in the limit to the escaping state,
which precludes an expansion of that state in these asymptotes. An \(o(1)\)
change in the comparison vector leaves the conclusion unchanged.

In particular \(\mathcal{K}_+\) of Section~\ref{sec:three} is
orthogonal to every ordinary outgoing range once the limits
exist, whether or not the balls \(v_0 I\) overlap. In the radial
construction the same test gives mutual orthogonality for distinct
matchings even when they have slow pairs in common.

\section{Thresholds and moments of cluster eigenstates}\label{sec:moments}

Our estimate for an ordinary channel uses two spatial moments
of each cluster eigenvector. The existence theorems on regular
point subspaces \cite[Theorems~6.10.1 and~6.15.3]{DG} concern
partial wave operators. The upper bound uses the full pure
point projection. For nonthreshold eigenstates the exponential
estimates of Froese and Herbst \cite{FH} are stronger than the
polynomial bounds needed here. A single choice of the Gaussian
couplings excludes threshold coincidences in every subsystem
without affecting any transfer or matching. We can therefore
include every eigenvalue in the ordinary channels.

For a pair the moment estimate follows from a weighted virial
identity. In a larger cluster a pair potential can remain large
arbitrarily far out along a collision plane. To control these
regions we argue by induction over partitions.

\subsection{The pair estimate}\label{sec:pairmoment}

In the tube construction the Gaussian perturbations exclude zero
eigenstates, so this estimate covers every internal channel.

In mass coordinates the pair Hamiltonian is \(h_p=-\Delta+V_p\). For an eigenvector
with \(h_p\phi=E\phi,\ E\ne0\), we use the weights and vector field
\[
 w_M(x)=\langle x\rangle^k(1+|x|^2/M^2)^{-k/2},\quad
 b_M=w_M^2,\quad A_M=x b_M,\qquad M\ge1,\quad k\ge1 .
\]
Here \(k\) can be any positive integer. The radial function \(b_M\) is nondecreasing and
\(|\partial^j b_M|\le C_j b_M\langle x\rangle^{-j}\) uniformly in \(M\). Hence the derivative matrix
\(A_M'\ge b_M I\). The virial identity obtained by testing the equation against
\(A_M\cdot\nabla\phi+\tfrac12(\operatorname{div}A_M)\phi\) is
\[
 2\int \nabla\bar\phi\cdot A_M'\nabla\phi
   =\int\left(\tfrac12\Delta\operatorname{div} A_M
                    +A_M\cdot\nabla V_p\right)|\phi|^2.
\]
To justify the identity at fixed \(M\), we truncate the field by a smooth
cutoff in \(x/L\) and let \(L\to\infty\). The derivative matrix, third
derivatives and potential term are bounded uniformly in \(L\) for fixed \(M\),
so dominated convergence applies. The weighted energy identity reads
\[
 E\int b_M|\phi|^2=\int b_M|\nabla\phi|^2
             +\int (b_M V_p-\tfrac12\Delta b_M)|\phi|^2 .
\]
Eliminating the weighted kinetic energy between the two identities gives
\[
 |E|\int b_M|\phi|^2\le C_k\int b_M
   (\langle x\rangle^{-2}+|V_p|+|x|\,|\nabla V_p|)|\phi|^2 .
\]
Since the factor in parentheses tends to zero, we can absorb the exterior integral on the left.
Letting \(M\to\infty\) gives every polynomial moment, with no uniformity required in the eigenvalue.

\subsection{Threshold sums and a simultaneous choice of parameters}\label{sec:avoid}

In the fully interacting system we need a common choice of Gaussian couplings
for all proper clusters. For a set \(C\) of particles, \(H_C\) denotes
the Hamiltonian with the centre of mass removed, with \(H_{\{i\}}=0\) on
\(\mathbb{C}\) for a singleton. The threshold and enlarged threshold sets are
\begin{equation}\label{eq:thresholds}
  \mathcal{T}_C=\bigcup_{\substack{\pi\ \text{partition of } C\\|\pi|\ge2}}
                 \left\{\sum_{B\in\pi}E_B:E_B\in\sigma_{\mathrm{pp}}(H_B)\right\},
   \qquad
   \mathcal{P}_C=\mathcal{T}_C\cup\sigma_{\mathrm{pp}}(H_C).
\end{equation}
Here \(\sigma_{\mathrm{pp}}\) denotes the set of eigenvalues. Both sets are countable.
The union over proper partitions includes all sums obtained by further refinement.

For almost every \(\lambda\) in the finite cube of parameters in~\eqref{eq:potentials},
simultaneously for all nonsingleton \(C\),
\begin{equation}\label{eq:generic}
  \sigma_{\mathrm{pp}}(H_C)\cap\mathcal{T}_C=\varnothing .
\end{equation}
Indeed, given \(C\) and a proper partition \(\pi\) of \(C\), we choose an
edge \(e=ij\) joining two blocks and vary only \(\lambda_e\). None of the
Hamiltonians \(H_B\), \(B\in\pi\), contains this edge, so all threshold sums
for the partition remain fixed. For fixed real \(E\) and nonzero eigenvectors
\(u_s,u_t\) of \(H_C(s),H_C(t)\) at \(E\) for distinct values of \(\lambda_e\),
subtraction of the equations in the mixed pairing on the common domain yields
\[
  0=(s-t)\langle e^{-|q_i-q_j|^2/2}u_s,e^{-|q_i-q_j|^2/2}u_t\rangle .
\]
The Gaussian multiplier is injective although its inverse is unbounded. Choosing one eigenvector
for each exceptional parameter and multiplying by the Gaussian, we obtain an orthogonal family
of nonzero vectors, countable by separability. The union over the fixed partition energies
is still countable. No eigenvalue branches, gaps or simplicity assumptions are needed.

For measurability, put \(H^\pi=\sum_{B\in\pi}H_B\) on the tensor product of the internal
spaces. The event that a coincidence for \(\pi\) occurs is precisely that
the self-adjoint difference \(H_C\otimes 1-1\otimes H^\pi\), defined by the joint spectral
calculus, has a nonzero kernel. The spectral theorem on simple tensors reduces this to
positive product measure of the diagonal, which requires a common atom. Repeated convolution
likewise shows that the atoms of the tensor sum come exactly from sums of atoms. Simple
tensors span a dense subspace. The kernel projection is the strong limit of the time
averages of the corresponding tensor product groups, strongly continuous in the couplings at
each fixed time by bounded perturbation. Testing the projection on a countable dense set
proves measurability. Fubini and the finitely many choices of \(C,\pi\)
prove~\eqref{eq:generic}. We fix such a \(\lambda\) henceforth. For two particles
\eqref{eq:generic} excludes zero, and for a larger cluster it excludes every sum
over the blocks of a proper partition, with singletons contributing zero.

\subsection{A virial estimate at infinity}\label{sec:virial}

For the induction in Sections~\ref{sec:virial}--\ref{sec:polynomial} we use
Euclidean mass coordinates \(z\) on the relative space of each cluster, so
\(H_C=-\Delta+V\). With \(p=-i\nabla\) and \(A=(z\cdot p+p\cdot z)/2\) we write
\[
  B_C=i[H_C,A]=2p^2-z\cdot\nabla V .
\]
The multiplier \(z\cdot\nabla V\) is bounded since each term is \((Lz)\cdot\nabla
V_{ij}(Lz)\). The operators \(B_C\) are bounded from the graph domain to \(L^2\). A
singleton has \(B_C=0\).

We justify the commutator as a quadratic form on \(H^2\) by replacing the generator
of dilations by \(A_L=\chi(z/L)A\chi(z/L)\), where \(\chi\) is real, smooth, compactly
supported and one on the unit ball. With \(a_L=z\chi(z/L)^2\), integration by parts gives
\begin{equation}\label{eq:virial}
  i[H_C,A_L]=2p\cdot(\operatorname{sym}Da_L)p
                   -\tfrac12\Delta\operatorname{div}a_L-a_L\cdot\nabla V .
\end{equation}
The matrix coefficient is bounded and tends to the identity, the middle term is
\(O(L^{-2})\), and the last term converges boundedly. For finite \(L\) the form
identity extends from test functions by \(H^2\) approximation since \(A_L:H^2\to L^2\)
is bounded. The forms converge to \(B_C\). Every eigenvector thus has zero \(B_C\)
expectation, since the commutator has zero expectation for each finite \(L\).

For approximate eigenvectors the vanishing of the virial expectation restricts the possible energies.
We prove by induction on \(|C|\) that for normalized \(f_n\) with \(\|(H_C-E)f_n\|\to0\),
\begin{equation}\label{eq:induction}
  \begin{array}{ll}
   \text{(i)}& \liminf\langle f_n,B_C f_n\rangle\ge0,\\
   \text{(ii)}& \langle f_n,B_C f_n\rangle\to0\ \Longrightarrow\ E\in\mathcal{P}_C,\\
   \text{(iii)}& \langle f_n,B_C f_n\rangle\to0,\quad f_n\rightharpoonup0
                                      \ \Longrightarrow\ E\in\mathcal{T}_C .
   \end{array}
\end{equation}
For a singleton the assertions are immediate. We assume them for all smaller clusters.

\topic{Separated clusters}
The induction hypothesis applies first to the blocks of a proper partition
\(\pi\) with free intercluster motion. The Hamiltonian and its virial are
\[
  H_\pi=p_x^2+\sum_{B\in\pi}H_B,\qquad
   B_\pi=2p_x^2+\sum_{B\in\pi}B_B .
\]
The coordinates are orthogonal in the mass metric. Given normalized approximate
eigenvectors of \(H_\pi\) at \(E\), we project them onto the spectral interval
\([E-\epsilon_n,E+\epsilon_n]\) and renormalize. We take \(\epsilon_n\downarrow0\) slowly enough
that \(\|(H_\pi-E)f_n\|=o(\epsilon_n)\). By the spectral theorem the change tends to zero in graph
norm, so the virial expectation changes by \(o(1)\). The lower bounds on the individual operators
now confine the joint energy variables \((p_x^2,(H_B)_{B\in\pi})\) to a fixed compact box.

On spectral intervals of radius \(\epsilon_n\) with centres in a fixed compact set,
the expectation of \(B_B\) in a unit vector is bounded below by \(-o(1)\) uniformly.
Otherwise a convergent subsequence of the centres would contradict (i) for the smaller
cluster at the limiting energy. If \(e\notin\mathcal{P}_B\), the lower bound is strictly
positive on the spectral subspace of some fixed neighbourhood of \(e\). Indeed, failure
would give unit vectors in shrinking spectral intervals with expectation at most \(1/n\),
contrary to (i)--(ii). Summation over an orthonormal basis gives the same form bounds for
arbitrary multiplicity. The graph estimates bound the compressed forms on the energy box.
In particular we need no commutation of \(B_B\) with a spectral cutoff of \(H_B\).

For each block we diagonalize all the energy variables \emph{except} \(H_B\). In each
fibre the spectral measure of the vector for \(H_B\) is supported in the interval of radius
\(\epsilon_n\) centred at \(E\) minus the sum of the other energies. Hence every internal
expectation is bounded below by \(-o(1)\). If the total tends to zero, so do all the
internal expectations and that of \(p_x^2\). By compactness the joint energy distributions
have a subsequential weak limit, necessarily supported on \(p_x^2=0,\ \sum e_B=E\).
At each point of its support we have \(e_B\in\mathcal{P}_B\) for every \(B\). Otherwise,
for the other energies in a small open neighbourhood, the entire fibre interval would
eventually lie in a neighbourhood of \(e_B\) with a strictly positive lower bound.
This bound and the global bound \(-o(1)\) force the mass of that open neighbourhood
to vanish in the limit, contrary to the choice of a support point. Refining the blocks
at any point of the support as in~\eqref{eq:thresholds} yields \(E\in\mathcal{T}_C\).

\topic{Localization at infinity}
For \(f_n\rightharpoonup0\) the passage from \(H_C\) to separated clusters uses local
compactness. The sequence is bounded in \(H^2\) and converges to zero locally in \(H^1\).
At each point of the unit sphere in relative space, grouping coincident particles
gives a proper partition since total coincidence is impossible there. All interblock
distances are bounded below by a positive constant in a neighbourhood of that point.
We take a finite smooth square partition of unity subordinate to this cover, extend
it homogeneously outside a ball and cut it off smoothly near zero. The missing compact
part contributes \(o(1)\). On the support of each cutoff \(\chi_j\) associated with
\(\pi_j\), the interblock potential and its dilation derivative tend uniformly to
zero at infinity. Since \(\nabla\chi_j=O(|z|^{-1})\) and \(\Delta\chi_j=O(|z|^{-2})\)
there, splitting at a large fixed radius and using local convergence gives
\[
  \|(H_{\pi_j}-E)\chi_j f_n\|\to0,\qquad
   \langle f_n,B_C f_n\rangle
    =\sum_j\langle\chi_j f_n,B_{\pi_j}\chi_j f_n\rangle+o(1).
\]
The second identity follows by expanding the gradient squares in the limit
of~\eqref{eq:virial}, or directly in \(2\|\nabla f_n\|^2\). Along a subsequence all
localized norms converge. A piece with vanishing norm contributes \(o(1)\) by the graph
bound. At least one norm has positive limit. Applying the separated cluster argument
to each such piece after normalization proves (i) and (iii) for weakly null sequences.

For a general sequence we take a subsequence attaining the lower limit and then a weakly
convergent subsequence. Testing on the domain shows that the weak limit is zero or an
eigenvector at \(E\). On subtracting it, the cross terms vanish by weak convergence against
\(B_C\) applied to the limit, whose own expectation is zero by~\eqref{eq:virial}. The weakly
null remainder satisfies (i) after normalization if necessary. If the total tends to zero, a
nonzero weak limit implies \(E\in\mathcal{P}_C\), while for a zero limit (iii) applies. The
induction in~\eqref{eq:induction} thus requires no closedness assumption on the threshold sets.

\subsection{Polynomial moments}\label{sec:polynomial}

We apply (iii) to polynomially weighted eigenvectors. For \(H_C\psi=E\psi\) with
\(E\notin\mathcal{T}_C\) and an integer \(k\ge1\), the truncated logarithmic weight is
\[
 \begin{aligned}
   F&=\frac{k}{2}\log\frac{1+|z|^2}{1+|z|^2/M^2},\qquad M\ge1,\\
   \nabla F&=g z,\qquad
   g=k\left(\frac1{1+|z|^2}-\frac1{M^2+|z|^2}\right)\ge0.
 \end{aligned}
\]
If \(\langle z\rangle^k\psi\notin L^2\), the norms of \(e^F\psi\) diverge as \(M\to\infty\).
We set \(f=e^F\psi/\|e^F\psi\|\). Each \(f\) belongs to \(H^2\) and satisfies
\begin{equation}\label{eq:weight}
  \begin{aligned}
   (H_C-E)f&=-2\nabla F\cdot\nabla f+(|\nabla F|^2-\Delta F)f\\
           &=-2i g A f+Z f,\qquad
   Z=(\dim z)g+|\nabla F|^2-\Delta F .
  \end{aligned}
\end{equation}
The first expression and \(\|\nabla f\|\le\epsilon\|\Delta f\|+C_\epsilon\|f\|\) give a
uniform \(H^2\) bound. The normalized vectors tend to zero in \(H^1\) on compact sets, while
\(\nabla F=O(\langle z\rangle^{-1})\) and \(Z,\Delta F=O(\langle z\rangle^{-2})\) uniformly.
Hence \(f\rightharpoonup0\) and \(\|(H_C-E)f\|\to0\).

With the inner product linear in its second argument, for fixed \(M\) the
expectation in~\eqref{eq:virial} is \(-2\,\mathrm{Im}\langle(H_C-E)f,A_L f\rangle\).
Substitution of~\eqref{eq:weight} followed by \(L\to\infty\) gives
\[
  \langle f,B_C f\rangle
       =-4\|\sqrt g\,A f\|^2-2\,\mathrm{Im}\langle Z f,A f\rangle .
\]
Indeed \(A_L=\chi^2 A-i\chi(z\cdot\nabla_z\chi)\) with scaled cutoffs. The
second term is a bounded multiplier supported on a receding shell. The weighted
pairings converge since \(\sqrt g\,A f\) and \(\langle z\rangle^{-1}Af\)
belong to \(L^2\). The last term in the expectation is bounded in modulus
by \(C\|\langle z\rangle Z f\|\|f\|_{H^1}=o(1)\) as \(M\to\infty\). The
nonpositive limsup and (i) imply that the expectation tends to zero. Part (iii)
of~\eqref{eq:induction} would then give \(E\in\mathcal{T}_C\), a contradiction.
Thus every polynomial moment is finite. By~\eqref{eq:generic} this holds for
every cluster eigenvector, with constants that may depend on the level.

For the tube the only nonsingleton proper clusters are pairs, covered by
Section~\ref{sec:pairmoment}. The negative levels accumulate at zero, but
the moment estimate requires no lower bound on their spacing.

\section{Ordinary modified wave operators}\label{sec:ordinary}

With \(\mu=\min(\alpha,\nu)\) for the tube and \(\mu\) as given in the
radial construction, the same argument yields existence and localization
of the ordinary channels in both examples. The estimates for the
momentum phase alone hold for every positive symbol order.

\subsection{Momentum phases}

For any partition \(\pi\) into at least two clusters the Hamiltonian
in orthogonal mass coordinates takes the form
\[
  \begin{aligned}
    H&=-\Delta_x+H^\pi+I(x,z),\qquad J(x)=I(x,0),\\
    I(x,z)&=\sum_{e\ \mathrm{intercluster}}V_e(L_e x+B_e z).
  \end{aligned}
\]
Here \(z\) denotes the internal coordinates, \(H^\pi\) the sum of the internal
Hamiltonians, and each \(L_e\) is onto. We write \(d_x=\dim x\). For breakup the \(z\)
variables are absent. On a normalized tensor of bound eigenvectors \(\phi(z)\) of total
internal energy \(E\) and an external momentum profile \(f\), the comparison acts by
\[
  C_\pi(t)(\phi\otimes f)
     = e^{-itE}\phi(z)U_f(t,x),\qquad
   U_f=\mathcal{F}_x^{-1}\big(e^{-iS_K(t,p)}f(p)\big) .
\]
We use the unitary Fourier transform with inverse phase \(x\cdot p\). For all
internal levels of the partition we define the real momentum phases by
\begin{equation}\label{eq:modifier}
  \begin{aligned}
    S_0(t,p)&=t|p|^2,\\
    S_{j+1}(t,p)&=t|p|^2+\int_1^t J(\nabla_p S_j(u,p))\,du,
            \quad 0\le j<K,
  \end{aligned}
\end{equation}
where the integer \(K>1/\mu\) and \(\delta=1/(K+1/2)\) are as in Section~\ref{sec:phase}.
More generally we may take \(0<\delta<\min(\mu,1)\) with \(1/\delta\) nonintegral
and \(K\) the least nonnegative integer such that \((K+1)\delta>1\). The iteration
in~\eqref{eq:phase} was in velocity coordinates. Here we work in momentum space and
evaluate \(J\) along successive approximations to the trajectory. For \(f\in C_c^\infty\)
supported away from all the planes \(L_ep=0\), we have, on a slightly larger
compact collision-free neighbourhood and in every fixed derivative norm,
\begin{equation}\label{eq:modifierbounds}
  \begin{aligned}
   S_j-S_{j-1}&=O(t^{1-j\delta})\quad(1\le j\le K),\\
   b_t=\nabla_p S_K/t&=2p+O(t^{-\delta}),\\
   \partial_t S_K-|p|^2-J(\nabla_p S_K)&=O(t^{-(K+1)\delta}).
   \end{aligned}
\end{equation}
Indeed \(J(tw)\) and its derivatives of any fixed order in \(w\) are \(O(t^{-\mu})\) near
\(2p\). We argue by induction on \(j\) in all derivative norms. After the first integration
the difference of successive integrands is \(O(t^{-\mu-j\delta})\) by the mean value
formula along the segment joining the scaled gradients. For large \(t\) the preceding
step keeps this segment in the neighbourhood. The weaker bound \(t^{-(j+1)\delta}\)
suffices after integration through \(j+1=K\). The last difference is the defect itself.

\subsection{Equivalence of phase conventions}
For any \(\mu>0\) the choice of phase within the following class leaves the range unchanged.
We allow any smooth real phase \(S\) with \(\nabla S/t\to2p\) and defect \(r=\partial_t
S-|p|^2-J(\nabla S)\) integrable in time, both locally off the
collision planes in every fixed \(C^j_p\) norm. Integration first yields
\(S-S_0=O(t^{1-\delta})\). If \(S-S_{l-1}=O(t^{1-l\delta})\), then
\[
  \partial_t(S-S_l)=r+O(t^{-\mu-l\delta})
\]
in the same norms by the segment estimate. Iterating up to \(l=K\), we
obtain an integrable right hand side at the last step. Thus \(S-S_K\)
has a finite real limit locally. By dominated convergence the comparisons
agree asymptotically up to a fixed unitary momentum multiplier. This covers
every admissible number of iterations by~\eqref{eq:modifierbounds} and
smooth Hamilton--Jacobi phases satisfying these bounds. For \(\mu>1/2\)
we may take \(1/2<\rho<\min(\mu,1)\). The Dollard phase \(S_1\) satisfies
\(\nabla S_1/t=2p+O(t^{-\rho})\) and has defect \(J(2tp)-J(\nabla
S_1)=O(t^{-2\rho})\), hence gives the same ranges. The lower limit of
integration in the straight-ray formula affects only the fixed phase.

\topic{An example at order one half}
At order one half the first defect can fail to be integrable. For example, on a positive
ray we take \(J(x)=x^{-1/2}\) for \(x\ge1\) with a smooth continuation elsewhere.
At \(p=1/2\) we write \(b_j(t)=\partial_p S_j(t,1/2)\). The first iteration gives
\[
 b_1(t)=t-2(\sqrt t-1)=1+(\sqrt t-1)^2,\qquad
 J(t)-J(b_1(t))=-t^{-1}+O(t^{-3/2}).
\]
In particular \(b_1\ge1\), so the next step is independent of the
continuation. Differentiating the recursion gives
\[
 b_2(t)=t-\int_1^t
   \frac{s+3(\sqrt s-1)}{[1+(\sqrt s-1)^2]^{3/2}}\,ds .
\]
Indeed \(\partial_p^2 S_1(s,1/2)=2s+6(\sqrt s-1)\).
For \(u=\sqrt t-1\), \(r=(1+u^2)^{1/2}\), the integral equals
\[
 2\left(r+6\operatorname{arsinh}u-5(u+1)/r+4\right),
\]
as follows by the substitution \(\sqrt s-1\) or by differentiation.
Thus \(b_1-b_2=6\log t+12\log2-2+O(t^{-1/2})\), and the second defect is \(O(t^{-3/2}\log t)\).
The example concerns only the sufficient integrability criterion for the phase.

\subsection{Spatial replacement}
To replace the potential along the trajectory by the position multiplier we need
\begin{equation}\label{eq:replacement}
  \left\|J(x)U_f-
   \mathcal{F}_x^{-1}\big(e^{-iS_K}J(\nabla S_K)f\big)\right\|_2
                     \le C_f t^{-1-\mu}.
\end{equation}
With \(w=x/t\), we localize the oscillatory integral by a smooth cutoff supported in
\(|w-b_t(p)|<\epsilon\) and equal to one on the half-size set. For sufficiently small \(\epsilon\)
the joining segments on the support stay uniformly away from collisions. On the complementary
region, integrations by parts in \(p\) with phase gradient \(t(w-b_t)\) yield \(O_j(t^{-j}\langle
w\rangle^{-j})\) for arbitrarily large \(j\). Indeed the derivatives of \((w-b_t)/|w-b_t|^2\)
are \(O_j(\langle w\rangle^{-1})\) and all amplitude derivatives are bounded there. Thus
the complementary integral decays rapidly in \(L^2_x\). On the support of the first cutoff,
\[
  J(tw)-J(tb_t)=(w-b_t)\cdot\int_0^1
         \nabla_\xi[J(t\xi)]_{\xi=b_t+\theta(w-b_t)}\,d\theta .
\]
The factor \(w-b_t\) acting on the exponential is \(1/(it)\) times its momentum derivative.
After one integration by parts the amplitude and its momentum derivatives of any fixed
order are \(O(t^{-1-\mu})\) uniformly in \(x\). Its Fourier series in \(p\) on a fixed
cube containing the support in its interior has coefficients bounded in \(L^\infty_x\)
by \(C_j t^{-1-\mu}\langle n\rangle^{-j}\). By Plancherel each Fourier mode multiplied
by the cube indicator and \(e^{-iS_K}\) has inverse transform of fixed \(L^2_x\) norm.
Summation with \(j>d_x\) gives~\eqref{eq:replacement} without a loss of \(t^{d_x/2}\).

\subsection{Existence and intertwining}
Outside a small fixed neighbourhood of \(2\operatorname{supp}f\) in \(x/t\), the
same nonstationary phase argument gives rapid decay of the \(L^2\) norm of \(U_f\).
Within this neighbourhood, for \(|z|\le c t\) with \(c>0\) sufficiently small,
\[
  |I(x,z)-J(x)|\le C t^{-1-\mu}|z|.
\]
For larger internal displacements we use boundedness of the interactions and \(\|\mathbf{1}_{|z|>ct}\phi\|\le
(ct)^{-2}\||z|^2\phi\|\) from Section~\ref{sec:pairmoment} or~\ref{sec:polynomial}.
We obtain for the norm of the full equation error the bound
\[
 C_{\phi,f}\left(t^{-1-\mu}+t^{-2}+t^{-(K+1)\delta}\right)
\]
by~\eqref{eq:modifierbounds} and~\eqref{eq:replacement}. All terms are integrable. For breakup
the internal error is absent. On finite sums of eigenstate tensors with smooth momentum profiles
of compact support off the collision planes, the comparison vectors are differentiable and
belong to the domain. Cook's argument thus gives the strong limit of \(e^{itH}C_\pi(t)\) on
a dense set. Isometry extends the limit to the entire ordinary channel space, including every
eigenlevel. A fixed time shift changes \(S_K\) by \(q|p|^2+O_q(t^{-\mu})\) locally off the
collision planes by~\eqref{eq:modifier}--\eqref{eq:modifierbounds}. The ranges therefore reduce
\(H\) and are absolutely continuous, with free energies shifted by the internal eigenvalues.

\subsection{Localization and orthogonality}
The velocity law needed for separation follows from the characteristic
function of \(x/t\) in the state \(U_f\). Its value at \(\zeta\) is
\[
  \int \overline{f(p)}f(p-\zeta/t)
            e^{i(S_K(t,p)-S_K(t,p-\zeta/t))}\,dp .
\]
The limit is the characteristic function of the pushforward of \(|f|^2dp\) under \(2p\),
by~\eqref{eq:modifierbounds} and density. For every intercluster edge the limiting law of
\(L_e x/t\) assigns zero mass to the origin since \(L_e\) is onto. Tightness of the bound
factors implies that \(B_e z/t\) tends to zero in probability. The scaled particle separation
therefore has the same limiting law as the scaled centre separation. Intracluster distances
remain tight. The localization estimates extend to finite sums by the triangle inequality
for the spatial projections and to arbitrary data by isometry and norm approximation.

Within a partition orthogonal eigenstate tensors have orthogonal ranges by isometry.
Distinct partitions have a pair together in one and apart in the other. For the separating
pair the limsup of the probability of a fixed ball is bounded by the limiting mass of
every closed scaled ball about zero. The fixed-ball test of Section~\ref{sec:spectral}
therefore proves orthogonality. The escaping states of Section~\ref{sec:spectral}
prove incompleteness for these wave operators. Complex conjugation reverses time
for the real Hamiltonian, conjugates the internal eigenvectors and sends \(f(p)\) to
\(\overline{f(-p)}\), yielding the incoming statement of Section~\ref{sec:statement}.

These localization estimates and Section~\ref{sec:spectral} prove Proposition~\ref{prop:orders} and hence
Theorem~\ref{thm:main}. For the radial construction they complete the proof of Theorem~\ref{thm:slow},
which together with the published upper bound proves Theorem~\ref{thm:sharp}.\hfill\(\square\)

\section{Critical scales and a driven pair}\label{sec:critical}

At the critical order \(m=\sqrt3-1\), with \(\sigma=1+m/2\), we have
\(m\sigma=1\) and \(m^2=2-2m<m\). The first identity precludes the choice of
scales used in the transfer argument. We shall also prove norm convergence
for a pair in a prescribed time-dependent potential under hypotheses on the
barriers and the terminal energy. We return to the exterior kinetic energy of
the autonomous problem in Sections~\ref{sec:sector} and~\ref{sec:true}.

\subsection{An obstruction independent of the time schedule}\label{sec:scaling}

For equal orders the two strict inequalities
\(\sigma<a=\tau(1+\mu)-1<\tau\), with \(\sigma=1+\mu/2\)
in this calculation, require
\[
   \frac{\sigma+1}{1+\mu}<\tau<1/\mu .
\]
Such a \(\tau\) exists precisely when \(\mu\sigma<1\). At equality the obstruction
persists for general choices of crossing times and radii. For a crossing of spatial
size \(R\) at exterior time \(T\), a bounded collection of smooth pair tails of order
\(m\) at separations comparable with \(T\) produces a linear splitting of absolute size
\[
  D=c(R,T)R\,T^{-1-m},\qquad 0\le c(R,T)\le C .
\]
The number of pairs is fixed, and the coefficient allows for cancellation
and faster decay. Since \(m\sigma=1\), we have the identity
\begin{equation}\label{crit:scale}
  (TD)^{1+m}=c(R,T)(R^\sigma D)^m.
\end{equation}
Indeed for \(D_0=RT^{-1-m}\) the quotient \((TD_0)^{1+m}/(R^\sigma D_0)^m\)
equals \(R^{1-m\sigma}=1\). Scaling \(D_0\) by \(c(R,T)\) gives the
displayed identity, which also holds when the splitting vanishes.

Independently of any power law for the schedule, smallness in traversal units
\(R^\sigma D\to0\) forces \(TD\to0\). In the subcritical construction at order
\(\mu\) we used \(\sigma_\mu=1+\mu/2\) and a tilt of size \(D\asymp
R^{-a}\) across a distance \(R\). The well correction in~\eqref{eq:columns}
uses \(R^{\sigma_\mu}D\asymp R^{\sigma_\mu-a}\to0\), whereas the crossing in
Section~\ref{sec:crossing} uses \(TD\asymp R^{\tau-a}\to\infty\). At equality even logarithmic
adjustments of the schedule cannot reconcile these limits. In fact~\eqref{eq:windows}
would require \(m<\nu<1/\sigma=m\). At the balanced scale \(R=T^m\) both quantities
equal \(c(R,T)\), so changing the constants cannot restore the two limits.

The role of the time scale can also be seen from the flux through a single
link. For a normalized solution of the finite tridiagonal equation we denote
by \(p(t)\) the mass strictly to the right of \(j\). In its derivative the
interior links cancel in pairs, leaving only the link across the cut. Thus
\[
 |p'(t)|\le 2|J_j|\,\|u_j\|\,\|u_{j+1}\|\le |J_j|.
\]
This holds also for vector entries and self-adjoint diagonal terms.
If \(|J_j|\lesssim D\) and \(R^\sigma D\to0\), no interval of length
\(O(T)\) can transport a fixed amount of mass across that cut.

The same flux estimate extends to arbitrarily many internal modes under a block bound.
We denote by \(P\) the fixed orthogonal projection onto one side of the transfer and by
\(A(t)\) a self-adjoint generator whose off-diagonal block \(P A(t)(1-P)\) is bounded
in norm by \(C D\). For a strong unit solution with the block decomposition valid on its
domain, we write \(p(t)=\|P u(t)\|^2\). The diagonal terms drop out on differentiation, so
\[
  |p'(t)|\le 2 C D\sqrt{p(t)(1-p(t))}.
\]
Consequently the change in \(\arcsin\sqrt{p(t)}\) on any interval of length at most
\(C'T\) is bounded by \(CC'TD\). The estimate extends to the endpoints by differentiating
\(\arcsin\sqrt{(p+\epsilon)/(1+2\epsilon)}\) and letting \(\epsilon\downarrow0\).
Under the block bound and the smallness hypothesis,~\eqref{crit:scale}
therefore precludes transfer of a fixed positive probability. A sharp spatial
cutoff of a differential operator need not satisfy the block bound, so no
general assertion excluding escape follows from~\eqref{crit:scale}.

\subsection{Convergence for the driven pair}\label{sec:driven}

There is a separate obstruction even without a discrete approximation, a small hopping hypothesis or
a transfer schedule. It uses the slow passage through the top of each barrier.

Let \(Y=(y,z)\in\mathbb R^d\). Suppose \(V\) is real and bounded and, for every sufficiently large
dyadic \(R\), on both sides of the origin satisfies
\begin{equation}\label{eq:top}
 V(Y)\ge -C R^{-2\sigma}(|y|-R)^2
 \qquad (0\le |y|-R\le \rho R),
\end{equation}
where \(0<\rho<1\) is fixed. For example, use the axial profile
of~\eqref{eq:barrierheight} on both half-axes with \(r=|y|\) and the
\emph{critical curvature} \(-2cR^{-2\sigma_m}\), where
\(\sigma_m=1+m/2=\sigma\). Any nonnegative height compatible with
boundedness works. Adding a nonnegative transverse term and multiplying
by a cutoff in \([0,1]\) preserve the lower bound.

Two distinctions matter here. With the earlier
\(\sigma_\mu=1+\mu/2<\sigma_m\), the quadratic term at
\(|y|-R=\rho R\) is \(-c\rho^2R^{-\mu}\). The heights
in~\eqref{eq:barrierheight} are \(o(R^{-\mu})\), so no fixed multiple
of \(R^{-m}\) bounds the negative part there. Also, for \(d>1\),
\eqref{eq:top} must hold uniformly in \(z\) on each transverse slice.
A spherical barrier at \(|Y|=R\) gives no such control at \(|y|=R\)
with arbitrary \(z\). In the wells boundedness suffices.

The time-dependent pair equation and the bounds on the perturbation are
\begin{equation}\label{eq:drive}
 \begin{gathered}
 i\psi'(t)=H(t)\psi(t),\qquad
 H(t)=H_0+W(t,Y),\qquad H_0=-\Delta_Y+V(Y),\\
 |W|\le C t^{-1-m}|y|,\qquad |W_t|\le C t^{-2-m}|y|.
 \end{gathered}
\end{equation}
Here \(W\) is real and continuously differentiable in time. This includes \(W=F(t)y\) for
\(F(t)=(tv_1)^{-1-m}\) with \(v_1\) bounded away from zero on the positive axis.

One may include an auxiliary parameter \(\lambda\) in a direct integral
over a \(\sigma\)-finite measure space. Require jointly measurable
multipliers \(V(\lambda,Y)\), \(W(t,\lambda,Y)\) with the stated
regularity in almost every fibre and uniform bounds, including a common
starting radius in~\eqref{eq:top}. In particular \(W(t)\) acts as a
strongly measurable field from \(D(y)\), with its graph norm, to
\(L^2_Y\). No derivative acts on \(\lambda\).
The strong solution, its domain and moment conditions, and the terminal
norm below are then understood in the integrated space. The proof
requires no pointwise terminal limit.

\begin{proposition}[The driven pair at the critical order]\label{prop:critical}
Assume~\eqref{eq:top} and~\eqref{eq:drive}. Suppose \(\psi\) is a normalized strong solution for
\(t\ge1\), continuously differentiable in \(L^2\), with values in \(H^2\cap D(y)\) and locally
bounded \(\|y\psi(t)\|\). If
\begin{equation}\label{eq:terminal}
 \|H(t)\psi(t)\|\longrightarrow0,
\end{equation}
then \(\psi(t)\) converges in norm to a unit vector in \(\ker H_0\). In particular no such solution
can escape to infinity. The norm condition \eqref{eq:terminal} is stronger than convergence of the signed
energy expectation to zero.
\end{proposition}
\begin{proof}
\emph{An energy estimate from the terminal condition.} To control the variation of the perturbation in
time we first estimate \(M(t)=\|y\psi(t)\|\). Since \(\|\psi'(t)\|\) is bounded, the energy form yields
\(\|\nabla\psi(t)\|\le C(1+t^{-1-m}M(t))^{1/2}\). We truncate \(y\) by functions of Lipschitz constant
one. Differentiating the resulting squared norms by~\eqref{eq:drive} and passing to the limit, we obtain
\[
 M(t)\le M(1)+2\int_1^t\|\partial_y\psi(s)\|\,ds.
\]
Thus \(M(t)\le Ct\), by comparison with a sufficiently large linear supersolution of
\(b'=C(1+t^{-1-m}b)^{1/2}\).

For fixed \(q>0\) the distance \(d_q(t)=\|\psi(t+q)-\psi(t)\|\) tends to zero by~\eqref{eq:terminal}. On
subtracting the two equations we use the symmetry of \(H(t)\) on the common domain. Hence the derivative
of \(d_q\) is bounded in modulus by \(\|(W(t+q)-W(t))\psi(t+q)\|\) almost everywhere. For \(0<q\le1\) this
is \(\le Cq t^{-1-m}\). Integrating from infinity, dividing by \(q\) and letting \(q\downarrow0\), we find
\begin{equation}\label{eq:rate}
 \|\psi'(t)\|\le Ct^{-m}.
\end{equation}

\smallskip
\noindent\emph{Logarithmic cutoffs at the barrier tops.} The comparison at two times will require control
of the first moment in the tail. For \(1/2<p<m\), \(Y_*(t)=t^m/(\log t)^p\) and any \(N>0\) we shall prove
\begin{equation}\label{eq:first-moment}
 \int_{|y|\ge Y_*(t)} |y|\,|\psi(t,Y)|^2\,dY
       \le C_N t^m(\log t)^{-N} \qquad (t\gg1).
\end{equation}
The same estimate holds for any fixed positive multiple of the cutoff. The decay
index \(N\) is arbitrary. A bound on the tail probability alone would not suffice.

With \({\gamma_{\mathrm c}}=\sigma/2+1/4\) we have \(\sigma-1/2<{\gamma_{\mathrm c}}<1\). We fix an
integer \(k\), to be chosen large. At each barrier \(R\) we use the coordinate \(s=|y|-R\) and place \(k\)
transitions in \(R^{\gamma_{\mathrm c}}<s<\rho R\). They correspond to \(k\) disjoint closed subintervals
of \(({\gamma_{\mathrm c}},1)\) in increasing order with positive gaps. On the \(i\)-th interval \(\chi_i\)
increases smoothly from 0 to 1 as a function of \(\log s/\log R\) and is extended by constants. The
estimates may depend on \(k\). Each derivative is bounded by \(C_k/(s\log R)\) on its transition. We write
\[
 P_i(t)=\int\chi_i|\psi(t)|^2,\qquad P_0=1 .
\]
A smooth weight \(b_i\) equal to \(1/s\) on the transition can be supported in a
slightly larger interval of the logarithmic coordinate where \(\chi_{i-1}=1\) for
\(i>1\), with \(|b_i|\le C/s,\ |b_i'|\le C/s^2\). All these weights vanish near \(y=0\).

From~\eqref{eq:drive} we obtain by integration by parts
\[
 \|\nabla(b_i\psi)\|^2
  =\operatorname{Re}\langle b_i^2\psi,H(t)\psi\rangle
   +\|b_i'\psi\|^2-\int(V+W)b_i^2|\psi|^2 .
\]
By~\eqref{eq:top}, \eqref{eq:drive}, \eqref{eq:rate} and the bound
\(|y|\le(1+\rho)R\) on the support, the right hand side is at most
\[
 C_k\left[
 R^{-2{\gamma_{\mathrm c}}} t^{-m}P_{i-1}^{1/2}
 +(R^{-4{\gamma_{\mathrm c}}}+R^{-2\sigma}+R^{1-2{\gamma_{\mathrm c}}}t^{-1-m})P_{i-1}
 \right].
\]
The derivative bound on the cutoff and the probability current formula imply
\[
 |P_i'(t)|\le
 \frac{C_k}{\log R}P_{i-1}^{1/2}
    \left(\|\nabla(b_i\psi)\|+\|b_i'\psi\|\right).
\]
For \(Q_i(t)=\sup_{1\le r\le t}P_i(r)\) we obtain by integration, since the
initial tail is \(O(R^{-2})\) and \(2{\gamma_{\mathrm c}}>\sigma\),
\begin{equation}\label{eq:recursion}
 \begin{split}
 Q_i&\le C_k\left(R^{-2}+A Q_{i-1}+B Q_{i-1}^{3/4}\right),\\
 A&=\frac{tR^{-\sigma}+R^{1/2-{\gamma_{\mathrm c}}}t^{(1-m)/2}}{\log R},\qquad
 B=\frac{R^{-{\gamma_{\mathrm c}}}t^{1-m/2}}{\log R}.
 \end{split}
\end{equation}

For \(R\ge cY_*(t)\) the quantity \(\eta=(tR^{-\sigma}/\log R)^{1/4}\) tends to zero
uniformly as \(t\to\infty\), since \(p\sigma<1\). In particular \(A\le2\eta\) for
large \(t\). Indeed, the second term of \(A\) divided by \(\eta\) tends to zero by
\(1/2-{\gamma_{\mathrm c}}+\sigma/4<0,\ (1-m)/2<1/4\). Young's inequality gives \(B
x^{3/4}\le \eta x+C B^4\eta^{-3}\). For instance, with \(a=(\eta x)^{1/4}\) and \(b=B/\eta^{3/4}\),
\[
  3a^4+b^4-4a^3b=(a-b)^2(3a^2+2ab+b^2)\ge0 .
\]
Iterating \eqref{eq:recursion} from \(Q_0=1\) gives
\begin{equation}\label{eq:tail}
 \Pr_t\{|y|\ge(1+\rho)R\}\le Q_k(t)
 \le C_k(R^{-2}+B^4\eta^{-3}+\eta^k).
\end{equation}
Here \(k\) is fixed before taking \(t\) large enough to make the geometric ratio less than \(1/2\).

To recover the first moment we sum~\eqref{eq:tail} with weight \(R\) over dyadic \(R\) starting just
below \(Y_*(t)/(1+\rho)\). The first term contributes \(O(1/Y_*)\). For the second term we have
\[
 R B^4\eta^{-3}
 =R^{1-4{\gamma_{\mathrm c}}+3\sigma/4}\,t^{4-2m-3/4}(\log R)^{-13/4}.
\]
The exponent of \(R\) is \(-5\sigma/4\), so the sum is \(O_*(t^{2-2m})\) up to
logarithmic losses, with \(2-2m<m\). For \(k>4/\sigma\) the third sum is
\[
 O_k\left(Y_*(t)\,(\log t)^{-k(1-p\sigma)/4}\right).
\]
Taking \(k\) sufficiently large proves~\eqref{eq:first-moment}.

\smallskip
\noindent\emph{A second gain from two-time comparisons.} We use the variation on a
doubling interval to improve the truncated moment. The quantities to be estimated are
\[
 D(t)=\sup_{r\ge t,\ 0\le q\le r}d_q(r),\qquad
 X(s)=\|\mathbf 1_{|y|\le Y_*(s)}y\psi(s)\|.
\]
Here \(d_0(r)=0\). For fixed \(q\) we differentiate the squared distance using~\eqref{eq:drive}.
The common Hamiltonian drops out, leaving a derivative bounded in modulus by
\[
 2|\operatorname{Im}\langle\psi(s),
               (W(s+q)-W(s))\psi(s+q)\rangle|.
\]
On \(|y|\le Y_*(s)\) the multiplier is real, so we may subtract \(\psi(s)\) from the second vector. On
the complement we apply Cauchy--Schwarz with weight \(|y|\) and~\eqref{eq:first-moment} at \(s,s+q\).
The cutoff radii are comparable when \(0\le q\le r\le s\). Integrating with \(d_q(\infty)=0\), we obtain
\begin{equation}\label{eq:two-times}
 d_q(r)^2\le C_N q\int_r^\infty s^{-2-m}
     \left[X(s)D(t)+s^m(\log s)^{-N}\right]\,ds,\qquad r\ge t.
\end{equation}
The bound \(X(s)\le Y_*(s)\) gives \(D(t)^2\le C(\log t)^{-p}D(t)+C_N(\log t)^{-N}\),
hence \(D(t)=O((\log t)^{-p})\) for \(N>2p\).

To estimate the truncated moment of \(\psi(s)\) we compare it with \(\psi(s_0)\) at \(s_0=s/(\log s)^4\). At
most \(C\log\log s\) doublings and one partial doubling give a norm difference \(O((\log s)^{-p}\log\log s)\).
By~\eqref{eq:first-moment} the first absolute moment at \(s_0\) is \(O(s_0^m)\). Thus
\[
 \begin{split}
 X(s)&\le C Y_*(s)(\log s)^{-p}\log\log s
                 + C\sqrt{Y_*(s)s_0^m}\\
     &\le C s^m(\log s)^{-2p}\log\log s ,
 \end{split}
\]
where we used \(p<m\). With this improved estimate in~\eqref{eq:two-times} and \(N>4p\),
the same quadratic inequality yields \(D(t)=O((\log t)^{-2p}\log\log t)\). Since
\(2p>1\), we have \(\sum_j D(2^j)<\infty\), and the state is Cauchy on the entire time
tail. By the ballistic bound \(\|W(t)\psi(t)\|=O(t^{-m})\), so \(\|H_0\psi(t)\|\to0\)
by~\eqref{eq:terminal}. Closedness of \(H_0\) places the unit norm limit in its kernel.
\end{proof}

The barrier lower bound \eqref{eq:top} and the terminal norm condition \eqref{eq:terminal} are substantive
restrictions. Moreover, the full autonomous equation in velocity coordinates retains
\(t^{-2}\Delta_v\), which couples different velocities. Proposition~\ref{prop:critical} therefore
leaves asymptotic completeness at \(\mu=m\) undecided.

\section{The critical sector of pairs and singletons}\label{sec:sector}

The preceding proposition uses both the decay of
\(\|H(t)\psi(t)\|\) and a lower bound at successive barrier
tops. For general smooth symbols of order \(m\) we instead
start from spatial localization and bounded spectral tests
on the autonomous evolution. In the sector so defined
the comparison reduces the remaining question to a single
driven pair. It allows simultaneous returns of the pairs,
in particular in the coupled \(2+2\) system.

The reduction to zero internal energy has a three-body precedent.
G\'erard \cite[p.~XIX-7]{GSEDP} isolates an exceptional pair
whose energy tends to zero while the third particle separates
linearly. He describes its effective time-dependent Hamiltonian.
Skibsted \cite[Section~1.3]{SkI}, following Derezi\'nski
\cite{Derezinski}, reduces the localized comparison to the zero
spectral subspace of the asymptotic pair energy. Derezi\'nski's
cluster size estimate, recalled in \cite[Theorem~2.3]{GSEDP},
already gives the scale \(t^{2/(2+\mu)}\) used in
\cite[Theorem~1.1]{SkI}. We test the energy of each pair
separately and compare the evolutions in both directions
for all pairs at once. The direct integral retains the
individual drives and allows entangled data.

\subsection{Localization and terminal spaces}

For a finite partition into pairs and singletons with at least two clusters, we choose
mass coordinates with kinetic energy \(-\Delta_x-\sum_{j=1}^k\Delta_{y_j}\). Here \(x\)
is the exterior variable and \(y_j\) are the \(k\ge1\) internal pair variables. We write
\(y=(y_1,\ldots,y_k)\). In these last two sections \(h\) denotes the internal Hamiltonian, so that
\[
  h_j=-\Delta_{y_j}+V_j(y_j),\quad h=\sum_j h_j,\quad
   H=-\Delta_x+h+I(x,y).
\]
The mass factors enter the linear arguments of the smooth pair potentials.
We assume~\eqref{eq:symbol} at \(\mu=m\), without sign or symmetry conditions.
For a compact set \(K\) of exterior velocities disjoint from the intercluster
collision planes, we single out the states \(f(t)=e^{-itH}f\) satisfying
\begin{equation}\label{crit:tests}
  \begin{aligned}
     \|\mathbf{1}_{x/t\notin O}f(t)\|&\to0 &&\text{for every open }O\supset K,\\
     \|\mathbf{1}_{|y|>\epsilon t}f(t)\|&\to0 &&(\epsilon>0),\\
     \|\rho_j f(t)\|&\to0 &&(1\le j\le k),\qquad
                                  \rho_j=h_j(h_j-i)^{-1}.
  \end{aligned}
\end{equation}
In the forward direction we begin with \(f\in D(H)\). The bounded tests
\(\rho_j\) express concentration of each pair energy at zero. Convergence of
the signed expectation of the total internal energy would not suffice.

To localize the intercluster potential we take a real smooth cutoff \(0\le \mathcal J(v,z)\le1\) of
compact support away from the intercluster collision planes in the scaled variables, equal to one
near \(K\times\{0\}\). On its support the scaled intercluster distances are bounded away from zero.
The localized potential, its value at the cluster centres and its individual pair increments are
\[
  \begin{aligned}
    P(t,v,y)&=\mathcal J(v,y/t) I(tv,y),\qquad P_0(t,v)=P(t,v,0),\\
    W_j(t,v,z)&=P(t,v,0,\ldots,z,\ldots,0)-P_0(t,v).
  \end{aligned}
\]
For fixed \(v\) we denote by \(U_j(t,v)\) the evolution from time 1
generated by \(h_j+W_j(t,v,y_j)\). Its terminal space is
\[
  \mathcal{K}_j(v)=\{a:\|\rho_j U_j(t,v)a\|\longrightarrow0\}.
\]

\Needspace{12\baselineskip}
\begin{theorem}[Comparison in the pair sector]\label{thm:comparison}
The vectors satisfying~\eqref{crit:tests} are precisely the initial
states with norm asymptotes
\begin{equation}\label{crit:comparison}
 \begin{aligned}
  f(t,x,y)&=t^{-d_x/2} e^{i|x|^2/(4t)}a(t,x/t,y)+o_{L^2}(1),\\
  a(t,v,\cdot)&= e^{-i\int_1^t P_0(s,v)\,ds}
         \left(\bigotimes_j U_j(t,v)\right)g(v),
 \end{aligned}
\end{equation}
where \(g\) ranges over the direct integral on \(K\) of \(\bigotimes_j\mathcal{K}_j(v)\) in
Lebesgue measure, extended by zero outside \(K\). Each \(g\) gives a unique \(f\),
isometrically, and time translation acts on \(g\) by \(e^{-iq|v|^2/4}\). In particular the
image is reducing and absolutely continuous. The amplitudes need not be products. The
conclusion holds for arbitrary simultaneous returns of the pairs.
\end{theorem}

If almost everywhere each terminal space evolves by strong convergence onto \(\ker h_j\),
then~\eqref{crit:comparison} reduces to the ordinary zero-mode comparison in this sector.
Theorem~\ref{thm:comparison} leaves this one-pair question open. It does exclude a
defect in~\eqref{crit:tests} due solely to the quadratic coupling of two slow pairs.

\subsection{Internal evolution at fixed velocity}\label{sec:internal}

We first omit the exterior kinetic energy. We work in one fibre or in
a direct integral with the measurability convention of
Section~\ref{sec:driven}. Thus \(W(t,v,y)\) is real and jointly
measurable, smooth in \((t,y)\) for almost every \(v\), with the uniform bounds
\begin{equation}\label{crit:symbol}
  |\partial_t^l\partial_y^\alpha W|\le C_{l\alpha}t^{-m-l-|\alpha|}.
\end{equation}
Let \(U(t)\) be the evolution of \(h+W\) from 1. For each fixed time
the multipliers form a strongly measurable operator field. Iterating
the integral equation with the unperturbed evolution \(e^{-i(t-1)h}\)
on compact time intervals gives strongly measurable propagators and
adjoints. The smooth cutoffs defining \(P,P_0,W_j\) satisfy these
requirements. The internal graph domain \(D(h)\) is the
common intersection of the \(D(h_j)\), with equivalent sum norm by Fourier transformation
and bounded potentials. In this graph norm \(U(t)\) and \(U(t)^*\) are uniformly bounded.
Indeed, the derivative of \(U(t)^*(h+W)U(t)\) is the conjugate of \(\partial_t W\),
which is integrable in operator norm. Integration gives the graph bound in both time
directions. On finite intervals these identities follow from preservation of the graph
domain for smooth bounded multipliers, or by iteration of the integral equation.

By the first two spatial derivative bounds, \([W,h_j]\) is \(O(t^{-1-m})\) from the graph domain
to \(L^2\). Integration on smooth data and extension by the graph bound give a strong limit of
\(U^* h_j U\) on this domain. The remainder is bounded by \(Ct^{-m}\) times the graph norm of
the datum. For the transported \(\rho_j\) the convergence is in operator norm by the resolvent
identity and the bound on \([W,h_j](h_j-i)^{-1}\), with the other variables treated as parameters.

The terminal condition thus defines a closed subspace
\(\mathcal{K}_U=\{a:\|\rho_j U(t)a\|\to0\text{ for all }j\}\). On this space we have
\begin{equation}\label{crit:graph}
  \|a\|_{D(h)}\le C\|a\|,\qquad
                \|h_j U(t)a\|\le C t^{-m}\|a\|.
\end{equation}
Indeed the joint projection \(E=\prod_j\mathbf{1}_{[-1,1]}(h_j)\) leaves \(U(t)a\) unchanged
up to \(o(1)\). The vectors \(U(t)^*E U(t)a\) therefore converge to \(a\) in norm. Their graph
norms are bounded by \(C\|a\|\), proving the first assertion by weak compactness. The limit of
\(U^*h_j U a\) is zero since the pairing with any graph vector \(b\) is bounded by \(\|(h_j+i)U
b\|\|\rho_j U a\|\). The remainder estimate on the graph domain proves~\eqref{crit:graph}.

\subsection{Propagation on the critical scale}
The decay of each pair energy controls the outward current on the critical
scale. More precisely, for each fixed terminal vector we have
\begin{equation}\label{crit:propagation}
  \|\mathbf{1}_{|y_j|>B t^m}U(t)a\|\longrightarrow0
\end{equation}
for some sufficiently large fixed \(B\). Here and below we use a smooth decreasing cutoff \(G\)
on the nonnegative axis, equal to one up to 1 and zero from 2 on, with \(-(G^2)'=b^2\) for a
smooth bump. For instance, we can take the square root of the normalized tail integral of the
square of a flat exponential bump. For \(R=B_0(t+S)^m\), \(S\ge0\), we write \(G_R=G(|y_j|/R)\),
\(b_R=b(|y_j|/R)\). For a unit vector \(w\) satisfying \(\|h_jw\|\le e\), integration by parts gives
\[
  \|b_R\nabla_j w\|\le C R^{-m/2}\|b_Rw\|+C(e^{1/2}+R^{-1}).
\]
Indeed \(\|\nabla_j(b_Rw)\|^2=\operatorname{Re}\langle b_R^2w,h_j w\rangle
-\langle b_R w,V_j b_R w\rangle+\|(\nabla_j b_R)w\|^2\). The current term for \(G_R^2\) is
bounded in modulus by \(2R^{-1}\|b_Rw\|\|b_R\nabla_jw\|\), while the explicit time derivative
contributes at least \(m\|b_Rw\|^2/(t+S)\). Since \(m(1+m/2)=1\), the latter absorbs the
leading current for large \(B_0\). Young's inequality bounds the remaining negative part by
\begin{equation}\label{crit:current}
  C(t+S)R^{-2}(e+R^{-2}).
\end{equation}
By homogeneity the bound holds also for \(\|w\|\le1\), \(\|h_jw\|\le e\). For terminal
data~\eqref{crit:graph} allows \(e=Ct^{-m}\). The error is then dominated by the integrable
function \(C(t^{1-3m}+t^{1-4m})\) and its integral tends to zero as \(S\to\infty\).
Since the initial cutoff tends to one and for \(t\ge S\) its support lies in \(|y_j|\le
2^{1+m}B_0 t^m\), we obtain~\eqref{crit:propagation}.

\subsection{Removal of the mixed terms}\label{sec:mixed}

We compare two evolutions \(U,\widetilde U\) with potentials \(W,\widetilde W\)
satisfying~\eqref{crit:symbol}. The additional hypothesis is that for each sufficiently large fixed \(B\)
\begin{equation}\label{crit:integrability}
  \int_1^\infty
   \|\mathbf{1}_{\{\max |y_j|\le 2Bt^m\}}(W-\widetilde W)(t)\|_\infty\,dt<\infty .
\end{equation}
In a direct integral the essential supremum includes the parameter. Under this hypothesis
\(\widetilde U(t)^*U(t)\) converges strongly on \(\mathcal{K}_U\) to a unitary map onto
\(\mathcal{K}_{\widetilde U}\). The spatial localization in~\eqref{crit:propagation}
gives only an \(o(1)\) tail, without the decay rate needed for a direct Cook estimate.

We therefore combine spatial localization with shrinking energy cutoffs. For \(m^2<\beta<m\)
we take a real even \(\xi\in C_c^\infty\), equal to 1 near 0 and nonincreasing on the positive
axis, with \(-s\xi'(s)=q(s)^2\) for smooth \(q\). Such a cutoff is obtained by integrating a
squared bump divided by \(s\) over the positive transition interval and reflecting. We set
\[
  X_t=\prod_j\xi(t^\beta h_j),\qquad
   C_t=\prod_jG(|y_j|/(B t^m))^2,\qquad B_t=X_t C_t X_t.
\]
For each smooth compactly supported \(\eta\), Fourier inversion and Duhamel's formula give
\begin{equation}\label{crit:commutators}
  \|[\eta(t^\beta h_j),W]\|\le C t^{\beta-1-m},\qquad
   \|[\eta(t^\beta h_j),C_t]\|\le C t^{\beta-m}.
\end{equation}
We first restrict the data to \(|h_j|\le L\), with \(L\) large enough to cover the spectral
support of \(\eta(t^\beta\,\cdot)\) for all \(t\ge1\). On this subspace the energy form bounds
the \(j\)-gradient of \(e^{ir h_j}\) applied to a unit vector uniformly in time. Duhamel's formula
bounds the commutator with this evolution by \(C|r|\) times the sum of the first two multiplier
derivative bounds. Fourier inversion introduces the factor \(t^\beta\). The compression to the
complementary subspace vanishes, and taking adjoints gives the remaining off-diagonal estimate.

Along either evolution \(w(t)\) with unit initial data, differentiation of the expectation of \(\xi(t^\beta
h_j)\) and~\eqref{crit:commutators} give
\begin{equation}\label{crit:energy}
  \int_1^\infty \|q(t^\beta h_j)w(t)\|^2\,dt/t\le C ,
\end{equation}
since the explicit derivative is \(-\beta q^2/t\). For the spatial
cutoffs we have, as an inequality of bounded forms,
\begin{equation}\label{crit:positive}
  D_t=X_t(C_t'+i[h,C_t])X_t\ge -e(t)1,\qquad
                   e(t)=C(t^{1-2m-\beta}+t^{1-4m})\in L^1 .
\end{equation}
Indeed, in the \(j\)-th summand the spatial cutoffs for the other pairs act on \(X_t\) applied
to a unit vector. Their product commutes with \(h_j\), so the resulting vector has norm at
most one and \(h_j\) norm \(O(t^{-\beta})\). The bound follows from~\eqref{crit:current}
with \(S=0\), and the integrability condition is precisely \(\beta>2-2m=m^2\).

\topic{Strong comparison}
To deduce strong convergence from~\eqref{crit:positive} we need an estimate for fixed \(a\)
uniform in the test vector \(b\). In the derivative of \(\langle\widetilde U b,B_t U a\rangle\)
the principal term is the pairing with \(D_t\). The full operator between the evolutions is
\[
 D_t + X_t' C_t X_t + X_t C_t X_t'
     + i\widetilde W X_t C_t X_t - i X_t C_t X_t W .
\]
Commuting the multipliers through the adjacent \(X_t\)'s gives an error \(O(t^{\beta-1-m})\),
integrable since \(\beta<m\). The remaining difference is integrable by~\eqref{crit:integrability}.
Each term from differentiation of \(X_t\) contains a factor \(-\beta q(t^\beta h_j)^2/t\)
and commuting internal energy cutoffs. We place one \(q\) on each side of the pairing.
Commuting it through \(C_t\) when necessary introduces an error \(O(t^{-1+\beta-m})\)
by~\eqref{crit:commutators}. Cauchy--Schwarz and~\eqref{crit:energy} bound the integral of
each resulting term. Its tail tends to zero uniformly for \(\|b\|\le1\) with \(a\) fixed.

The same estimates apply to the two diagonal pairings. Thus the integral of the positive form
\(D_t+e(t)1\) along either evolution is bounded on the unit ball, as follows by integrating the
derivative of the expectation of \(B_t\). For \(D_t^+=D_t+e(t)1\) Cauchy--Schwarz now gives
\[
 \sup_{\|b\|\le1}\int_s^\infty
    |\langle\widetilde U(t)b,D_t^+U(t)a\rangle|\,dt
 \le C\left(\int_s^\infty
   \langle U(t)a,D_t^+U(t)a\rangle\,dt\right)^{1/2}.
\]
The right hand side tends to zero, proving the strong Cauchy criterion for \(\widetilde
U^* B_t U\). The differentiations, initially on the graph domain, are
justified for general data by the bounded form estimates.

On \(\mathcal{K}_U\), \eqref{crit:graph} implies \(\|(1-X_t)U a\|\le Ct^{\beta-m}\|a\|\),
and~\eqref{crit:propagation} allows us to remove \(C_t\). Thus \(\widetilde U^* U a\) converges in
norm. The limit belongs to \(\mathcal{K}_{\widetilde U}\) by asymptotic equality of the solutions and
boundedness of \(\rho_j\). Interchanging the evolutions and using norm convergence shows that the two
comparison maps are inverse isometries. We can now remove the mixed part of the intercluster interaction.

\subsection{Decoupling the pairs}
In particular take \(W=P-P_0\), \(\widetilde W=\sum_j W_j\). Their difference on the region
in~\eqref{crit:integrability} is \(O_B(t^{-2-m}t^{2m})=O_B(t^{m-2})\).
Indeed, telescope \(P(t,v,y)-P_0(t,v)\) by adding \(y_j\) in
increasing order. Subtracting the increment with all other coordinates
zero gives a double integral of a mixed second derivative. Hence
\[
  |W-\widetilde W|\le C t^{-2-m}\sum_{i<j}|y_i|\,|y_j|.
\]
The single-pair terms are kept in full, including their nonlinear parts.
Both \(W\) and \(\widetilde W\) satisfy~\eqref{crit:symbol} by the support
of \(\mathcal J\). The evolution for \(\widetilde W\) is the tensor
product of the individual pair evolutions at each \(v\). Its terminal space at that velocity
is exactly \(\bigotimes_j\mathcal{K}_j(v)\). For a fixed \(j\), expand the initial vector in
an orthonormal basis of the other factors and use unitarity on those factors. The squared
test norm is the sum of the squared tests on the coefficient vectors, so vanishing is
equivalent to each coefficient lying in \(\mathcal{K}_j(v)\).
For the reverse implication one uses that the squared norms of the
initial coefficient vectors are summable and dominate the tests. Intersect the commuting factor
projections. For the product evolution the fields
\(T_j(v)=\lim_{t\to\infty}\widetilde U(t,v)^*\rho_j\widetilde U(t,v)\)
are strongly measurable by the uniform operator norm estimates of
Section~\ref{sec:internal}. Put \(A(v)=\sum_j T_j(v)^*T_j(v)\).
The projection onto the common kernel is the strong limit of
\((1+nA(v))^{-1}\) as \(n\to\infty\), hence is measurable.
By dominated convergence the sum of the squared test norms tends
to \(\int\langle g(v),A(v)g(v)\rangle\,dv\).
Thus the terminal space is the direct integral of the fibre kernels.
This proves the internal part of~\eqref{crit:comparison}.

\section{Comparison with the autonomous evolution}\label{sec:true}

To pass from the autonomous evolution to the fibre evolution
we first localize away from intercluster collisions and then
remove the exterior kinetic energy in the moving frame. The
difficulty in the first comparison is that~\eqref{crit:tests}
gives no rate of decay for the norm outside the cone.
By retaining the exterior kinetic energy in both generators
we obtain a bound uniform in the final time.

\subsection{Three evolutions in the velocity representation}

The unitary transformation to exterior velocity coordinates is given by
\[
  (\mathcal{D}(t)a)(x,y)=t^{-d_x/2}e^{i|x|^2/(4t)}a(x/t,y),\qquad p_v=-i\nabla_v .
\]
In these coordinates the full, localized and fibre generators are, respectively,
\[
  L_1=h+t^{-2}p_v^2+I(tv,y),\qquad
   L_{\mathcal J}=h+t^{-2}p_v^2+P,\qquad L_0=h+P .
\]
We denote the corresponding propagators from time 1 by \(S_\ell(t)\). In particular
\(S_1(t)=\mathcal{D}(t)^*e^{-i(t-1)H}\mathcal{D}(1)\), as follows by differentiating
\(\mathcal{D}(t)\) on Schwartz functions as in Section~\ref{sec:autonomous}.
Free propagation and bounded perturbation give all three evolutions. On finite
time intervals the spatial derivatives of the transformed multipliers are bounded
to every order. Thus the bounded form identities extend from smooth data by
density, without any global \(v\)-moment assumption on the full state.

The two comparisons \(S_{\mathcal J}(t)^*S_0(t)\) and \(S_0(t)^*S_{\mathcal J}(t)\)
converge strongly to inverse unitaries. Indeed, the cutoff bounds the first
two \(v\)-derivatives of \(P\) by \(Ct^{-m}\) everywhere. For data with two
velocity derivatives, integration of the differentiated equations for either
evolution gives \(O(t^{1-m})\) for the first derivative and \(O(t^{2-2m})\)
for the second. Thus the omitted kinetic term is \(O(t^{-2m})\) on a
dense set in both directions, and the assertion follows by Cook's argument
and density. Factoring the scalar phase \(e^{-i\int_1^t P_0(s,v)\,ds}\)
out of the fibre evolution leaves the generator \(h+P-P_0\) of
Section~\ref{sec:mixed}. The tests in~\eqref{crit:tests} are bounded in the
moving frame and so are preserved under asymptotic equality in norm.

\subsection{Exterior momentum on a localized state}\label{sec:momentum}

For \(f\in D(H)\) satisfying~\eqref{crit:tests} we need a local estimate of the difference
between momentum and half the scaled position. For any smooth real cutoff \(a(v,z)\) compactly
supported away from the intercluster collision planes and equal to 1 near \(K\times\{0\}\), we set
\[
  a_t=a(x/t,y/t),\qquad Z_t=a_t(p_x-x/(2t)).
\]
To prove \(\|Z_t f(t)\|\to0\) we use the Heisenberg derivative \(\mathfrak d A=A'+i[H,A]\). We have
\[
  \mathfrak d Z_t=-Z_t/t+(\mathfrak d a_t)(p_x-x/(2t))-a_t\nabla_x I .
\]
The last term is \(O(t^{-1-m})\) in operator norm. Applied to \(f(t)\), the middle
term is \(O(t^{-1})\) by the uniform \(H^2\) bound and is supported in the scaled
transition region of \(a\). There \(\|Z_t f(t)\|_{\mathrm{transition}}=o(1)\).
Indeed a slightly larger cutoff still vanishes near \(K\times\{0\}\). Its product
with \(f(t)\) tends to zero in norm by~\eqref{crit:tests} and is uniformly bounded
in \(H^2\), hence tends to zero in \(H^1\). The product rule now gives
\[
  \frac d{dt}\|Z_t f(t)\|^2=-\frac2t\|Z_t f(t)\|^2+o(1/t).
\]
The integrated identity extends from smooth data by graph norm approximation on
finite intervals since the right hand side involves at most second derivatives.
Multiplication by \(t^2\) and integration prove the asserted decay.

In the moving frame \(p_x-x/(2t)\) becomes \(p_v/t\). At time \(s\) the full state
is therefore unchanged up to \(o(1)\) by any smooth momentum cutoff equal to one
for \(|p_v|\le\epsilon s\), for fixed \(\epsilon>0\). Indeed inserting \(a(v,y/s)\)
changes the state by \(o(1)\). Differentiation of \(a\) contributes \(O(1/s)\) after
division by \(s\), and the norm of the Fourier tail of the product is at most its
\(p_v/s\) norm divided by \(\epsilon\). The argument still applies after a fixed
smooth velocity cutoff equal to one near \(K\). For a localized \(S_{\mathcal J}\)
state the conclusion follows from the first derivative bound and density.

\subsection{A comparison in both directions}\label{sec:directions}

To compare the full and localized dynamics with the same exterior kinetic
energy we use a propagation observable. We take \(0\le\chi\le1\) smooth,
compactly supported in velocity and one near \(K\), with \(\mathcal J(v,z)=1\)
on \(\operatorname{supp}\chi\) whenever \(\max_j|z_j|\le3c\), for \(c>0\) small
enough. For \(1-m<\vartheta<1\), an adjustable \(A\ge1\), and a smooth cutoff
\(0\le\zeta\le1\) supported in \([-\eta,\eta]\) and one near 0, we set
\[
  Q_t=G(|p_v|/(A t^\vartheta)),\quad
   B_t=\chi Q_t^2\chi\,\prod_j
          \zeta(h_j)G(|y_j|/(ct))^2\zeta(h_j).
\]
This operator is a positive contraction. In what follows \(B_t\) and \(D_t\) refer to these
cutoffs at scale \(ct\) in place of \(Bt^m\). For \(l,r\in\{1,\mathcal J\}\) we shall prove
\begin{equation}\label{crit:mixed}
  B_t'+iL_l B_t-i B_t L_r =D_t+E_{lr}(t),\qquad
   D_t=B_t'+i[h,B_t]\ \ge -C t^{-2}1 ,
\end{equation}
and
\begin{equation}\label{crit:error}
  \|E_{lr}(t)\|\le C\left(A t^{\vartheta-2}+A^{-1} t^{-m-\vartheta}
                                          +t^{-1-m}+t^{-2}\right) .
\end{equation}
All constants are independent of \(A\).

In~\eqref{crit:mixed} the derivative of \(Q_t^2\) is positive. For a single
internal transition we write \(w=\zeta(h_j)u,\ b=b(|y_j|/(ct))\) with
the bump of Section~\ref{sec:internal}. A larger cutoff \(\zeta_1=1\) on
\(\operatorname{supp}\zeta\), supported in \([-2\eta,2\eta]\), gives
\[
  \|b\nabla_j w\|^2\le (C\eta+Ct^{-m})\|bw\|^2+C_{\eta,c}t^{-1}\|u\|^2 .
\]
Indeed \((1-\zeta_1(h_j))bw=[b,\zeta_1(h_j)]w\) has \(H^1_{y_j}\) norm
\(O_{\eta,c}(t^{-1})\|u\|\). We apply the energy form to the low-energy part
and bound the cross terms by this estimate and the uniform \(H^1_{y_j}\)
bound on \(bw\). The potential subtracted on the shell is small. For
\(\eta\) sufficiently small relative to \(c\), the explicit derivative
absorbs the current as in~\eqref{crit:current} with error \(O(t^{-2})\).
The other factors are positive contractions commuting with this factor.

In~\eqref{crit:error} the kinetic term contributes only the commutators with the two
\(\chi\)'s. A derivative adjacent to \(Q_t\) contributes \(O(A t^\vartheta)\), which
gives the bound on expanding \([p_v^2,\chi]\) and taking adjoints. The commutator
with \(P\) is \(O(A^{-1}t^{-m-\vartheta})\) for \(Q_t^2\) by the first absolute
moment of the scaled convolution kernel, and \(O(t^{-1-m})\) for each internal energy
cutoff by the spatial derivative bounds on \(P\). On the velocity support \(I-P\)
vanishes unless some \(|y_j|>3ct\). Across the gap from \(2ct\) to \(3ct\) we have
\[
  \|\mathbf{1}_{|y_j|>3ct}\zeta(h_j)G(|y_j|/(ct))\|=O(t^{-2}) .
\]
Indeed, between these two spatial multipliers we may replace \(\zeta(h_j)\) by its double commutator
with a smooth scaled cutoff equal to one on the inner region and zero on the outer region.

\topic{Spectral commutators}
Both commutator estimates follow from the almost analytic resolvent
formula. Commuting a multiplier \(b\) through \(R_z=(h_j-z)^{-1}\) inserts
\([h_j,b]=-2\nabla b\cdot\nabla-\Delta b\) between resolvents, up to sign.
A second commutation also produces \([[h_j,b],b]=-2|\nabla b|^2\). For real
parts in a compact set the resolvent equation bounds the norm from \(L^2\) to
\(H^2_{y_j}\) by \(C(1+|\mathrm{Im}\,z|^{-1})\). After integration with an almost
analytic extension of order at least five, the first commutator with a smooth
scaled spatial cutoff is \(O(t^{-1})\), even with one output derivative, and the
double commutator is \(O(t^{-2})\). The bounds hold with all other variables as
parameters and justify~\eqref{crit:mixed}--\eqref{crit:error} by density.

\topic{The norm comparison}
We start both evolutions at a large time \(s\) with the same unit vector \(w_s\) and
denote the solutions at \(t\ge s\) by \(w_1(t),w_{\mathcal J}(t)\). We choose \(A=\epsilon
s^{1-\vartheta}\ge1\) with \(\epsilon>0\) small and keep this value throughout the integration
in \(t\). The tail integral of the bound in~\eqref{crit:error} plus \(Ct^{-2}\) is at most
\[
  C(A s^{\vartheta-1}+A^{-1}s^{1-m-\vartheta}+s^{-m}+s^{-1})
   = C\epsilon+O(\epsilon^{-1}s^{-m}+s^{-m}+s^{-1}).
\]
If the initial deficit \(1-\langle w_s,B_s w_s\rangle\) is \(o_s(1)\), each diagonal identity gives
\[
  \int_s^\infty\langle w_l,(D_t+Ct^{-2})w_l\rangle\,dt
                    \le C\epsilon+o_s(1).
\]
By Cauchy--Schwarz for this positive form in the mixed identity we obtain
\(\operatorname{Re}\langle w_1(t),B_t w_{\mathcal J}(t)\rangle\ge1-C\epsilon-o_s(1)\) uniformly
for \(t\ge s\), with the same lower bound on both diagonal expectations. Splitting the inner
product by \(B_t\) and \(1-B_t\) and applying Cauchy--Schwarz once more, we conclude that
\begin{equation}\label{crit:uniform}
  \sup_{t\ge s}\|w_1(t)-w_{\mathcal J}(t)\|^2\le C\epsilon+o_s(1).
\end{equation}
The initial deficit tends to zero for \(w_s\) from either the full evolution
in~\eqref{crit:tests} or the localized evolution satisfying the same tests.
The spatial and fixed energy factors act as the identity up to a vanishing error
by~\eqref{crit:tests}, and so does the momentum factor by Section~\ref{sec:momentum}.
The assertion for their product follows by telescoping on the initial vector.

In the forward comparison we take \(w_s=\mathcal{D}(s)^* f(s)\).
By unitarity,~\eqref{crit:uniform} is the strong Cauchy criterion for
\(S_{\mathcal J}(t)^*\mathcal{D}(t)^* f(t)\) on letting \(s\to\infty\) at fixed
\(\epsilon\) and then \(\epsilon\downarrow0\). With \(w_s=S_{\mathcal J}(s)w\) the
same argument proves convergence in the reverse direction for every localized state
satisfying the tests. Asymptotic equality in norm preserves these bounded tests.

\subsection{Identification of the sector and the remaining question}\label{sec:identification}

The two comparisons reduce the identification to the evolution generated by
\(L_0\). Since it acts at fixed velocity, the first test in~\eqref{crit:tests}
is equivalent to support in \(K\). After removal of the scalar phase the energy
tests select precisely the internal terminal space. The tensor product evolution of
Section~\ref{sec:mixed} and the spatial estimate of Section~\ref{sec:internal} in
the reverse direction establish~\eqref{crit:comparison} in norm. At this stage the
state constructed in the reverse direction is only known to belong to \(L^2\).

The spectral action follows by comparing times \(t+q,t\) for fixed real \(q\).
In~\eqref{crit:comparison} the change of the amplitude at fixed \(v\) is \(o(1)\) in
norm by~\eqref{crit:graph} and the \(O(t^{-m})\) bound on the scalar and separated
multipliers. The error in replacing \(tv/(t+q)\) by \(v\) is also \(o(1)\). Indeed,
we approximate the initial amplitude by smooth compactly supported data with one
velocity derivative, without imposing the terminal condition on the approximants.
Their evolved velocity derivatives are \(O(t^{1-m})\) by the differentiation argument
for \(L_0\), and the velocities remain bounded. Dilation by \(1+O(1/t)\) is uniformly
bounded on \(L^2\), so the estimate extends by density. The quadratic phase contributes
\(e^{-iq|v|^2/4}\) in the limit and the Jacobian tends to one. The comparison is
isometric and unique by unitarity, so this multiplier represents time translation.
Compact velocity support implies membership in \(D(H)\) for the states constructed
in the reverse direction. Absolute continuity follows by polar integration.

The initial domain restriction can now be removed. The subspace of \(L^2\) defined
by~\eqref{crit:tests} is closed by uniform boundedness of the tests and invariant under
time translations of either sign. Indeed, since \((t+q)/t\to1\), a smaller bounded
neighbourhood of the compact set \(K\) maps into any prescribed neighbourhood for all
sufficiently large times. For the spatial test the same argument works with \(\epsilon/2\)
in place of \(\epsilon\). Thus this subspace reduces \(H\). Bounded spectral truncations
approximate each of its vectors by vectors in \(D(H)\). Since the isometric image
in~\eqref{crit:comparison} is closed, this proves Theorem~\ref{thm:comparison}.\hfill\(\square\)

\subsection{Cancellation of the individual drives}

At equality the size exponent is \(\delta=2/(2+m)=m\). For the
exact class of G\'erard \cite[Theorem~3.2]{GSEDP}, completeness
already holds at this exponent. Here we allow a common even
leading term, possibly anisotropic, and distinct edge remainders.
Their order \(m+\epsilon>\delta=m\) reverses the inequality
\(\nu<\delta\) of Section~\ref{sec:tilts}. Our conclusion
concerns only the sector selected by the tests.

\begin{corollary}[An even common leading term]\label{cor:even}
At equality, suppose on physical ordered differences \(q_i-q_l\), \(i<l\),
\[
  V_{il}=m_i m_l V_*+R_{il},\qquad
            V_*\in\mathcal{S}_m,\quad V_*(-x)=V_*(x),\quad
            R_{il}\in\mathcal{S}_{m+\epsilon}
\]
for some \(\epsilon>0\). The states satisfying~\eqref{crit:tests} are exactly the ordinary
zero-mode channels with external velocity supported in \(K\). This space can be zero.
\end{corollary}

\begin{proof}
Evenness allows us to orient all edges between two blocks in the same direction without
changing the leading function. In physical coordinates the internal displacements
\(z_i\) satisfy \(\sum_{i\in A}m_i z_i=0\) in each block. The coefficient of the
common gradient is therefore \(\sum_{i\in A,l\in B}m_i m_l(z_i-z_l)=0\). For \(v\in
K\) and \(\max|y_j|\le2Bt^m\) the cutoff equals one for all sufficiently
large \(t\), so the linear remainder and the quadratic terms give
\[
  |P-P_0|\le C_B(t^{-1-\epsilon}+t^{m-2}).
\]
Thus~\eqref{crit:integrability} holds with \(\widetilde W=0\) in the direct integral over \(K\).
For the evolution generated by \(h\) the separate tests select exactly \(\bigotimes_j\ker h_j\).

Since \(m>1/2\), the exterior position representation agrees with the Dollard channel up to
a fixed unitary change of profile. In the free Fourier factorization the error in omitting
the initial quadratic multiplier is \(O(t^{-1}\|\Delta_v(e^{-i\int P_0}g)\|)=O(t^{1-2m})\) on
smooth data supported in a bounded open neighbourhood of \(K\) where \(\mathcal J(v,0)=1\).
We approximate there since \(K\) need not have interior. The unitary identification
uses \(v=2p\) with the factor \(2^{-d_x/2}e^{-i\pi d_x/4}\) on the profile
evaluated at \(v/2\). Indeed, completing the square in \(x\cdot p-t|p|^2\) gives
\[
  x\cdot p-t|p|^2=\frac{|x|^2}{4t}-t|p-v/2|^2,\qquad v=x/t .
\]
After removal of its constant factor the Fresnel convolution in momentum is a unitary Fourier multiplier
with symbol \(e^{i|\xi|^2/(4t)}\). On a profile \(a\) its difference from the identity is bounded in
norm by \((4t)^{-1}\|\Delta_p a\|\), which yields the asserted error estimate after the fixed dilation.
\end{proof}

\topic{Why evenness matters} For three equal masses with slow pair \(13\), \(Y=q_1-q_3\)
and \(w=Q_{13}-q_2\), the two leading exterior terms in increasing label order are
\(V_*(w+Y/2)+V_*(-w+Y/2)\). For the odd symbol \(V_*(x)=x_1\langle x\rangle^{-1-m}\) the derivative
of this sum at \(Y=0\) is \(\nabla V_*(w)\), generally nonzero. For \(w=t e_1\) and \(Y=t^m
e_1\) the first variation is asymptotic to \(-m/t\). Only the cancellation
corollary uses evenness. The same conclusion holds whenever the oriented
linear coefficient satisfies the stronger bound \(O(t^{-1-m-\epsilon})\).

\subsection{The remaining one-pair question}
For general tails the linear term of each \(W_j\) is bounded by \(C
t^{-1-m}|y_j|\), of order \(1/t\) in the critical region. The remainder there is
\(O_B(t^{m-2})\) and hence integrable. Section~\ref{sec:mixed} removes the mixed terms,
but the \(1/t\) bound does not give~\eqref{crit:integrability} for the individual drives.
To relate this issue to the driven pair problem, we use the fact that the cutoff potential
\(W_j\) vanishes at \(y_j=0\). The derivative estimates in~\eqref{crit:symbol} give
\[
 |W_j|\le Ct^{-1-m}|y_j|,\qquad
 |\partial_t W_j|\le Ct^{-2-m}|y_j|
\]
by integration along the radial segment in \(y_j\). These estimates
alone do not imply the barrier lower bound~\eqref{eq:top}, the axial
bound in~\eqref{eq:drive} in higher dimensions, or the weighted domain
hypothesis of Proposition~\ref{prop:critical}. Even convergence for a
particular driven solution would leave the range of its terminal map
to be identified.

The one-pair question is whether, for almost every relevant exterior velocity, the
evolution converges in norm on each terminal vector and the limiting map is onto
\(\ker h_j\), or whether a component is missed on a set of positive measure. The sector
is specified by~\eqref{crit:tests}. The argument neither classifies larger clusters
such as those in \(3+1\) nor gives an exhaustive velocity decomposition. The universal
question at \(\mu=\sqrt{3}-1\) therefore remains open even for three particles.

\section*{Scope of the computations}
\phantomsection
\addcontentsline{toc}{section}{Scope of the computations}
The companion program \href{https://github.com/zxcipo753/yafaev-problem-nine-long-range-many-body-scattering-threshold-and-tunneling/blob/main/verify.py}{\texttt{verify.py}}
checks finite identities and models used in the proofs. The exact
calculations cover signs in the two-order parameter region, critical
exponents, changes of mass coordinates, boundary orientations,
oscillator corrections and commutators. With one maximal driving
matching fixed at each particle number, the program checks the
force coefficients on all admissible nonempty matchings for
\(3\le N\le9\), with an independent count by inclusion--exclusion.
For larger systems it tests selected masses and matchings.

The tests of barrier transmission, finite crossings, phase defects
and the orientation of the critical force use floating-point
arithmetic with explicit tolerances. The exponent checks take
the analytic error bounds as inputs. Uniformity over infinitely
many stages, the operator domains, the strong limits and the
spectral assertions rest on the proofs above.

\Needspace{9\baselineskip}
\section*{Author contributions and use of AI}
\phantomsection
\addcontentsline{toc}{section}{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\Needspace{10\baselineskip}


\begin{thebibliography}{99}
\phantomsection
\addcontentsline{toc}{section}{References}

\bibitem{Derezinski}
J.~Derezi\'nski,
\emph{Asymptotic completeness of long-range \(N\)-body quantum systems},
Ann. of Math. (2) \textbf{138} (1993), no.~2, 427--476.
\href{https://doi.org/10.2307/2946615}{doi:10.2307/2946615}.

\bibitem{DG}
J.~Derezi\'nski and C.~G\'erard,
\emph{Scattering Theory of Classical and Quantum \(N\)-Particle Systems},
Texts and Monographs in Physics, Springer-Verlag, Berlin, 1997.
\href{https://doi.org/10.1007/978-3-662-03403-3}{doi:10.1007/978-3-662-03403-3}.

\bibitem{Enss}
V.~Enss,
\emph{Long-range scattering of two- and three-body quantum systems},
Journ\'ees \'Equations aux d\'eriv\'ees partielles (1989), 1--31.
\href{https://doi.org/10.5802/jedp.361}{doi:10.5802/jedp.361}.

\bibitem{FH}
R.~Froese and I.~Herbst,
\emph{Exponential bounds and absence of positive eigenvalues for
\(N\)-body Schr\"odinger operators},
Comm. Math. Phys. \textbf{87} (1982), no.~3, 429--447.
\href{https://doi.org/10.1007/BF01206033}{doi:10.1007/BF01206033}.

\bibitem{GSEDP}
C.~G\'erard,
\emph{Compl\'etude asymptotique pour des syst\`emes \`a 3-corps
\`a longue port\'ee},
S\'eminaire \'Equations aux d\'eriv\'ees partielles,
\'Ecole Polytechnique (1992--1993),
\href{https://www.numdam.org/item/SEDP_1992-1993____A19_0/}{expos\'e~XIX},
February 16, 1993, 1--9.

\bibitem{Gerard}
C.~G\'erard,
\emph{Asymptotic completeness for 3-particle long-range systems},
Invent. Math. \textbf{114} (1993), 333--397.
\href{https://doi.org/10.1007/BF01232674}{doi:10.1007/BF01232674}.

\bibitem{Kitada}
H.~Kitada,
\emph{Wave operators and similarity for long range \(N\)-body
Schr\"odinger operators},
Commun. Math. Anal. \textbf{19} (2016), no.~1, 6--66.
\href{https://arxiv.org/abs/1511.05137v2}{arXiv:1511.05137v2}.

\bibitem{SkI}
E.~Skibsted,
\emph{Long-range scattering of three-body quantum systems:
Asymptotic completeness},
Invent. Math. \textbf{151} (2003), no.~1, 65--99.
\href{https://doi.org/10.1007/s00222-002-0247-6}{doi:10.1007/s00222-002-0247-6}.

\bibitem{SkII}
E.~Skibsted,
\emph{Long-range scattering of three-body quantum systems, II},
Ann. Henri Poincar\'e \textbf{4} (2003), no.~2, 275--299.
\href{https://doi.org/10.1007/s00023-003-0130-z}{doi:10.1007/s00023-003-0130-z}.

\bibitem{SkStationary}
E.~Skibsted,
\emph{Stationary scattering theory: The \(N\)-body long-range case},
Comm. Math. Phys. \textbf{401} (2023), no.~2, 2193--2267.
\href{https://doi.org/10.1007/s00220-023-04689-7}{doi:10.1007/s00220-023-04689-7}.

\bibitem{SkShort}
E.~Skibsted,
\emph{Stationary completeness: The \(N\)-body short-range case},
Adv. Math. \textbf{481} (2025), article 110544.
\href{https://doi.org/10.1016/j.aim.2025.110544}{doi:10.1016/j.aim.2025.110544}.

\bibitem{SkGreen}
E.~Skibsted,
\emph{Green functions and completeness: The 3-body problem revisited},
Ann. Henri Poincar\'e \textbf{27} (2026), no.~10, 3591--3634.
Published online October 7, 2025.
\href{https://doi.org/10.1007/s00023-025-01629-0}{doi:10.1007/s00023-025-01629-0}.

\bibitem{Wang}
X.~P.~Wang,
\emph{On the three-body long-range scattering problems},
Lett. Math. Phys. \textbf{25} (1992), no.~4, 267--276.
\href{https://doi.org/10.1007/BF00398399}{doi:10.1007/BF00398399}.

\bibitem{Tube}
P.~Wu and Q.~Peng,
\emph{Successive tunnelling and incompleteness in long-range three-body scattering},
Zenodo, December 27, 2026.
\href{https://doi.org/10.5281/zenodo.25681392}{doi:10.5281/zenodo.25681392}.

\bibitem{Radial}
P.~Wu and Q.~Peng,
\emph{The sharp exponent in Yafaev's Problem 9 for long-range many-body scattering},
Zenodo, December 28, 2026.
\href{https://doi.org/10.5281/zenodo.25715877}{doi:10.5281/zenodo.25715877}.

\bibitem{Y94}
D.~Yafaev,
\emph{New channels in three-body long-range scattering},
S\'eminaire \'Equations aux d\'eriv\'ees partielles,
\'Ecole Polytechnique (1993--1994),
\href{https://www.numdam.org/item/SEDP_1993-1994____A15_0/}{expos\'e~XIV},
January 18, 1994, 1--11.

\bibitem{Y96}
D.~R.~Yafaev,
\emph{New channels of scattering for three-body quantum systems with long-range potentials},
Duke Math. J. \textbf{82} (1996), no.~3, 553--584.
\href{https://doi.org/10.1215/S0012-7094-96-08223-X}{doi:10.1215/S0012-7094-96-08223-X}.

\bibitem{Y98}
D.~Yafaev,
\emph{Scattering theory: Some old and new problems},
Doc. Math., Extra Vol. ICM 1998 (Berlin), Vol.~III, 87--96.
\href{https://doi.org/10.4171/DMS/1-3/9}{doi:10.4171/DMS/1-3/9}.
\end{thebibliography}
\end{document}